\documentclass[11pt,a4paper]{article}
\PassOptionsToPackage{hyphens}{url}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\hypersetup{pdfauthor={James Kurz},pdftitle={The Asymptotic Number of Steiner Triple Systems}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\avg}{\operatorname*{avg}}

\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calG}{\mathcal{G}}

\newcommand{\calL}{\mathcal{L}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calQ}{\mathcal{Q}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calU}{\mathcal{U}}
\newcommand{\calX}{\mathcal{X}}
\newcommand{\Ot}{\widetilde{O}}
\newcommand{\gpk}{\mathsf{g}}
\newcommand{\pb}{\bar p}
\newcommand{\dfc}{\mathfrak{d}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\nb}{\mathsf{b}}
\newcommand{\nf}{\mathsf{f}}
\newcommand{\Tm}{\mathsf{T}}

\title{\Large\bfseries\boldmath The Asymptotic Number of Steiner Triple Systems}
\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. This work is licensed under CC BY 4.0. For verification and the use of AI systems, see Section~\ref{sec:verification} and \hyperref[sec:declarations]{Declarations and Provenance}.}}
\date{December 2026 (version 5.0)}

\allowdisplaybreaks
\begin{document}
\maketitle

\begin{abstract}
Let $S_n$ be the number of Steiner triple systems on a fixed set of $n$ labelled points. We prove that
\[
  S_n=(1+o(1))\,\sqrt{\tfrac32}\;\ee^{19/72}\left(\frac n{\ee^2}\right)^{n(n-1)/6}
  \exp\left(\Bigl(\frac1{12}+\frac{\log2}2\Bigr)n\right)
\]
as $n\to\infty$ through the admissible orders $n\equiv1,3\pmod6$. The proof removes a small reserve of points. For a fixed reserve pattern, the number of systems realizing it is exactly the product of the number of partial systems, the probability of the prescribed uncovered degrees, and the conditional mean number of compatible edge colourings, and passing from the sum over patterns to $S_n$ incurs a negligible relative error. We determine the first factor up to $1+O(\log N/N)$ for partial systems on $N$ points, uniformly as long as the mean uncovered degree is at least a fixed positive power of $N$. We determine the second up to $1+o(1)$ by comparing neighbouring degree sequences. For the third we split the reserve into three groups; the three normalized colouring counts are exchangeable, and the packing and two parts determine the third. What remains is a concentration statement for packings of triangles that avoid a fixed sparse graph, which we prove with alternating cycles in the links of single points. As a consequence of the same fixed-host local law, any fixed partial system of $b$ blocks appears in a uniformly random Steiner triple system with probability $(1+o(1))n^{-b}$, and the number of order-$7$ subsystems converges in distribution to $\mathrm{Poisson}(1/168)$.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

\subsection{Results}

A \emph{Steiner triple system} of order $n$ is a set of $3$-element subsets of $[n]=\{1,\dots,n\}$, called \emph{blocks}, such that every pair of distinct points lies in exactly one block. Kirkman~\cite{Kirkman1847} proved that such systems exist if and only if $n\equiv1$ or $3\pmod6$. We call these orders \emph{admissible}. Let $S_n$ be the number of Steiner triple systems on the labelled point set $[n]$. All logarithms are natural, and we put
\begin{equation}
  L_n:=\frac{n(n-1)}6(\log n-2),\qquad
  c:=\frac1{12}+\frac{\log2}2,\qquad
  C_0:=\frac{19}{72}+\frac12\log\frac32 .
  \label{eq:norm-def}
\end{equation}

\begin{theorem}
\label{thm:main}
As $n\to\infty$ through admissible integers,
\begin{equation}
  S_n=(1+o(1))\,\sqrt{\frac32}\;\ee^{19/72}\left(\frac n{\ee^2}\right)^{n(n-1)/6}
      \exp\left(\Bigl(\frac1{12}+\frac{\log2}2\Bigr)n\right).
  \label{eq:main}
\end{equation}
Equivalently, $\log S_n=L_n+cn+C_0+o(1)$.
\end{theorem}

Wilson~\cite{Wilson1974} conjectured in 1974 that $S_n=((1+o(1))n/\ee^2)^{n^2/6}$. Linial and Luria~\cite{LinialLuria2013} proved the upper bound, and Keevash~\cite{Keevash2018} the lower bound, with an error $O(n^{2-a})$ in the logarithm for some $a>0$. In Wilson's formula the factor $1+o(1)$ is inside the base, so that $\log S_n$ is determined up to $o(n^2)$. Version~3 of the present paper~\cite{KurzV3} determined the linear term $cn$, with an error $O(n^{4/5+o(1)})$, and stated~\eqref{eq:main} as a conjecture. It also contains Theorem~\ref{thm:partial}.

The proof of Theorem~\ref{thm:main} rests on two enumeration results that may be of independent interest. The first concerns partial systems. For a positive integer $N$ put $B_N:=N(N-1)/6$, and let $a_I=a_I(N)$ be the number of sets of $I$ pairwise edge-disjoint triangles in the complete graph $K_N$. We call such a set a \emph{packing} with $I$ blocks. Define
\begin{equation}
\begin{split}
  c_1(q) &= \frac{q(2-q)}{1+q},\\
  c_2(q) &= -\frac{q\,(2q^7+11q^6+q^5-33q^4+17q^3+94q^2+64q+36)}{2(1-q)(1+q)^4},
\end{split}
\label{eq:c1c2}
\end{equation}
and, for $0\le Q<1$,
\begin{equation}
\begin{split}
  f(Q) &= \frac{Q-\log(1+Q)}{2}-\frac{Q^2}{12},\\
  \gpk(Q) &= \frac16\biggl[\frac{Q^4}{4}+\frac{5Q^3}{6}-\frac{9Q^2}{2}+\frac{15Q}{2}
     +\frac{27}{2}\Bigl(\frac1{1+Q}-1\Bigr)\\
     &\hspace{8.2em}-2\Bigl(\frac1{(1+Q)^3}-1\Bigr)\biggr]+\log(1-Q^2).
\end{split}
\label{eq:f-gpk}
\end{equation}
These functions satisfy $f(Q)=\frac16\int_0^Qc_1$ and $\gpk(Q)=\frac16\int_0^Qc_2$, and
\begin{equation}
  \gpk(Q)=\log(1-Q)+\log2-\tfrac{11}{72}+O(1-Q)\qquad(Q\to1).
  \label{eq:g-limit}
\end{equation}

\begin{theorem}[Partial Steiner triple systems]
\label{thm:partial}
Fix $\kappa_0\in(0,1)$. The following estimates hold uniformly as $N\to\infty$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item For all integers $0\le l<B_N$ with $q=l/B_N$, $p=1-q$ and $h=p(N-1)\ge N^{\kappa_0}$,
  \begin{equation}
    \frac{(l+1)\,a_{l+1}}{a_l\binom N3p^3}
    =\exp\left(\frac{c_1(q)}{N-2}+\frac{c_2(q)}{(N-2)^2}+O\Bigl(\frac1{N^2h}\Bigr)\right).
    \label{eq:partial-ratio}
  \end{equation}
  \item For all integers $0\le I<B_N$ with $Q=I/B_N$ and $N(1-Q)\ge N^{\kappa_0}$,
  \begin{equation}
    a_I=\frac{1}{I!}\binom N3^{\!I}
      \left(\frac{\Gamma(B_N+1)}{\Gamma(B_N-I+1)\,B_N^{\,I}}\right)^{\!3}
      \exp\left((N+1)f(Q)+\gpk(Q)+O\Bigl(\frac{\log N}{N}\Bigr)\right).
    \label{eq:partial-count}
  \end{equation}
\end{enumerate}
\end{theorem}

McKay and Tian~\cite{McKayTian2020} determined the number of linear $3$-uniform hypergraphs with $o(N^{3/2})$ edges asymptotically. Van der Hofstad, Pendavingh and van der Pol~\cite{HofstadPendavinghPol2022} gave upper bounds for the number of partial Steiner systems. Theorem~\ref{thm:partial} covers all $I$ up to the point where the mean uncovered degree is $N^{\kappa_0}$.

The \emph{leave} $\calL(\calP)$ of a packing $\calP$ is the graph of all pairs that are not covered by a block. The second result gives the probability that the leave has a prescribed, nearly constant degree sequence. Write $\Prob_I$ and $\Exp_I$ for the uniform law on packings with $I$ blocks on a given point set, and $d_v$ for the degree of the point $v$ in the leave.

\begin{theorem}[Pinning the degrees of the leave]
\label{thm:pin}
Fix $0<\kappa<\frac13$. Let $N\to\infty$ and let $H\asymp N^\kappa$ be integers with $H\equiv N-1\pmod2$. Put $m=\binom H2$, and let $d^*$ be a list of degrees on $[N]$ with $m$ prescribed entries equal to $H-2$ and all other entries equal to $H$. Suppose that $D:=NH-2m$ satisfies $D\equiv N(N-1)\pmod 6$, and put $I=(N(N-1)-D)/6$. Then
\begin{equation}
  \Prob_I(d=d^*)=(1+o(1))\,\frac{\sqrt{2\pi NH}}2
  \left(\frac{2\,\ee^{-H}H^H}{H!}\right)^{\!N}\left(1-\frac1H\right)^{\!m}\ee^{(H+1)/4}.
  \label{eq:pin}
\end{equation}
Equivalently,
\begin{equation}
  \log\frac{\Prob_I(d=d^*)}{P_0}=\frac{H+1}4+o(1),\qquad
  P_0:=2^{N-1}\frac{D!}{N^D\prod_vd^*_v!}.
  \label{eq:pin-P0}
\end{equation}
\end{theorem}

Here $P_0$ is asymptotically the probability of the list $d^*$ in a multinomial model that is conditioned on the forced parities of the degrees. The factor $\ee^{(H+1)/4}$ measures how much the degrees of the leave are more concentrated than in that model. Theorem~\ref{thm:pin} is proved by comparing neighbouring degree sequences, in the spirit of the work of Liebenau and Wormald~\cite{LiebenauWormald2024} on graphs. We also obtain local laws for packings with prescribed degrees (Theorem~\ref{thm:pinned-law}) and for packings that avoid a fixed sparse graph (Theorem~\ref{thm:host-law}).

The method also gives the probability of every fixed configuration in a uniformly random Steiner triple system. A \emph{partial system} on $[n]$ is a set of triples of which any two have at most one common point. For a partial system $\calQ$ with $v$ covered points, a \emph{copy} of $\calQ$ on $[n]$ is the image of $\calQ$ under an injection of its covered point set into $[n]$, and $\mathrm{aut}(\calQ)$ is the number of permutations of its covered point set that preserve $\calQ$.

\begin{theorem}[Fixed configurations]
\label{thm:config}
Let $\mathbf S$ be a uniformly random Steiner triple system on $[n]$, where $n\to\infty$ is admissible.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item For every fixed $b$, uniformly over all partial systems $\calQ$ on $[n]$ with $b$ blocks,
  \begin{equation}
    \Prob(\calQ\subseteq\mathbf S)=(1+o(1))\,n^{-b}.
    \label{eq:config}
  \end{equation}
  \item For a fixed partial system $\calQ$ with $v$ covered points and $b$ blocks, the mean number of copies of $\calQ$ in $\mathbf S$ is $\bigl(\frac1{\mathrm{aut}(\calQ)}+o(1)\bigr)n^{v-b}$.
  \item The number $X_7$ of subsystems of order $7$ in $\mathbf S$ converges in distribution to the Poisson law with mean $\frac1{168}$.
\end{enumerate}
\end{theorem}

Kwan~\cite{Kwan2020} predicted an asymptotically Poisson number of Fano subsystems with mean of order one, and Heinlein and \"Osterg\aa rd~\cite[Conjecture~4.1]{HeinleinOstergard2023Sub} conjectured the limiting mean $\frac1{168}$ for order~$7$ and vanishing means for each fixed larger order. Parts~(ii) and~(iii) establish these predictions for uniformly random labelled systems. In particular, the limiting probability of containing a Fano subsystem is $1-\ee^{-1/168}>0$, contrary to the asymptotic absence of nontrivial proper subsystems attributed to Quackenbush~\cite{Quackenbush1980} in~\cite{Kwan2020,HeinleinOstergard2023Sub}. For analogous local probabilities and configuration counts in random Latin squares, see Kopfov\'a, Kwan, Montgomery and Petrova~\cite{KKMP2026}. Theorem~\ref{thm:config} is proved in Section~\ref{sec:configurations}.

\subsection{Small orders}

The numbers $S_n$ are known for $n\le21$. For $n=19$ and $n=21$ they follow from the enumerations of Kaski and \"Osterg\aa rd~\cite{KaskiOstergard2004} and of Heinlein and \"Osterg\aa rd~\cite{HeinleinOstergard2023}, see also~\cite{OEISA030128}. Table~\ref{tab:exact-small} compares them with Theorem~\ref{thm:main}. The residual $r_n=\log S_n-L_n-cn$ should tend to $C_0=0.466621\ldots$.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $S_n$ & $\log S_n$ & $L_n+cn$ & $r_n$ & $\ee^{r_n-C_0}$ \\
\midrule
$7$  & $30$ & $3.40120$ & $2.63072$ & $0.77048$ & $1.35507$ \\
$9$  & $840$ & $6.73340$ & $6.23586$ & $0.49754$ & $1.03141$ \\
$13$ & $1{,}197{,}504{,}000$ & $20.90351$ & $20.27747$ & $0.62603$ & $1.17282$ \\
$15$ & $60{,}281{,}712{,}691{,}200$ & $31.73005$ & $31.23036$ & $0.49969$ & $1.03362$ \\
$19$ & $1.348410350618\ldots\times10^{27}$ & $62.46872$ & $62.00125$ & $0.46747$ & $1.00085$ \\
$21$ & $7.559521810489\ldots\times10^{35}$ & $82.61329$ & $82.14462$ & $0.46867$ & $1.00205$ \\
\bottomrule
\end{tabular}
\caption{Exact values and the formula of Theorem~\ref{thm:main}. The last column is $S_n$ divided by the main term of~\eqref{eq:main}. The exact integers are $S_{19}=1348410350618155344199680000$ and $S_{21}=755952181048907354964715609522176000$.}
\label{tab:exact-small}
\end{table}

The last column is not monotone, and at such orders it depends on which of several asymptotically equivalent forms of~\eqref{eq:main} is used. The proof gives no explicit rate of convergence and no numerical bound at a finite order. The table is a consistency check and is not used in the proof. A finer check, factor by factor, is given in Table~\ref{tab:finite-ledger}.

\subsection{Overview of the proof}
\label{sec:overview}

\emph{Why not complete a random greedy packing?} The natural way to count Steiner triple systems adds random triangles one at a time and then completes the packing. The random greedy process typically stops with $N^{3/2+o(1)}$ pairs uncovered~\cite{BohmanFriezeLubetzky2015}. A completion argument must then deal with a sparse leave by other means, and the known arguments lose more than a constant factor there. Entropy arguments give sharp upper bounds for the logarithm to leading order, but a bounded relative error would require control of every step up to the last one. We avoid the end of the process. We never complete a packing, and we never estimate the number of triangle decompositions of a given graph.

\emph{Step 1: the reserve.} Choose a set $R$ of $H=n^{\kappa+o(1)}$ points, with a small fixed $\kappa>0$, and let $V$ be the set of the other $N=n-H$ points. For almost every system, no block lies inside $R$ and the $m=\binom H2$ blocks that meet $R$ in two points have distinct third points in $V$. These third points define an injection $\tau$ from the pairs of $R$ to $V$. The blocks inside $V$ form a packing $\calP$ whose leave has the degree list $d^*$ of Theorem~\ref{thm:pin}. The other blocks at $r\in R$ form a matching of the leave, so that $R$ colours the leave properly. This gives (Section~\ref{sec:pattern})
\begin{equation}
  S_n=(1+O(H^4/n))\;(N)_m\;a_I\;\Prob_I(d=d^*)\;\Exp_I\bigl[\col_\tau(\calL)\bigm|d=d^*\bigr],
  \label{eq:outline-factor}
\end{equation}
where $(N)_m=N(N-1)\cdots(N-m+1)$ and $\col_\tau$ counts the colourings compatible with $\tau$. Sections~\ref{sec:partial} and~\ref{sec:pinning} determine the second and the third factor. The leave has about $NH/2$ edges, so all counts of packings in this paper are at levels where the leave still has degree $N^{\kappa'}$ with $\kappa'>0$.

Theorem~\ref{thm:pin} allows $H\asymp N^\kappa$ for $0<\kappa<1/3$, while Proposition~\ref{prop:ledger} takes the exponent below $1/100$ to ensure $H\le N^{1/100}$ in Section~\ref{sec:colourings}. Since $1/200<1/100<1/3$, the choice $k\asymp n^\kappa$ with $0<\kappa\le1/200$ in Sections~\ref{sec:three} and~\ref{sec:host} puts both reserve sizes $k$ and $3k$ in the required ranges.

\emph{Step 2: partial systems.} Theorem~\ref{thm:partial} follows from a linear identity between correlations of uncovered pairs at a single level, together with an a priori bound that comes from a sign-reversing involution on tuples of alternating paths (Section~\ref{sec:partial}).

\emph{Step 3: pinning.} The law of the leave under a prescribed degree sequence is computed by pairs of alternating paths at two different points. One path moves two units of degree from $a$ to $b$ and the other moves them back (Section~\ref{sec:pinning}).

\emph{Step 4: random graphs.} If the leave is replaced by a uniformly random graph with degree list $d^*$, the mean number of colourings can be computed, and the normalized count tends to one in $L^2$. Section~\ref{sec:colourings} proves this for general lists of palettes. It also proves a spectral gap for switchings in tuples of edge-disjoint graphs.

\emph{Step 5: three groups.} It remains to compare the mean of $\col_\tau$ over leaves with its mean over random graphs. A leave carries the weight of the number of triangle decompositions of its complement, and we have no estimate for the second moment of this weight. Take $H=3k$ and split $R$ into three groups of $k$ points. Then the leave is a union of three graphs $T_1,T_2,T_3$. Given $T_1$, $T_2$ and the packing, the graph $T_3$ is determined, so summing over $T_3$ is the same as counting packings that avoid the fixed graph $T_1\cup T_2$ and have a leave of degree about $k$. This number does not involve the end of the process. By symmetry the three graphs are exchangeable, and Hölder's inequality bounds the product of the three colouring counts by products of two (Section~\ref{sec:three}). The comparison is thereby reduced to one statement: the number $W(T_1,T_2)$ of these packings is concentrated in $L^4$ when $T_1,T_2$ are random. Comparing reserves of sizes $3k$ and $k$ then gives the constant.

\emph{Step 6: a fixed forbidden graph.} Changing two edges of $T_1$ changes $W$ by a factor $1+O(k/N)$. With the spectral gap of Section~\ref{sec:colourings} this gives the concentration. To prove it one needs the analogue of Step~3 for packings that avoid a fixed graph $F$ of degree $O(k)$. Here the paths of Step~3 may be blocked by $F$. We use alternating cycles in the link of one point instead. These never leave the allowed graph. They show that typical expansion properties of the leave hold up to negligible relative loss within a larger class, and a second deletion of three random groups of points then shows that almost all packings belong to this class (Section~\ref{sec:host}).

\medskip
\noindent\textbf{Related work.} Asymptotic enumeration of sparse graphs with given degrees goes back to McKay~\cite{McKay1985} and McKay and Wormald~\cite{McKayWormald1991}. For one-factorizations of complete graphs and for Latin squares, relative asymptotic formulas have been announced in recent preprints of Vine~\cite{Vine2026a} and Mira~\cite{Mira2026}. The second-moment computation in Section~\ref{sec:colourings} for random graphs and the use of cells of a pair of colourings are related to the treatment of regular graphs in~\cite{Vine2026a}. We need palettes with missing colours, and we give complete proofs. Other recent preprints count substructures of Steiner triple systems, namely near-perfect matchings~\cite{TangZhao2026} and resolutions~\cite{HouZhang2026,Vine2026b}, or systems with prescribed colour statistics~\cite{TraversoGianini2026}. No result of these or of any other unrefereed preprint is used in this paper. Apart from standard facts, the proof of Theorem~\ref{thm:main} uses from the literature only the existence of Steiner triple systems for all admissible orders.

\subsection{Notation}

Graphs are simple and labelled. We use the same letter for a graph, its set of edges and its adjacency matrix, and a sum of graphs denotes a disjoint union of edge sets on the same vertex set. $A$ denotes the leave, $A_v$ or $N_A(v)$ the set of neighbours of $v$ in it, and $A(S,T)=\sum_{u\in S,v\in T}A_{uv}$. An \emph{uncovered} or \emph{free} pair is an edge of the leave. $J$ is the all-ones matrix of the size required by the context, $\one$ is the all-ones vector, $\|\cdot\|$ is the Euclidean or spectral norm, and $\|\cdot\|_F$ is the Frobenius norm. We write $(x)_j=x(x-1)\cdots(x-j+1)$. The symbol $\Ot(\cdot)$ hides fixed powers of $\log N$. A quantity is \emph{negligible} if it is $O_K(N^{-K})$ for every fixed $K$. Constants $C,c>0$ may change from line to line. Table~\ref{tab:notation} lists the main symbols.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Where & Meaning \\
\midrule
$n$, $L_n$, $c$, $C_0$ & all & order, main term and constants of~\eqref{eq:norm-def} \\
$R$, $V$, $H$, $N$ & all & reserve and its complement, $H=|R|$, $N=|V|=n-H$ \\
$m$, $L$, $D$ & all & $m=\binom H2$, $L=N-H+1$ (even), $D=HL=NH-2m$ \\
$\tau$, $\im\tau$ & \S\ref{sec:pattern}, \S\ref{sec:three}, \S\ref{sec:host} & injection from pairs of $R$ to $V$, and its image \\
$d^*$ & all & degree list: $H-2$ on $\im\tau$, $H$ elsewhere \\
$B_N$, $I$, $a_I$ & all & $N(N-1)/6$, number of blocks, number of packings \\
$q$, $p$, $h$ & \S\ref{sec:pattern}, \S\ref{sec:partial} & $q=l/B_N$, $p=1-q$, mean uncovered degree $h=p(N-1)$ \\
$\pb$ & \S\ref{sec:pinning}, \S\ref{sec:host} & $h/N$ \\
$\theta_G$, $\Phi(G)$, $\rho(G)$, $\nu$, $\omega$ & \S\ref{sec:partial} & correlations of uncovered pairs, $\nu=1/(N-2)$, $\omega$ in~\eqref{eq:omega-def} \\
$\calS$, $w(\calS)$ & \S\ref{sec:pinning}, \S\ref{sec:host} & prescribed blocks and free pairs, weight~\eqref{eq:weight} \\
$M(\calS)$, $\dfc(\calS)$ & \S\ref{sec:pinning}, \S\ref{sec:host} & leading term, defect (probability minus approximation) \\
$k$, $R_1,R_2,R_3$ & \S\ref{sec:three}, \S\ref{sec:host} & group size, groups of the reserve, $H=3k$ \\
$T_i$, $c_\circ$, $f_i$ & \S\ref{sec:three}, \S\ref{sec:host} & part of the leave coloured by $R_i$, mean and normalized count \\
$W(T_1,T_2)$ & \S\ref{sec:three}, \S\ref{sec:host} & number of packings that avoid $T_1+T_2$, see~\eqref{eq:W-def} \\
$\QQ$, $\GG$ & \S\ref{sec:pattern}, \S\ref{sec:three}, \S\ref{sec:host} & uniform laws on disjoint pairs $(T_1,T_2)$, on graphs with degrees $d^*$ \\
$F$, $\Omega(F,d)$, $\calG_a(F)$ & \S\ref{sec:host} & forbidden graph, packings avoiding $F$, tests~\eqref{eq:tests} \\
\bottomrule
\end{tabular}
\caption{Main notation. In Section~\ref{sec:colourings} the letter $k$ denotes the number of colours of a general palette class. Section~\ref{sec:partial} uses $l$ for a level and $H$ does not occur there.}
\label{tab:notation}
\end{table}
\FloatBarrier

\noindent\textbf{Organization.} Section~\ref{sec:pattern} contains the exact factorization, its values at $n=13$ and $n=15$, and the evaluation of the constant from the theorems of the later sections. Sections~\ref{sec:partial}, \ref{sec:pinning} and~\ref{sec:colourings} are independent of each other, except that Section~\ref{sec:pinning} uses the concentration lemmas of Section~\ref{sec:exchange} and the nonemptiness statement in Lemma~\ref{lem:rare-subgraphs}. Section~\ref{sec:three} reduces Theorem~\ref{thm:main} to a concentration statement, and Section~\ref{sec:host} proves it, concluding in Section~\ref{sec:configurations} with Theorem~\ref{thm:config}. Section~\ref{sec:verification} describes the computations and the scope of formal verification. The \hyperref[sec:declarations]{declarations} precede the references.


\section{The Reserve Pattern and the Constant}
\label{sec:pattern}

\subsection{Fixing the pattern on the reserve}

Let $R\subset[n]$ with $|R|=H$, let $V=[n]\setminus R$ and $N=n-H$, and put $m=\binom H2$. For an injection $\tau$ from the pairs of points of $R$ to $V$ and $r\in R$ let
\[
  D_r:=\{\tau(rr'):r'\in R\setminus\{r\}\},\qquad U_r:=V\setminus D_r,\qquad |U_r|=N-H+1=L .
\]
Since $n$ is odd, $L=n-2H+1$ is even. For a graph $G$ on $V$ let $\col_\tau(G)$ be the number of families $(M_r)_{r\in R}$ of pairwise edge-disjoint matchings with union $G$ such that $M_r$ is a perfect matching of $U_r$. A graph with $\col_\tau(G)>0$ has the degree list $d^*$ with $d^*_v=H-2$ for $v\in\im\tau$ and $d^*_v=H$ otherwise.

\begin{lemma}[Pattern lemma]
\label{lem:pattern}
Let $n\ge7$ be admissible, and suppose that $m\le N$. Let $Q_H$ be the number of Steiner triple systems on $[n]$ that contain the block $e\cup\{\tau(e)\}$ for every pair $e\subset R$. Then $Q_H$ does not depend on $\tau$, and
\begin{equation}
  (1-\varrho)\,S_n\;\le\;(N)_m\,Q_H\;\le\;S_n,\qquad
  \varrho:=\frac{\binom H3+3\binom H4}{n-2}.
  \label{eq:pattern}
\end{equation}
Moreover
\begin{equation}
  Q_H=\sum_{\calP}\col_\tau(\calL(\calP)),
  \label{eq:QH}
\end{equation}
where $\calP$ runs over the packings on $V$ whose leave has the degree list $d^*$.
\end{lemma}

\begin{proof}
Let $\calP$ be uniform among the $S_n$ systems. Three given points form a block with probability $\frac{n(n-1)}6/\binom n3=\frac1{n-2}$. Two pairs of $R$ with a common point have different third points, since two blocks share at most one point. Let $e,e'$ be disjoint pairs of $R$. The law of $\calP$ does not change under an independent uniform relabelling of the points, so we may fix $\calP$ and replace $e,e'$ by their images. Given the image of $e$, the image of $e'$ is uniform among the $\binom{n-2}2$ pairs disjoint from it, and exactly $\frac{n-1}2-1=\frac{n-3}2$ of these form a block with the third point of the image of $e$. So $e$ and $e'$ have the same third point with probability $\frac{n-3}2/\binom{n-2}2=\frac1{n-2}$. There are $3\binom H4$ such pairs $\{e,e'\}$. Hence, except with probability at most $\varrho$, no block lies inside $R$ and the $m$ third points are distinct. Then the pattern is given by one of the $(N)_m$ injections. Permuting $V$ shows that every injection occurs in the same number $Q_H$ of systems. This proves~\eqref{eq:pattern}.

Remove $R$ from a system counted by $Q_H$. The blocks inside $V$ form a packing, and the blocks that meet $R$ only in $r$ form a matching $M_r$ of $U_r$. These matchings partition the leave of the packing. A point $v=\tau(rr')$ misses exactly $M_r$ and $M_{r'}$. The construction can be reversed.
\end{proof}

The level $I$ of the packings in~\eqref{eq:QH} is given by
\begin{equation}
  6I=N(N-1)-D,\qquad D=\sum_vd^*_v=NH-2m=HL .
  \label{eq:level}
\end{equation}
It is an integer, since $I=\frac{n(n-1)}6-m-\frac{HL}2$. Let $\GG$ be the uniform law on the graphs on $V$ with degree list $d^*$, and define the \emph{transfer factor}
\begin{equation}
  \calR(n,H):=\frac{\Exp_I[\col_\tau(\calL)\mid d=d^*]}{\Exp_\GG[\col_\tau]} .
  \label{eq:transfer}
\end{equation}
It does not depend on $\tau$. Lemma~\ref{lem:pattern} gives, whenever the pinned packings exist and $\varrho\le\tfrac12$,
\begin{equation}
  S_n=(1+O(\varrho))\;\calR(n,H)\;U_H,\qquad
  U_H:=(N)_m\;a_I\;\Prob_I(d=d^*)\;\Exp_\GG[\col_\tau].
  \label{eq:reduction}
\end{equation}

\subsection{The factorization at orders 13 and 15}

For $H=3$ any two pairs of the reserve share a point, so the only way to violate the pattern is a block equal to $R$. This has probability $1/(n-2)$. Therefore
\begin{equation}
  \frac{n-3}{n-2}\,S_n=(N)_3\;a_I\;\Prob_I(d=d^*)\;\Exp_I[\col_\tau(\calL)\mid d=d^*]
  \label{eq:finite-ledger}
\end{equation}
holds exactly for every admissible $n\ge7$ with $N\ge3$. Table~\ref{tab:finite-ledger} lists all factors for $n=13$ and $n=15$. They were obtained by exhaustive enumeration, without using the known values of $S_n$ (Section~\ref{sec:scripts}).

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity ($H=3$) & $n=13$ & $n=15$ \\
\midrule
$N$, $I$ & $10$, $11$ & $12$, $17$ \\
Number of injections $(N)_3$ & $720$ & $1{,}320$ \\
Packings $a_I$ & $339{,}696{,}000$ & $38{,}034{,}283{,}795{,}200$ \\
Packings with leave degrees $d^*$ & $750{,}960$ & $17{,}675{,}703{,}360$ \\
$\Prob_I(d=d^*)$ & $149/67400$ & $32473/69874860$ \\
Graphs with degrees $d^*$ & $171{,}430$ & $91{,}379{,}295$ \\
Colourings of all these graphs & $291{,}900$ & $208{,}047{,}420$ \\
$Q_3$ & $1{,}512{,}000$ & $42{,}155{,}043{,}840$ \\
$\Exp_I[\col_\tau(\calL)\mid d=d^*]$ & $300/149$ & $232336/97419$ \\
$\Exp_\GG[\col_\tau]$ & $4170/2449$ & $660468/290093$ \\
$\calR(n,3)$ & $24490/20711\approx1.1825$ & $16849761812/16085533023\approx1.0475$ \\
Pattern probability $(n-3)/(n-2)$ & $10/11$ & $12/13$ \\
$S_n$ from~\eqref{eq:finite-ledger} & $1{,}197{,}504{,}000$ & $60{,}281{,}712{,}691{,}200$ \\
\bottomrule
\end{tabular}
\caption{The exact factorization~\eqref{eq:finite-ledger}.}
\label{tab:finite-ledger}
\end{table}

For $n=19$ and $H=3$ all factors except one are known exactly. The mean number of triangle decompositions of the complement of a random graph with degrees $d^*$ was estimated by sequential importance sampling with $1.01\times10^8$ samples. This gives $\calR(19,3)=1.0164\pm0.0002$, where the uncertainty is one estimated standard error. We will prove that $\calR(n,H)\to1$ when $H$ grows like a small power of $n$ (Corollary~\ref{cor:transfer}). The values at $H=3$ are not covered by that statement. They illustrate the size of the factor.

\subsection{Evaluation of the constant}
\label{sec:ledger}

We now evaluate $U_H$. We use Theorems~\ref{thm:partial} and~\ref{thm:pin} and the following special case of Proposition~\ref{prop:palette} (see Remark~\ref{rem:reserve-palettes}): if $H\to\infty$ and $H\le N^{1/100}$, then
\begin{equation}
  \Exp_\GG[\col_\tau]=(1+o(1))\,\frac{\bigl(\prod_vd^*_v!\bigr)\,((L-1)!!)^H}{(D-1)!!}\,\ee^{(H-1)/4}.
  \label{eq:col-mean}
\end{equation}
The proofs of these results do not depend on the present section.

\begin{proposition}
\label{prop:ledger}
Fix $0<\alpha<\frac1{100}$. If $n\to\infty$ is admissible and $H\asymp n^\alpha$, then
\begin{equation}
  \log U_H=L_n+cn+C_0+o(1).
  \label{eq:ledger}
\end{equation}
\end{proposition}

\begin{proof}
Write $\lambda=\log N$ and $\eta=\log H$. All errors below are $o(1)$, since $H^4=o(N)$ up to powers of $\log N$. By~\eqref{eq:level}, $Q:=I/B_N=1-p$ with
\[
  p=\frac D{N(N-1)}=\frac{H(N-H+1)}{N(N-1)},\qquad \log p=\eta-\lambda-\frac{H-2}N+O\Bigl(\frac{H^2}{N^2}\Bigr).
\]

\emph{The packings.} Theorem~\ref{thm:partial}(ii) applies with any $\kappa_0<\alpha$, since $N(1-Q)=D/(N-1)\sim H$. Stirling's formula in~\eqref{eq:partial-count}, with $\binom N3/B_N=N-2$ and $B_N-I=D/6$, gives
\begin{equation}
\begin{split}
  \log a_I={}&I\bigl(\log(N-2)-\log Q-2\bigr)-\tfrac D2\log p-\tfrac12\log(2\pi I)-\tfrac32\log p\\
   &+(N+1)f(Q)+\gpk(Q)+o(1).
\end{split}
\label{eq:aI-stirling}
\end{equation}
Here $6I=N^2-N-NH+H^2-H$. We expand each term.
\begin{align*}
  I\log(N-2)&=I\lambda-\tfrac N3+\tfrac H3+o(1),\\
  -I\log Q&=B_N\bigl(p-\tfrac12p^2\bigr)+o(1)=\tfrac16(NH-H^2+H)-\tfrac1{12}H^2+o(1),\\
  -2I&=-\tfrac13(N^2-N)+\tfrac13(NH-H^2+H),\\
  -\tfrac D2\log p&=\tfrac D2(\lambda-\eta)+\tfrac12H(H-2)+o(1),\\
  -\tfrac12\log(2\pi I)&=-\lambda-\tfrac12\log\tfrac\pi3+o(1),\\
  (N+1)f(Q)&=(N+1)\bigl(\tfrac5{12}-\tfrac12\log2\bigr)-\tfrac H{12}+o(1),\\
  -\tfrac32\log p+\gpk(Q)&=-\tfrac12(\eta-\lambda)+\log2-\tfrac{11}{72}+o(1).
\end{align*}
In the sixth line we used $f(1)=\frac5{12}-\frac12\log2$ and $f'(1)=\frac16c_1(1)=\frac1{12}$, and in the last line~\eqref{eq:g-limit}. The sum is
\begin{equation}
\begin{split}
  \log a_I={}&\tfrac16N^2(\lambda-2)
   +N\Bigl[\bigl(\tfrac H3-\tfrac16\bigr)\lambda-\tfrac H2\eta+\tfrac H2+\tfrac5{12}-\tfrac12\log2\Bigr]\\
   &+m\bigl(\eta-\tfrac23\lambda\bigr)-\tfrac{H^2}{12}-\tfrac H4-\tfrac12\log(2\pi NH)
   +\log2+\tfrac12\log3+\tfrac{19}{72}+o(1).
\end{split}
\label{eq:aI-expanded}
\end{equation}
The rational constant is $\frac5{12}-\frac{11}{72}=\frac{19}{72}$.

\emph{Pinning and colouring.} The factorials of the degrees cancel between $P_0$ in~\eqref{eq:pin-P0} and~\eqref{eq:col-mean}. With $D!/(D-1)!!=D!!$ we get
\[
  P_0\,\Exp_\GG[\col_\tau]=(1+o(1))\,2^{N-1}D!!\,N^{-D}\,((L-1)!!)^H\,\ee^{(H-1)/4}.
\]
For even $s\to\infty$ we have $\log s!!=\frac s2(\log s-1)+\frac12\log(\pi s)+o(1)$ and $\log(s-1)!!=\frac s2(\log s-1)+\frac12\log2+O(1/s)$. Also $\log D=\eta+\log L$ and $D\log(L/N)=-H(H-1)+o(1)=-2m+o(1)$. Hence
\begin{align}
  \log\bigl(P_0\Exp_\GG[\col_\tau]\bigr)
  &=\bigl(N-1+\tfrac H2\bigr)\log2+\tfrac D2\log\tfrac{DL}{N^2}-D+\tfrac12\log(\pi D)+\tfrac{H-1}4+o(1)\notag\\
  &=\bigl(N-1+\tfrac H2\bigr)\log2+\bigl(\tfrac{NH}2-m\bigr)\eta-NH+\tfrac12\log(\pi NH)+\tfrac{H-1}4+o(1).
  \label{eq:P0C}
\end{align}
In the second line the terms $D\log(L/N)=-2m+o(1)$ and $-D=-NH+2m$ were combined.

\emph{Sum.} Add~\eqref{eq:aI-expanded}, \eqref{eq:P0C}, $\log(N)_m=m\lambda+o(1)$ and $\log(\Prob_I(d=d^*)/P_0)=\frac{H+1}4+o(1)$ from Theorem~\ref{thm:pin}. All terms with $\eta$ cancel, and so do the terms $\log N$ without a factor. We obtain
\begin{equation}
\begin{split}
  \log U_H={}&\tfrac16N^2(\lambda-2)+N\Bigl[\bigl(\tfrac H3-\tfrac16\bigr)\lambda-\tfrac H2+\tfrac5{12}+\tfrac12\log2\Bigr]
    +\tfrac m3\lambda\\
    &-\tfrac{H^2}{12}+\tfrac H4+\tfrac H2\log2+\tfrac{19}{72}+\tfrac12\log\tfrac32+o(1).
\end{split}
\label{eq:U-expanded}
\end{equation}
On the other hand $n=N+H$, $\log n=\lambda+\frac HN-\frac{H^2}{2N^2}+O(H^3/N^3)$ and $n(n-1)=N^2+2NH+H^2-N-H$, so that
\begin{align*}
  L_n+cn={}&\tfrac16\bigl(N^2+2NH-N+2m\bigr)\lambda+\tfrac16NH+\tfrac14H^2-\tfrac16H\\
   &-\tfrac13\bigl(N^2+2NH+H^2-N-H\bigr)+\bigl(\tfrac1{12}+\tfrac12\log2\bigr)(N+H)+o(1).
\end{align*}
Collecting terms, the coefficient of $NH$ is $\frac16-\frac23=-\frac12$, that of $N$ is $\frac13+\frac1{12}+\frac12\log2$, that of $H^2$ is $\frac14-\frac13=-\frac1{12}$, and that of $H$ is $-\frac16+\frac13+\frac1{12}+\frac12\log2=\frac14+\frac12\log2$. So this is the right-hand side of~\eqref{eq:U-expanded} without $\frac{19}{72}+\frac12\log\frac32$.
\end{proof}

By~\eqref{eq:reduction} and Proposition~\ref{prop:ledger}, Theorem~\ref{thm:main} is equivalent to $\calR(n,H)\to1$ for one sequence $H\asymp n^\alpha$. We do not prove this directly. In Section~\ref{sec:three} we show that $S_n\sim U_k$ for a reserve of $k$ points, by an argument that starts from a reserve of $3k$ points.


\section{Partial Systems}
\label{sec:partial}

This section proves Theorem~\ref{thm:partial}. We begin with an exchange operation at two points. It yields the concentration estimates that are needed here and in Section~\ref{sec:pinning}.

\subsection{Exchange at two points}
\label{sec:exchange}

Let $\Omega_l=\Omega_l(N)$ be the set of packings with $l$ blocks on $[N]$. For $\calP\in\Omega_l$ and distinct points $y,z$, let $\mathcal M_y$ be the set of pairs $uu'$ with $\{y,u,u'\}\in\calP$, omitting the block through $y$ and $z$ if there is one, and define $\mathcal M_z$ in the same way. These are matchings on $[N]\setminus\{y,z\}$. Their union is a disjoint union of alternating cycles, alternating paths and isolated points. A point $w\ne y,z$ is an end of a nontrivial path if and only if exactly one of the pairs $yw$, $zw$ is uncovered. This is clear if $\{y,z,w\}\notin\calP$, and if $\{y,z,w\}\in\calP$, then $w$ is isolated and both pairs are covered. To \emph{flip} a path means to exchange $y$ and $z$ in all blocks that correspond to its edges.

\begin{lemma}[Flips]
\label{lem:flip}
Flipping a path gives a packing in $\Omega_l$ with the same paths. It interchanges the status of $yw$ and $zw$ for the two ends $w$ of the path and changes the status of no other pair. If all blocks that contain neither $y$ nor $z$, the block through $y$ and $z$, the cycles with their orientation and the paths without their orientation are given, then all choices of the orientations of the paths occur, each for exactly one packing.
\end{lemma}

\begin{proof}
At an interior point $u$ of a path, both $yu$ and $zu$ are covered before and after the flip. The pairs $uu'$ of the path remain covered. The rest is clear.
\end{proof}

\begin{lemma}[Concentration of linear statistics]
\label{lem:bernstein}
There is an absolute constant $c>0$ with the following property. Let $\Omega_l\neq\emptyset$, let $p=1-l/B_N>0$, and let $\Prob$ be the uniform law on $\Omega_l$. Let $Y=\sum_fc_fA_f$ be a sum over pairs with real coefficients $|c_f|\le1$. Put $v=p\sum_f|c_f|$. If $v>0$, then for all $u\ge0$
\[
  \Prob\bigl(|Y-\Exp Y|\ge u\bigr)\le2\exp\bigl(-c\min\{u^2/v,\,u\}\bigr).
\]
If $v=0$, then $Y=0$ identically and the tail probability is zero for $u>0$ and one for $u=0$.
\end{lemma}

\begin{proof}
If $v=0$, then $c_f=0$ for every $f$ and the assertion is immediate; assume $v>0$. For $|t|\le1$ let $\Exp_t$ be the expectation under the law with density proportional to $\ee^{tY}$. Let $y,z,w$ be distinct. Flipping the path that ends in $w$ is a bijection between the packings with $A_{yw}=1$, $A_{zw}=0$ and those with $A_{yw}=0$, $A_{zw}=1$. It changes the status of four pairs, so $Y$ changes by at most $4$. Hence $\Exp_t[A_{yw}(1-A_{zw})]\le\ee^{4|t|}\,\Exp_t[A_{zw}(1-A_{yw})]$, and therefore $\Exp_tA_{yw}\le\ee^{4|t|}\,\Exp_tA_{zw}$. Any two pairs are connected by at most two such steps. So $\Exp_tA_f\le\ee^{8|t|}\,\Exp_tA_{f'}$ for all pairs $f,f'$. The average of $\Exp_tA_f$ over all $f$ is exactly $p$. We conclude that $\ee^{-8|t|}p\le\Exp_tA_f\le\ee^{8|t|}p$ for every $f$, and $|\Exp_tY-\Exp Y|\le C|t|v$. Since $\frac{\dd}{\dd t}\log\Exp\,\ee^{t(Y-\Exp Y)}=\Exp_tY-\Exp Y$, we get $\log\Exp\,\ee^{t(Y-\Exp Y)}\le Ct^2v$ for $|t|\le1$. Apply Markov's inequality with $|t|=\min\{1,u/(2Cv)\}$.
\end{proof}

\begin{lemma}[From rectangles to the norm]
\label{lem:norm}
Let $X$ be a real symmetric $N\times N$ matrix and $K_0>0$. If $|\sum_{u\in S,v\in T}X_{uv}|\le K_0\sqrt{|S||T|}$ for all $S,T\subseteq[N]$, then $\|X\|\le CK_0\log(2N)$ with an absolute constant $C$.
\end{lemma}

\begin{proof}
Let $a,b$ be unit vectors. Splitting them into positive and negative parts, we may assume that they are nonnegative. Then
\begin{align*}
  \Bigl|\sum_{u,v}a_uX_{uv}b_v\Bigr|&=\Bigl|\int_0^\infty\!\!\int_0^\infty\sum_{u:a_u>s}\,\sum_{v:b_v>s'}X_{uv}\,\dd s\,\dd s'\Bigr|\\
  &\le K_0\int_0^\infty|\{u:a_u>s\}|^{1/2}\dd s\int_0^\infty|\{v:b_v>s'\}|^{1/2}\dd s'.
\end{align*}
If $a_{(1)}\ge a_{(2)}\ge\cdots$ are the entries of $a$ in decreasing order, then the first integral is $\sum_ia_{(i)}(\sqrt i-\sqrt{i-1})\le(\sum_i(\sqrt i-\sqrt{i-1})^2)^{1/2}=O(\sqrt{\log(2N)})$ by the Cauchy--Schwarz inequality.
\end{proof}

\subsection{Correlations of uncovered pairs}

Fix $\kappa_0\in(0,1)$. We take expectations under the uniform law at a nonempty level $l$ and put
\[
  q=l/B_N,\qquad p=1-q,\qquad h=p(N-1),\qquad \nu=\frac1{N-2}.
\]
For a pair $f$ let $A_f$ be the indicator that $f$ is uncovered, so $\Exp A_f=p$. Put
\[
  \theta_f:=\frac{A_f}{p}-1,\qquad \theta_G:=\prod_{f\in G}\theta_f,\qquad
  \Phi(G):=\Exp\theta_G,\qquad \rho(F):=\frac{\Prob(F\subseteq\calL(\calP))}{p^{|F|}}.
\]
Here $G$ and $F$ are sets of pairs, regarded as simple graphs without isolated vertices, and $|G|$ is the number of edges. By symmetry $\Phi(G)$ and $\rho(F)$ depend only on isomorphism types. We have $\Phi(\emptyset)=1$ and $\Phi(G)=0$ for $|G|=1$. Let $P_3$ be the path with two edges. Counting pairs consisting of a partial system and a triangle that can be added to it gives the exact identity
\begin{equation}
  \frac{(l+1)a_{l+1}}{a_l\binom N3p^3}=\rho(K_3)=1+3\Phi(P_3)+\Phi(K_3).
  \label{eq:rho-K3}
\end{equation}
Write $p^+,q^+$ for the densities at level $l+1$, and
\begin{equation}
  \omega:=\frac{p-p^+}{p^+}=\frac{6}{N(N-1)p^+},\qquad
  \theta_f^+:=\frac{A_f}{p^+}-1=\theta_f+\omega(1+\theta_f).
  \label{eq:omega-def}
\end{equation}
When $h\ge N^{\kappa_0}$ we have $p^+>0$ and $\omega\le7/(Nh)$ for large $N$. Lemma~\ref{lem:rare-subgraphs} below gives nonemptiness also at $l+1$, since $h$ decreases by $6/N$ per step. Its proof uses only Section~\ref{sec:exchange} and the counting identity~\eqref{eq:rho-K3} from the preceding arguments. An estimate is \emph{uniform} if it holds uniformly over all levels with $h\ge N^{\kappa_0}$. Constants may depend on $\kappa_0$ and on the sizes of the graphs.

\begin{theorem}[Order of the correlations]
\label{thm:correlations}
Uniformly $|\Phi(G)|\le C_GN^{-\lceil|G|/3\rceil}$ for every fixed nonempty $G$. Moreover, for every $K$, $\Phi(G)$ is a polynomial in $\nu$ and $\omega$, whose coefficients are polynomials in $q$, $(1+q)^{-1}$ and $(1+2q)^{-1}$ with rational coefficients, up to an error $O(N^{-K})$.
\end{theorem}

One block covers three pairs, which explains the exponent. The coefficients have no pole at $p=0$, and this is why the result holds down to small densities.

\subsection{A closed linear identity}

For sets $G,S$ of pairs and a pair $e=yz\notin G$ define averages over all triangles $T$ in $K_N$, and over all points $w\ne y,z$, by
\begin{align*}
  \mathsf X(S)&:=\avg_{T}\,(-1)^{|T\cap S|}\,\Exp\Bigl[\prod_{f\in T}(1+\theta_f)\prod_{f\in S\setminus T}\theta_f^+\Bigr],\\
  \mathsf Y(G,e)&:=\avg_{w\ne y,z}(-1)^{|T_w\cap G|}\,\Exp\Bigl[\prod_{f\in T_w}(1+\theta_f)\prod_{f\in G\setminus T_w}\theta_f^+\Bigr],
  \qquad T_w:=\{yz,yw,zw\}.
\end{align*}

\begin{lemma}[Loop identity]
\label{lem:loop}
If $\Omega_{l+1}\ne\emptyset$ and $p^+>0$, then for all $G$ and all $e\notin G$
\begin{equation}
  q^+\,\mathsf X(G)-p^+\,\mathsf X(G\cup\{e\})=q^+\,\mathsf Y(G,e).
  \label{eq:loop}
\end{equation}
\end{lemma}

\begin{proof}
Removing a block $T$ from $\calP'\in\Omega_{l+1}$ is a bijection onto pairs $(\calP,T)$ with $\calP\in\Omega_l$ and $T\subseteq\calL(\calP)$. Hence for every function $\varphi$ on $\Omega_{l+1}$
\[
  \Exp_{l+1}\bigl[\one\{T\in\calP'\}\varphi(\calP')\bigr]
  =\frac{a_l}{a_{l+1}}\,\Exp_l\bigl[\one\{T\subseteq\calL(\calP)\}\varphi(\calP\cup\{T\})\bigr].
\]
Take $\varphi=\prod_{f\in G}\theta^+_f$. In $\calP\cup\{T\}$ the pairs of $T$ are covered, so their factors are $-1$. Summing over all $T$ and using~\eqref{eq:rho-K3} gives $\Exp_{l+1}\varphi=\mathsf X(G)/\rho(K_3)$. Summing over the triangles $T\supset e$, and using $(l+1)(N-2)/\binom N3=q^+$, gives $\Exp_{l+1}[(1-A_e)\varphi]=q^+\mathsf Y(G,e)/\rho(K_3)$. Finally $1-A_e=q^+-p^+\theta_e^+$. Multiply by $\rho(K_3)$.
\end{proof}

In~\eqref{eq:loop} the unknown ratio $a_{l+1}/a_l$ has cancelled. The identity is linear in the functions $\Phi$ at the single level $l$, and $1/p$ enters only through $\omega$. We also use the two rules
\begin{equation}
  \sum_f\theta_f=0,\qquad \theta_f^2=\frac qp+\Bigl(\frac1p-2\Bigr)\theta_f .
  \label{eq:sum-square-rules}
\end{equation}

For $m\ge2$ let $\mathfrak G_m$ denote any finite combination of terms of the forms below, with coefficients bounded uniformly in $p$. The number of terms and the sizes of the graphs are bounded in terms of $m$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item $\Phi(G')$ with $|G'|\ge m+1$;
  \item $\omega^i\nu^j\,\Phi(G')$ with $i+j\ge1$ and $|G'|\ge m-2i-3j$, where $i,j\in\mathbb Z_{\ge0}$ and $G'$ may be empty.
\end{enumerate}

\begin{lemma}[Leading part]
\label{lem:leading-part}
Let $|G|=m-1$, $e=yz\notin G$, and let $w$ be a point outside $V(G)\cup\{y,z\}$. Then
\begin{equation}
  \Phi(G+yz)+q\,\Phi(G+yw)+q\,\Phi(G+zw)=\mathfrak G_m .
  \label{eq:leading-part}
\end{equation}
Here the coefficients of $\mathfrak G_m$ are polynomials in $q$ with rational coefficients.
\end{lemma}

\begin{proof}
Put $D_\nu:=(1+\nu)(1+2\nu)$ and multiply~\eqref{eq:loop} by $D_\nu^2$ before collecting terms. This makes all weights polynomials in $\nu$. Indeed, given $v$ points, a random triangle meets them in a given set of $t$ points with probability $\binom{N-v}{3-t}/\binom N3$, which is $D_\nu^{-1}$ times a polynomial in $\nu$ divisible by $\nu^t$. A given point $w$ has weight $\nu$ in $\mathsf Y$. Finally $p^+=p-\varpi$ and $q^+=q+\varpi$ with $\varpi:=\frac6{N(N-1)}=6\nu^2/D_\nu$. The average contributes at most one factor $D_\nu^{-1}$, and $p^+$ or $q^+$ contributes at most one more. The products of $D_\nu^2-1$ with the leading terms are of type~(b), since $D_\nu^2-1$ is divisible by $\nu$. We do not write the factor $D_\nu^2$ below.

Let $S$ be $G$ or $G+e$. In $\mathsf X(S)$ consider first the triangles $T$ that share no pair with $S$, and expand $\prod_{f\in T}(1+\theta_f)$. The factor $\prod_{f\in S}\theta_f^+$ is $\theta_S$ plus terms with a factor $\omega^k$, $k\ge1$, and at least $|S|-k\ge m-1-k\ge m-2k$ edges.

\emph{Linear part.} Summed over all $T$, $\sum_T\sum_{f\in T}\theta_f=(N-2)\sum_f\theta_f=0$. So the sum over the $T$ that share no pair with $S$ is minus the sum over the at most $|S|(N-2)$ others, which have total weight $O(\nu^2)$. When $f\notin S$, multiplication by $\theta_f$ adds an edge. For $f\in S$ the triangles containing $f$ have total weight $\varpi$. By~\eqref{eq:sum-square-rules} and $\varpi(1+\omega)/p=\omega$,
\[
  \varpi\,\theta_f\theta_f^+=\omega q+\bigl(\omega(1-2p)+\varpi\omega\bigr)\theta_f ,
\]
so there is no division by $p$. If $k$ of the other factors contribute $\omega$, there remain at least $|S|-1-k\ge m-2(k+1)$ edges, with a factor $\omega^{k+1}$.

\emph{Quadratic and cubic parts.} These have at least $|S|+2\ge m+1$ edges, apart from terms with factors $\omega^k$ that have at least $m+1-k$ edges.

\emph{Triangles that share a pair with $S$.} A triangle sharing exactly one pair removes one edge of $S$, and the total weight of such triangles is $O(\nu^2)$. Sharing two or more pairs fixes all three vertices, so these triangles have total weight $O(\nu^3)$ and remove at most three edges.

Therefore $\mathsf X(G)=\Phi(G)+\mathfrak G_m$ and $\mathsf X(G+e)=\Phi(G+e)+\mathfrak G_m$. In $\mathsf Y(G,e)$ a point $w$ outside $V(G)\cup\{y,z\}$ gives
\[
  \Phi(G)+\Phi(G+yz)+\Phi(G+yw)+\Phi(G+zw)+\mathfrak G_m .
\]
Each of the $O(1)$ other points has weight $\nu$. For such a point at most two pairs of $T_w$ lie in $G$, so at least $m-3$ edges remain, up to factors $\omega^k$ with $k$ further edges lost. Insert all this in~\eqref{eq:loop}. The terms $q^+\Phi(G)$ cancel, and $p^++q^+=1$. Replacing $q^+$ by $q$ in the two remaining coefficients introduces only terms of type~(b), since $D_\nu^2(q^+-q)=6\nu^2D_\nu$. This gives~\eqref{eq:leading-part}.
\end{proof}

\begin{lemma}[Inversion]
\label{lem:inversion}
Every $\Phi(S)$ with $|S|=m\ge2$ is a $\mathfrak G_m$, whose coefficients are polynomials in $q$, $(1+q)^{-1}$ and $(1+2q)^{-1}$ with rational coefficients.
\end{lemma}

\begin{proof}
Write $S=G+e$ and fix $G$. Let $\phi_0$ be the value of $\Phi(G+e)$ when both ends of $e$ lie outside $V(G)$. Let $\phi_y$ be the value when only the end $y$ lies in $V(G)$, and $\phi_{yz}$ the value when both do. Lemma~\ref{lem:leading-part} gives the triangular system
\begin{equation}
  (1+2q)\,\phi_0=\mathfrak G_m,\qquad (1+q)\,\phi_y+q\,\phi_0=\mathfrak G_m,\qquad
  \phi_{yz}+q(\phi_y+\phi_z)=\mathfrak G_m .
  \label{eq:triangular}
\end{equation}
Its diagonal entries are at least $1$ for all $q\in[0,1]$. The right-hand sides have coefficients that are polynomials in $q$ by Lemma~\ref{lem:leading-part}, and solving the system introduces only the factors $(1+q)^{-1}$ and $(1+2q)^{-1}$.
\end{proof}

The terms of type~(a) have coefficients of order one and more edges, so~\eqref{eq:triangular} alone does not determine $\Phi$. We need to know from another source that correlations of many pairs are small.

\begin{proposition}[A priori decay]
\label{prop:apriori}
There are $c=c(\kappa_0)>0$ and constants $C_G$ such that uniformly $|\Phi(G)|\le C_GN^{-c|G|}$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:correlations} from Proposition~\ref{prop:apriori}]
We may assume $c\le1/4$. Put $\beta(m)=\lceil m/3\rceil$. We claim that for each integer $s\ge0$ and every nonempty $G$
\begin{equation}
  |\Phi(G)|\le C_{G,s}\,N^{-\min\{\beta(|G|),\;c|G|+cs\}} .
  \label{eq:bootstrap}
\end{equation}
For $s=0$ this is Proposition~\ref{prop:apriori}. For the step from $s$ to $s+1$ apply Lemma~\ref{lem:inversion} with $m=|G|\ge2$. A term of type~(a) gains $c$ from the additional edge, and $\beta$ is monotone. Consider a term of type~(b) with $G'\ne\emptyset$. Its weight is $O(N^{-(i+j)})$. We have $i+j+\beta(|G'|)\ge\beta(m)$, and
\[
  i+j+c|G'|+cs\;\ge\;cm+cs+(1-3c)(i+j)\;\ge\;cm+c(s+1).
\]
If $G'=\emptyset$, then $m\le2i+3j$ and the weight is $O(N^{-\beta(m)})$. This proves~\eqref{eq:bootstrap}. Taking $s$ large gives the first claim.

For the expansion, substitute Lemma~\ref{lem:inversion} into itself repeatedly. For a term with $d$ factors $\omega,\nu$ and $m'$ remaining edges, the quantity $m'+4d$ increases by at least $1$ in each substitution, since a factor costs at most three edges. Stop when it reaches $4K$, or when no edge or one edge remains. If $m'+4d\ge4K$, then $d+\lceil m'/3\rceil\ge K$ and the term is $O(N^{-K})$ by the first claim. So the procedure ends after finitely many steps. All coefficients in Lemma~\ref{lem:inversion} are free of $\nu$ and $\omega$, so the result is a polynomial in $\nu$ and $\omega$ of the stated form.
\end{proof}

\subsection{Nearly empty and typical configurations}

It remains to prove Proposition~\ref{prop:apriori}. Put $\eta_0=\kappa_0/8$.

\emph{Levels with $q\le N^{-\eta_0}$.} For these levels $1-3q\ge1/2$ for large $N$. If $k$ given pairs are covered, they are covered by $r\ge\lceil k/3\rceil$ distinct blocks. A block that covers exactly one of them can be chosen in $N-2$ ways, and a block that covers more than one in at most one way for each choice of these pairs. At levels $l'\le l$ the mean number of triangles in $\calL(\calP)$ is at least $\binom N3(1-3q)\ge\frac12\binom N3$. Thus $a_{l'-1}/a_{l'}\le2l'/\binom N3$, and any $r$ given blocks occur together with probability at most $(2q/(N-2))^r$. Hence $k$ given pairs are covered with probability $O(q^{\lceil k/3\rceil})$. Since $\theta_f=-1$ on covered pairs and $\theta_f=q/p$ on uncovered ones, $|\Phi(G)|\le\Exp|\theta_G|=O(q^{\lceil|G|/3\rceil})=O(N^{-\eta_0|G|/3})$.

\smallskip
From now on $q\ge\frac12N^{-\eta_0}$ and $h\ge\frac12N^{\kappa_0}$. The factors $\frac12$ could be any smaller positive constants, which allows us to pass to levels that differ by $O(1)$. In Lemmas~\ref{lem:path-count} and~\ref{lem:rare-subgraphs} and Proposition~\ref{prop:many-paths} the constants are uniform over these levels. The levels with smaller $q$ have just been treated. Put
\[
  \varepsilon:=N^{-\kappa_0/4}.
\]

\emph{Typical configurations.} Let $\calT$ be the event that for all distinct $u,v$
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=3em,itemsep=1pt]
  \item $|d_v-h|\le C\sqrt{h\log N}$;
  \item $\bigl||N_A(u)\cap N_A(v)|-hp\bigr|\le C\bigl(\sqrt{hp\log N}+\log N+p\sqrt{h\log N}\bigr)$;
  \item $\|A-pJ\|\le C\sqrt h\,(\log N)^{3/2}$.
\end{enumerate}

\begin{lemma}
\label{lem:typical-partial}
For every $K$ one can choose $C=C(K,\kappa_0)$ such that $\Prob(\calT^c)=O(N^{-K})$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:bernstein} with $Y=d_v$, $\Exp d_v=h$ and $u=C\sqrt{h\log N}$ gives~(T1).

For~(T2) let $v,y,z$ be distinct and put $W=N_A(v)\setminus\{y,z\}$. Fix the data in Lemma~\ref{lem:flip} for the points $y$ and $z$. The orientations of the paths are then independent fair bits. They change neither $W$ nor $s:=|N_A(y)\cap W|+|N_A(z)\cap W|$. The difference of these two numbers is a signed sum over at most $s$ paths with coefficients of absolute value at most $2$. By Hoeffding's inequality it is at most $C\sqrt{(s+1)\log N}$ outside probability $O(N^{-K-3})$. Each of the two numbers differs by at most one from the codegree $C_{vy}$ or $C_{vz}$, where $C_{vy}=|N_A(v)\cap N_A(y)|$. Hence $|C_{vy}-C_{vz}|\le C\sqrt{(C_{vy}+C_{vz}+1)\log N}$ for all $v,y,z$, outside probability $O(N^{-K})$. The average of $C_{vz}$ over $z\ne v$ is $(N-1)^{-1}\sum_{w\in N_A(v)}(d_w-1)=hp+O(p\sqrt{h\log N}+1)$ by~(T1). If $B$ is this average and $D_0$ the range of the codegrees at $v$, comparison of the extremes gives $D_0^2\le C(2B+D_0+1)\log N$. Hence $D_0=O(\sqrt{B\log N}+\log N)$, proving~(T2).

For~(T3) let $S,T\subseteq[N]$ be nonempty with $s=|S|\le t=|T|$. The number $A(S,T)$ is a linear statistic with coefficients in $\{0,1,2\}$, and its mean is $pst-p|S\cap T|$. Lemma~\ref{lem:bernstein} for $\frac12A(S,T)$ gives
\[
  |A(S,T)-pst|\le C_1\bigl(\sqrt{pst\cdot t\log N}+t\log N\bigr)+ps
\]
outside probability $N^{-(K+5)t}$, if $C_1$ is large in terms of $K$. There are at most $N^{2t}$ choices of $S,T$ with given sizes, so this holds for all $S,T$ outside probability $O(N^{-K})$. Since $pt\le2h$, the first term is $O(\sqrt{hst\log N})$. By~(T1) we also have $|A(S,T)-pst|=O(hs)$. If $t\log N\le hs$, then $t\log N\le\sqrt{hst\log N}$, and if $t\log N>hs$, then $hs\le\sqrt{hst\log N}$. The term $ps$ is smaller. So $|A(S,T)-pst|=O(\sqrt{hst\log N})$ in all cases, and Lemma~\ref{lem:norm} gives~(T3).
\end{proof}

The event $\calT^c$ is always negligible: for each required exponent $K$, the constant $C=C(K,\kappa_0)$ in the definition of $\calT$ is chosen accordingly. All sums below are bounded by a fixed power of $N$, and $K$ is chosen after all other parameters. In particular we never condition on $\calT$, and events $\{F\subseteq\calL(\calP)\}$ of small polynomial probability cause no difficulty.

\subsection{Toggling paths of bounded length}
\label{sec:toggling}

Fix $\ell_0:=\lceil12/\kappa_0\rceil$ and $j:=3\ell_0$. For a root $x$ and distinct $a,b\ne x$ let $\mathcal W_{ab}^x(\calP)$ be the set of sequences $\gamma=(a=v_0,v_1,\dots,v_{2j}=b)$ of distinct points different from $x$ such that
\[
  xa\in\calL(\calP),\qquad v_{2r}v_{2r+1}\in\calL(\calP)\ (0\le r<j),\qquad \{x,v_{2r-1},v_{2r}\}\in\calP\ (1\le r\le j).
\]
The \emph{toggle} along $\gamma$ removes the $j$ blocks $\{x,v_{2r-1},v_{2r}\}$ and inserts the $j$ triangles $\{x,v_{2r},v_{2r+1}\}$. The result $\calP^\gamma$ is again in $\Omega_l$, and the reversed sequence belongs to $\mathcal W_{ba}^x(\calP^\gamma)$. So $(\calP,\gamma)\mapsto(\calP^\gamma,\text{reversed }\gamma)$ is an involution that exchanges the two kinds of pairs. Put
\[
  \Supp\gamma:=\{xv_i:0\le i\le2j\}\cup\{v_iv_{i+1}:0\le i<2j\}.
\]
Every pair whose status changes, and every pair of a removed or inserted block, lies in $\Supp\gamma$. The support is the same for the reversed sequence.

\begin{lemma}[Number of paths]
\label{lem:path-count}
Let $\Lambda:=(pqN)^j/(qN)$. On $\calT$, for all distinct $x,a,b$ with $xa\in\calL(\calP)$ and $xb\notin\calL(\calP)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=1pt]
  \item $|\mathcal W^x_{ab}|=\Lambda(1+O(\varepsilon))$;
  \item let $c$ be the third point of the block containing $xb$. For every pair $\pi\notin\{xa,xb,xc,bc\}$, at most $C\varepsilon\Lambda$ of these paths have $\pi$ in their support.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathcal S$ be the set of points covered with $x$, and $s=|\mathcal S|=N-1-d_x$. Let $\mathsf P$ be the permutation matrix on $\mathcal S$ that maps $u$ to the third point of the block containing $xu$. By~(T1), $s=qN(1+O(\varepsilon))$. Put $M:=A_{\mathcal S\mathcal S}/(ps)$. For $u\in\mathcal S$ the row sum of $M$ is $(d_u-|N_A(u)\cap N_A(x)|)/(ps)$. By~(T1), (T2) and $h-hp=hq$ it equals $1+O(\varepsilon)$, since $\sqrt{h\log N}/(hq)\le N^{-3\kappa_0/8+o(1)}$. By~(T3), $M=J/s+E$ with $\|E\|\le C\sqrt h(\log N)^{3/2}/(hq)\le\varepsilon$.

\emph{Kernel bounds.} Let $\mathbf X$ be a product of $k\ge1$ copies of $M$ with arbitrary permutation matrices before, after and between them, where $k\le j$. Every entry of $\mathbf X$ is at most $2/(ps)$, because the entries of $M$ are at most $1/(ps)$ and its row and column sums are $1+O(\varepsilon)$. If $k\ge\ell_0$, then every entry of $\mathbf X$ is $(1+O(\varepsilon))/s$. To see this, expand each $M=J/s+E$. The word without $J$ has entries at most $(C\varepsilon)^{\ell_0}\le N^{-2}$. In any other word each maximal run of factors $E$ is applied to a constant vector on at least one side. Since $E\one$ and $\one^TE$ are $O(\varepsilon)$ entrywise and the absolute row and column sums of $E$ are at most $3$, such a word has entries $O(\varepsilon)/s$ if it contains an $E$. The word of all $J$'s has entries $1/s$.

\emph{Walks.} If we drop the condition that the points are distinct, the number of sequences is
\[
  (ps)^j\bigl[r_a\mathsf P(M\mathsf P)^{j-1}\bigr]_b,\qquad r_a:=A_{a,\mathcal S}/(ps).
\]
The vector $r_a$ has total mass $1+O(\varepsilon)$ by~(T1) and~(T2), and $j-1\ge\ell_0$. So this number is $(ps)^js^{-1}(1+O(\varepsilon))=\Lambda(1+O(\varepsilon))$.

\emph{Repetitions.} Since $a\notin\mathcal S$, a repeated point means that two of the $j$ pairs $\{v_{2r-1},v_{2r}\}$ coincide, say those with indices $r<r'$. Put $\mathbf R=M\mathsf P$, $\alpha=r_a\mathsf P$ and $d=r'-r$. The second of the two even points is $\mathsf P^\tau u$ with $\tau\in\{0,1\}$, where $u=v_{2r}$ is the first. For given $r,r',\tau$ the number of these walks, divided by $(ps)^j$, is
\[
  \sum_u(\alpha\mathbf R^{r-1})_u(\mathbf R^d)_{u,\mathsf P^\tau u}(\mathbf R^{j-r'})_{\mathsf P^\tau u,b}
  \;\le\;\max_u(\mathbf R^d)_{u,\mathsf P^\tau u}\;\bigl(\alpha\mathbf R^{r-1}\mathsf P^\tau\mathbf R^{j-r'}\bigr)_b .
\]
The two factors are entries of kernels with $d\ge1$ and $j-d\ge1$ steps, where the second count includes the initial row $r_a$. Both are at most $2/(ps)$. Since $j=3\ell_0$, either $d\ge\ell_0$ or the second kernel contains at least $\ell_0$ factors $M$ besides the initial row, so one of the two is at most $2/s$. The product is $O(1/(ps^2))$, against a total of order $1/s$. So these walks form a share $O(1/(ps))=O(\varepsilon)$ of the total. This proves~(i).

For~(ii), note that $a,b$ are not consecutive on the path, and neither are $a,c$, as $j\ge2$. So $\pi$ determines, up to two choices, a point $v\notin\{a,b,c\}$ of the path, which lies in the pair with some index $r\le j-1$. If $v=v_{2r-1}$, we replace it by its mate $v_{2r}=\mathsf Pv$, which is determined by $v$. The number of such walks is at most $(ps)^j$ times a sum of $O(1)$ products of a kernel from $a$ to $v$ with $r\ge1$ steps and a kernel from $v$ to $b$ with $j-r\ge1$ steps. Again one factor is at most $2/s$ and the other at most $2/(ps)$.
\end{proof}

\begin{lemma}[Rare subgraphs]
\label{lem:rare-subgraphs}
Uniformly $\rho(F)=1+O(\varepsilon)$ for every fixed $F$. All levels with $h\ge\frac12N^{\kappa_0}$ are nonempty. For distinct triangles $T_1,\dots,T_r$ and a set $F$ of pairs, with $r$ and $|F|$ bounded,
\begin{equation}
  \Prob(T_1,\dots,T_r\in\calP,\;F\subseteq\calL(\calP))=O\bigl(N^{-r}p^{|F|}\bigr).
  \label{eq:blocks-and-pairs}
\end{equation}
\end{lemma}

\begin{proof}
Work first at a nonempty level and induct on $|F|$, starting with $\rho(\emptyset)=1$. Let $xa\notin F$ and $b\notin V(F)\cup\{x,a\}$. Consider the sum of $\one\{F\subseteq\calL(\calP)\}$ over all $\calP$ and all $\gamma\in\mathcal W_{ab}^x$ with $\Supp\gamma\cap F=\emptyset$, minus the same sum over $\gamma\in\mathcal W_{ba}^x$. By the involution it is zero. Now let $\pi\in\Supp\gamma\cap F$. On a nonzero indicator term $\pi$ is uncovered. It is different from $xa$ and $xb$, so it is not one of the exceptional pairs in Lemma~\ref{lem:path-count}(ii), of which the last three lie in a block. So these paths are a share $O(\varepsilon)$. Divide by $|\Omega_l|p^{|F|+1}\Lambda$ and apply Lemma~\ref{lem:path-count}(i). The two leading indicators on the event $F\subseteq\calL$ have difference $A_{xa}(1-A_{xb})-A_{xb}(1-A_{xa})=A_{xa}-A_{xb}$. Thus
\[
  |\rho(F+xa)-\rho(F+xb)|\le C\varepsilon\bigl(\rho(F+xa)+\rho(F+xb)\bigr)+O(N^{-10}).
\]
By~(T1) the average of $\rho(F+xb)$ over $b$ is $(1+O(\varepsilon))\rho(F)+O(N^{-10})$. Hence $\rho(F+xa)=(1+O(\varepsilon))\rho(F)+O(N^{-10})$.

In particular $\rho(K_3)>0$ at every such level. For smaller $q$ we saw above that the mean number of triangles that can be added is positive. So by~\eqref{eq:rho-K3} and induction on $l$ all levels with $h\ge\frac12N^{\kappa_0}$ are nonempty. For $l\ge1$, \eqref{eq:rho-K3} at level $l-1$ now gives $a_{l-1}/a_l=O(q/(Np^3))$. A bounded shift downwards changes $p$ by $O(N^{-2})=o(p)$, and if $q$ falls below the cutoff then $\rho(F)\le p^{-|F|}=O(1)$ suffices. For~\eqref{eq:blocks-and-pairs} we may assume that the triangles are edge-disjoint and share no pair with $F$, and that $r\le l$. Otherwise the probability is zero. Removing them shows that the probability is $\frac{a_{l-r}}{a_l}\Prob_{l-r}(F\cup\bigcup T_i\subseteq\calL)=O\bigl((Np^3)^{-r}\cdot p^{3r+|F|}\bigr)$.
\end{proof}

\subsection{Many paths at once}

\begin{proposition}
\label{prop:many-paths}
Let $x_ia_i$ and $x_ib_i$ $(i\in\mathcal I)$ and the pairs in $F$ be distinct pairs, where the points $b_i$ are distinct from each other and from all other labels. Put $\Delta_i:=(A_{x_ia_i}-A_{x_ib_i})/p$ and $\widehat A_F:=\prod_{f\in F}(A_f/p)$. Then, uniformly for bounded $|\mathcal I|$ and $|F|$,
\begin{equation}
  \Bigl|\Exp\Bigl[\widehat A_F\prod_{i\in\mathcal I}\Delta_i\Bigr]\Bigr|\le C\varepsilon^{c_*|\mathcal I|},\qquad c_*=\frac1{8(j+1)} .
  \label{eq:many-paths}
\end{equation}
\end{proposition}

\begin{proof}
At the root $x_i$ put $N_i:=(|\mathcal W_{a_ib_i}|-|\mathcal W_{b_ia_i}|)/(p\Lambda)$ and $\xi_i:=N_i-\Delta_i$. As
\[
  \Delta_i=\frac{A_{x_ia_i}(1-A_{x_ib_i})-A_{x_ib_i}(1-A_{x_ia_i})}{p},
\]
Lemma~\ref{lem:path-count}(i) gives $|\xi_i|\le C\varepsilon(A_{x_ia_i}+A_{x_ib_i})/p$ on $\calT$. Expand $\prod\Delta_i=\prod(N_i-\xi_i)$ over the set $\mathcal R$ of indices that take $N_i$.

If $|\mathcal R|\le|\mathcal I|/2$, use the bound for $\xi_i$ and $|N_i|\le C(A_{x_ia_i}+A_{x_ib_i})/p$. By Lemma~\ref{lem:rare-subgraphs} the term is $O(\varepsilon^{|\mathcal I|/2})$.

If $|\mathcal R|>|\mathcal I|/2$, expand the remaining factors as $\xi_i=N_i-\Delta_i$. This gives terms
\begin{equation}
  \Exp\Bigl[\widehat A_F\prod_{i\in\mathcal R'}N_i\prod_{i\in\mathcal I\setminus\mathcal R'}\Delta_i\Bigr],\qquad \mathcal R'\supseteq\mathcal R .
  \label{eq:signed-systems}
\end{equation}
Such a term is a signed sum over systems $(\calP;\gamma_i,i\in\mathcal R')$, divided by $(p\Lambda)^{|\mathcal R'|}|\Omega_l|$. The sign $\sigma_i=\pm1$ records whether $\gamma_i$ starts at $a_i$ or at $b_i$. Let $E_0$ consist of $F$ and all pairs $x_ka_k$, $x_kb_k$ with $k\notin\mathcal R'$. We say that $i\in\mathcal R'$ \emph{conflicts} if $\Supp\gamma_i$ meets $E_0$ or some $\Supp\gamma_k$ with $k\ne i$.

\emph{Exact cancellation.} Suppose that some index does not conflict. Take the smallest one, $i$, and toggle $\gamma_i$. The other paths remain valid, because all their pairs and blocks avoid $\Supp\gamma_i$. No support changes, so the same index is found again. The factors $\Delta_k$ and $\widehat A_F$ do not change, and $\sigma_i$ changes sign. Thus cancellation holds on the entire space $\Omega_l$ before we discard any atypical packings.

\emph{Systems in which every index conflicts.} Let $e_i$ be the last point of $\gamma_i$, let $c_i$ be its predecessor and let $T_i=\{x_i,e_i,c_i\}\in\calP$. The \emph{special pairs} of $i$ are the starting pair of $\gamma_i$, which is $x_ia_i$ or $x_ib_i$ and is uncovered, and the three pairs of $T_i$. They are determined by $\calP$ and $\sigma_i$. By Lemma~\ref{lem:path-count}(ii), on $\calT$ at most $C\varepsilon\Lambda$ paths $\gamma_i$ contain a given pair that is not special for $i$. If $i$ conflicts through a pair $\pi$, one of the following holds.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.4em,itemsep=2pt]
  \item The pair $\pi$ is not special for $i$, and it lies in $E_0$ or is special for some $k\ne i$. Then $i$ \emph{pays}: its path contains one of $O(1)$ given pairs that are not special for it.
  \item The pair $\pi$ is special for $i$, lies in $\Supp\gamma_k$ and is not special for $k$. Then $k$ pays in the sense of~(A), and we say that $k$ \emph{serves} $i$.
  \item The pair $\pi$ lies in $\Supp\gamma_i\cap\Supp\gamma_k$ and is special for neither.
  \item The pair $\pi$ is special for $i$, and it lies in $E_0$ or is special for $k\ne i$. The starting pairs are distinct from each other and from the pairs in $E_0$, and as uncovered pairs they lie in no block. So $\pi\subset T_i$, and either $T_i=T_k$ or $T_i$ contains a pair of $E_0$ other than $x_ie_i$. In both cases $T_i$ contains two different given pairs, so it is a block with three prescribed labels.
\end{enumerate}
We count the indices. Those that conflict in the way~(D) are set aside, but they may still pay or serve. Let $r$ be the number of prescribed blocks in~(D). Each contains the distinct pairs $x_ie_i$ of its indices, so~(D) accounts for at most $3r$ indices. Among the other indices no pair is special for two of them, so an index serves at most $|\Supp\gamma|=4j+1$ others in~(B). For~(C) take a spanning forest of the graph of all conflicts of type~(C) on $\mathcal R'$, and choose the paths from the roots outwards. Each index that is not a root must hit one of $O(1)$ pairs of the path chosen before it, not special for it, so it pays. At least half of the non-isolated vertices of this graph are not roots. Let $n_{\rm p}$ be the number of indices that pay by~(A) or as non-roots. Then
\begin{equation}
  |\mathcal R'|\;\le\;n_{\rm p}+(4j+1)n_{\rm p}+2n_{\rm p}+3r\;=\;(4j+4)n_{\rm p}+3r .
  \label{eq:payers}
\end{equation}
Before counting paths, fix the signs, the distinct prescribed blocks, the incidences in~(A) and a rooted forest for~(C). There are boundedly many choices. For $\calP\in\calT$ the number of systems with these data is at most $(C\Lambda)^{|\mathcal R'|}\varepsilon^{n_{\rm p}}$. After division by $(p\Lambda)^{|\mathcal R'|}$ their contribution is at most the expectation of
\[
  C\varepsilon^{n_{\rm p}}\,\one\{\text{the $r$ prescribed blocks are in }\calP\}\;\widehat A_F
  \prod_{i\in\mathcal R'}\frac{A_{\mathrm{st}(i)}}p\prod_{k\in\mathcal I\setminus\mathcal R'}|\Delta_k| ,
\]
where $\mathrm{st}(i)$ is the starting pair of $\gamma_i$. Expand the last product by $|\Delta_k|\le(A_{x_ka_k}+A_{x_kb_k})/p$. In each resulting term the uncovered pairs are distinct and each carries exactly one factor $1/p$, so the expectation of the product without $C\varepsilon^{n_{\rm p}}$ is $O(N^{-r})$ by~\eqref{eq:blocks-and-pairs}. So the systems with these parameters contribute $O(\varepsilon^{n_{\rm p}}N^{-r})=O(\varepsilon^{n_{\rm p}+r})$ to~\eqref{eq:signed-systems}, and $n_{\rm p}+r\ge|\mathcal R'|/(4j+4)\ge|\mathcal I|/(8(j+1))$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:apriori}]
It remains to treat $q\ge\frac12N^{-\eta_0}$. Let $G=\{x_ia_i:1\le i\le m\}$ and $\mathfrak B=[N]\setminus V(G)$. For $b\in\mathfrak B$ let $\Delta_i^{(b)}=(A_{x_ia_i}-A_{x_ib})/p$. Then
\[
  \theta_{x_ia_i}=\avg_{b\in\mathfrak B}\Delta_i^{(b)}+\zeta_i,\qquad
  \zeta_i:=\avg_{b\in\mathfrak B}\theta_{x_ib},\qquad
  |\zeta_i|\le C\varepsilon\ \text{ on }\calT
\]
by~(T1). Expand $\prod_i\theta_{x_ia_i}$ and let $\mathcal I$ be the set of indices that take the first term, so that we average over tuples $(b_i)$. If in a tuple the $b_i$ take $\chi$ fewer values than there are indices, we say that it has $\chi$ coincidences. Such tuples have relative frequency $O(N^{-\chi})$. They may contain $\chi$ repeated factors $A_f/p$, each of which costs a factor $1/p$. So they carry a factor $O((Np)^{-\chi})=O(\varepsilon^\chi)$.

If $|\mathcal I|\le m/2$, the at least $m/2$ factors $\zeta_i$ give $O(\varepsilon^{m/2})$, with Lemma~\ref{lem:rare-subgraphs} for the other factors. If $|\mathcal I|>m/2$, write also $\zeta_i=\avg_b(A_{x_ib}/p)-1$. The new points $b$ are included in the tuple, and coincidences are counted among all its points. If all $b_i$ are distinct, Proposition~\ref{prop:many-paths} applies. For a tuple with $\chi$ coincidences, expand the at most $2\chi$ differences $\Delta_i$ that are involved into their two terms, and apply Proposition~\ref{prop:many-paths} to the others. Since $c_*\le\frac12$, the result is $O(\varepsilon^{\chi+c_*(|\mathcal I|-2\chi)})=O(\varepsilon^{c_*|\mathcal I|})$. In all cases $|\Phi(G)|\le C\varepsilon^{c_*m/2}$.
\end{proof}

This completes the proof of Theorem~\ref{thm:correlations}.

\subsection{Proof of Theorem~\ref{thm:partial}}

\emph{The coefficient of $\nu$.} By Theorem~\ref{thm:correlations}, graphs with more than three edges do not contribute to $\Phi(P_3)$ and $\Phi(K_3)$ at first order. In $\mathsf Y(G,e)$ the constant $\pm\nu$ occurs only when $G\subset T_w$ for some $w\in V(G)$. For $G=\{yv\}$ and $e=yz$ with $z\ne v$, the choice $w=v$ gives $-\nu$, so $(1+q)\Phi(P_3)=q\nu+O(\nu^2/p)$. For $G=P_3$ and $e$ the pair that closes the triangle we get $+\nu$, so $\Phi(K_3)=-q\nu+O(\nu^2/p)$. At this order $\Phi$ vanishes for the other graphs with at most three edges. This gives $c_1(q)=\frac{3q}{1+q}-q$.

\emph{The coefficient of $\nu^2$.} For nonempty $G$ at a fixed density $p>0$ we have $\omega=6\nu^2/p+O(\nu^3)$, and Theorem~\ref{thm:correlations} gives $\Phi(G)=\nu\Phi_1(G)+\nu^2\Phi_2(G)+O(\nu^3)$. We just saw that $\Phi_1(P_3)=q/(1+q)$, $\Phi_1(K_3)=-q$, and $\Phi_1(G)=0$ for all other $G$. Set $\Phi_1(\emptyset)=\Phi_2(\emptyset)=0$. The function $\Phi_2$ vanishes on graphs with one edge or with more than six edges. Let $\sqcup$ denote a disjoint union, and for a triangle $T$ put
\[
  \beta(G)=3\Phi_2(G\sqcup P_3)+\Phi_2(G\sqcup K_3),\qquad
  \delta(G,T)=(-1)^{|G\cap T|}\sum_{S\subseteq T}\Phi_1\bigl((G\setminus T)\cup S\bigr).
\]
Let $|G|\ge1$, $yz\notin G$, and let $w$ be a new point. The coefficient of $\nu^2$ in~\eqref{eq:loop} is
\begin{equation}
\begin{split}
  &\Phi_2(G+yz)+q\,\Phi_2(G+yw)+q\,\Phi_2(G+zw)=q\bigl[\beta(G)-\gamma(G,yz)\bigr]-p\,\beta(G+yz),\\
  &\gamma(G,yz)=\tfrac6p\one\{|G|=1\}+\!\!\sum_{u\in V(G)\setminus\{y,z\}}\!\!\bigl[\delta(G,T_u)-\delta(G,T_w)\bigr]
     +\!\!\sum_{S\subseteq T_w,\,|S|\ge2}\!\!\Phi_2(G\cup S).
\end{split}
\label{eq:second-order}
\end{equation}
For the terms with $T$ disjoint from $G$ one uses the rules~\eqref{eq:sum-square-rules} as in Lemma~\ref{lem:leading-part}. In $\mathsf X(S)$ with $|S|=1$, the triangles that contain the edge of $S$, the repeated factors and the shift contribute the constants $-\varpi$, $-\omega q$ and $+\omega$, where $\varpi=6/(N(N-1))$. Their sum is $\omega p-\varpi=\varpi\omega=O(\nu^3)$, since $\omega=\varpi/p^+$. For $|S|\ge2$ each of these contributions is $O(\nu^3)$ at fixed $p$. As in Lemma~\ref{lem:inversion}, the equations~\eqref{eq:second-order} determine $\Phi_2$, starting with six edges and descending. There are $112$ isomorphism types with two to six edges, and $\Phi_2$ is nonzero on $17$ of them. Table~\ref{tab:second-order} gives the values. That they satisfy~\eqref{eq:second-order} for each of the $601$ choices of a type and an edge is a finite check in the field of rational functions of $q$, which we carried out by computer (Section~\ref{sec:scripts}). The two values that we need are
\begin{equation}
  \frac{2q(q^4-2q^3-7q^2-5q-3)}{(1-q)(1+q)^4}\ \text{ for }P_3,\qquad
  \frac{q^3(q^2+5q-5)}{(1+q)^2}\ \text{ for }K_3,
  \label{eq:phi-second}
\end{equation}
and $c_2=3\Phi_2(P_3)+\Phi_2(K_3)-\frac12c_1^2$ is the function in~\eqref{eq:c1c2}.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lc@{\quad}lc@{}}
\toprule
Edges & $\Phi_2$ & Edges & $\Phi_2$ \\
\midrule
$ab\,ac\,ad\,ae\,bc\,de$;\; $ab\,ac\,bc\,de\,df\,ef$ & $q^2$ &
$ab\,ac\,ad\,de$;\; $ab\,ac\,bd\,de$;\; $ab\,ac\,de\,df$ & $r^2$ \\
$ab\,ac\,ad\,ae\,de$;\; $ab\,ac\,ad\,bc\,de$;\; $ab\,ac\,bc\,de\,df$ & $-qr$ &
$ab\,ac\,bd\,cd$ & $-2q(q+2)r^2$ \\
$ab\,ac\,ad\,bd\,cd$ & $2q^2r$ &
$ab\,ac\,ad$ & $\frac{2(2q+3)r^2}{1+q}$ \\
$ab\,ac\,ad\,ae$ & $3r^2$ &
$ab\,ac\,bd$ & $(q+4)r^2$ \\
$ab\,ac\,ad\,bc$ & $-2(2q+1)r^2$ &
$ab\,cd$ & $-\frac{2q(3-q)}{(1-q)(1+q)}$ \\
\bottomrule
\end{tabular}
\caption{The nonzero values of $\Phi_2$ other than those in~\eqref{eq:phi-second}. Each entry lists representatives by their edges, and $r=q/(1+q)$.}
\label{tab:second-order}
\end{table}

\emph{The error.} By Theorem~\ref{thm:correlations} and~\eqref{eq:rho-K3}, $\log\rho(K_3)$ is, up to $O(N^{-K})$, a truncated polynomial in $\omega$ and $\nu$ with uniformly bounded coefficients. The coefficient identities at fixed densities hold as rational identities in $q$, since each rational $0<q<1$ occurs for infinitely many $N$ (take $N$ divisible by six times its denominator). As $\varpi/p=O(\nu^2/p)=o(\nu)$ uniformly, $\omega=\varpi/(p-\varpi)=6\nu^2/p+O(\nu^3/p)$. Thus the terms in $\nu$, $\nu^2$ and $\omega$ combine to $c_1\nu+c_2\nu^2+O(\nu^3/p)$. The omitted terms are $O(\omega\nu+\nu^3+\omega^2)=O(\nu^3/p)=O(1/(N^2h))$. This proves~(i).

\emph{Part~(ii).} Since $(N-1)(1-Q)\ge\frac12N^{\kappa_0}$, part~(i) applies at all levels $l<I$, with a slightly smaller $\kappa_0$. Take logarithms in~\eqref{eq:partial-ratio} and add over $0\le l<I$. The product of the factors $\binom N3p_l^3/(l+1)$ is exactly the product of the factors before the exponential in~\eqref{eq:partial-count}. Put $\varpi=1/B_N=6/(N(N-1))$. Since $c_1$ is smooth,
\[
  \nu\sum_{l<I}c_1(l\varpi)=\frac\nu\varpi\int_0^Qc_1(q)\,\dd q+O(\nu)
  =(N+1)f(Q)+O(1/N),
\]
because $\nu/\varpi=\frac{N+1}{6}+O(1/N)$ and $\frac16\int_0^Q\frac{q(2-q)}{1+q}\dd q=f(Q)$. Since $c_2$ has a simple pole at $q=1$ and $\nu^2/\varpi=\frac16+O(1/N)$,
\[
  \nu^2\sum_{l<I}c_2(l\varpi)=\gpk(Q)+O\Bigl(\frac{\log N}{N}\Bigr),
\]
where the error of the Riemann sum is $O(\nu^2/p_I)=O(1/(Nh_I))$. The errors in~\eqref{eq:partial-ratio} add up to $O\bigl(\nu^3\sum_{l<I}1/p_l\bigr)=O(\log N/N)$. \qed

\begin{corollary}
\label{cor:variance}
Fix $\kappa_0\in(0,1)$. In a uniform packing with $h\ge N^{\kappa_0}$ the leave degrees satisfy $\Var(d_v)=\frac{2hq}{1+q}+O(1)$.
\end{corollary}

\begin{proof}
Since $d_v$ is a sum of $N-1$ indicators with covariances $p^2\Phi(P_3)$, the variance is $(N-1)pq+(N-1)(N-2)p^2\Phi(P_3)=hq+hpq/(1+q)+O(1)$.
\end{proof}

As $p\to0$ the variance is asymptotic to $h$, as for a Poisson variable with the same mean. Theorem~\ref{thm:pin} shows that the joint law of the degrees nevertheless differs from the corresponding product model.


\section{Pinning the Degrees of the Leave}
\label{sec:pinning}

This section proves Theorem~\ref{thm:pin}. We fix $0<\kappa<\frac13$, $H\asymp N^\kappa$ and $I$, $D$, $m$, $d^*$ as in the theorem, and we put
\[
  h:=\frac DN=H-\frac{H(H-1)}N,\qquad \pb:=\frac hN .
\]
(In this section the density is normalized by $N$ instead of $N-1$.) Fix a constant $C_0'>0$. We consider degree lists $d$ on $[N]$ with
\begin{equation}
  \sum_id_i=D,\qquad |d_i-h|\le C_0'\sqrt{h\log N},\qquad d_i\equiv N-1\pmod2\quad(1\le i\le N),
  \label{eq:window}
\end{equation}
and write $\Omega(d)$ for the set of packings on $[N]$ whose leave has the degree list $d$. All of them have $I$ blocks. For a nonempty class let $\Prob_d$ and $\Exp_d$ refer to the uniform law on $\Omega(d)$. All estimates below are uniform over the lists~\eqref{eq:window}. Put
\begin{equation}
  \mathsf V:=\sum_i(d_i-h)^2,\qquad \beta:=\frac{\mathsf V}D=O(\log N),\qquad
  \gamma:=-\frac14-\frac\beta{2h},\qquad \epsilon_*:=\frac{h^2}{N^2}.
  \label{eq:V-beta}
\end{equation}

\subsection{Prescriptions and their approximate probabilities}

A \emph{prescription} $\calS=(\calB,F)$ consists of a set $\calB$ of $\nb$ triangles and a set $F$ of $\nf$ pairs, where $\nb$ and $\nf$ are bounded. It is \emph{compatible} if no pair is used twice. We write $\Prob_d(\calS)$ for the probability that all triangles in $\calB$ are blocks and all pairs in $F$ are uncovered. Let $\Gamma$ be the graph of all $3\nb+\nf$ pairs used by $\calS$ and put
\[
  g_i:=\deg_\Gamma i,\quad f_i:=\deg_Fi,\quad r_i:=d_i-f_i,\quad s_i:=r_i-h,\quad \mathsf V_r:=\sum_is_i^2 .
\]
We call $\Gamma_i$ the neighbourhood of $i$ in $\Gamma$. The \emph{weight} of $\calS$ is
\begin{equation}
  w(\calS):=\pb^{\,\nf}N^{-\nb}.
  \label{eq:weight}
\end{equation}
For compatible $\calS$ define
\begin{equation}
\begin{split}
  M(\calS)&:=N^{-\nb}D^{-\nf}\prod_i(d_i)_{f_i},\qquad \widehat M(\calS):=M(\calS)\Bigl(1+\frac{\Psi(\calS)}N\Bigr),\\
  \Psi(\calS)&:=\gamma(\mathsf V_r-\mathsf V)+\frac{\nf}2+\frac{\nf^2-\nf\beta^2}h+\Bigl(\frac32-h\Bigr)\nb\\
  &\qquad+\frac12\sum_i\binom{g_i}2-\#K_3(\Gamma)-\frac12\sum_ig_is_i-\frac1h\sum_{ij\in\Gamma}s_is_j .
\end{split}
\label{eq:Mhat}
\end{equation}
For incompatible $\calS$ all three quantities are zero. When a product of indicators contains the same event twice, it is first reduced to a prescription in which the event occurs once. For compatible prescriptions of bounded size $M(\calS)\asymp w(\calS)$, $\Psi(\calS)=O(h)$ and $\widehat M(\emptyset)=1$. Note that $\widehat M(\calS)$ depends on $\calS$ only through $\Gamma$, the degrees $f_i$ and the numbers $\nb$, $\nf$.

\begin{theorem}[Local law with prescribed degrees]
\label{thm:pinned-law}
Fix $0<\kappa<\frac13$, $C_0'$, and bounds for $\nb$ and $\nf$. Uniformly over all nonempty classes with~\eqref{eq:window} and all prescriptions within these bounds,
\begin{equation}
  \Prob_d(\calS)=\widehat M(\calS)+w(\calS)\,\Ot(h^2/N^2).
  \label{eq:pinned-law}
\end{equation}
\end{theorem}

The probabilities satisfy two exact linear relations, one from the degree of a point and one from the unique block that covers a pair. The function $\widehat M$ satisfies them approximately.

\begin{lemma}[Marginal relations]
\label{lem:marginals}
For compatible $\calS$ of bounded size and every $i$, and for every pair $ij\notin\Gamma$ with $i\ne j$,
\begin{align}
  \sum_{j\notin\Gamma_i\cup\{i\}}\widehat M(\calS+ij)&=r_i\widehat M(\calS)+\Ot\bigl(h\,w(\calS)\,\epsilon_*\bigr),
  \label{eq:marg-L}\\
  \sum_{l\notin\Gamma_i\cup\Gamma_j\cup\{i,j\}}\widehat M(\calS+ijl)&=\widehat M(\calS)-\widehat M(\calS+ij)+\Ot\bigl(w(\calS)\,\epsilon_*\bigr).
  \label{eq:marg-B}
\end{align}
Here $\calS+ij$ prescribes in addition that $ij$ is uncovered, and $\calS+ijl$ that $\{i,j,l\}$ is a block. With $\Prob_d$ in place of $\widehat M$ both relations hold exactly.
\end{lemma}

\begin{proof}
The exact relations are clear. For~\eqref{eq:marg-L} divide by $r_iM(\calS)$. The leading weight of $\calS+ij$ is then $r_j/D$, and
\[
  \sum_{j\notin\Gamma_i\cup\{i\}}\frac{r_j}D=1-\frac1D\Bigl(2\nf+r_i+\sum_{j\in\Gamma_i}r_j\Bigr)
  =1-\frac1N\Bigl(1+g_i+\frac{s_i}h+\frac{2\nf}h+\frac{W_i}h\Bigr),\qquad W_i:=\sum_{l\in\Gamma_i}s_l .
\]
Now consider the increment $\Psi(\calS+ij)-\Psi(\calS)$. For a point $j$ outside $\calS$ it equals
\begin{align*}
  &\gamma\bigl[-2(s_i+s_j)+2\bigr]+\frac12+\frac{2\nf+1-\beta^2}h+\frac{g_i}2-\frac{s_i+s_j-g_i-2}2+\frac{W_i}h-\frac{(s_i-1)(s_j-1)}h .
\end{align*}
It is linear in $s_j$, and the mean of $d_j-h$ with weights $d_j/D$ is $\beta$. The boundedly many other points $j$ have total weight $O(1/N)$ and increments $O(h)$. So the weighted mean of the increment is, up to $O(h/N)$, the same expression with $s_j$ replaced by $\beta$. Since $\gamma=-\frac14-\frac\beta{2h}$, this simplifies to
\[
  1+g_i+\frac{s_i}h+\frac{2\nf}h+\frac{W_i}h .
\]
After division by $N$ it cancels the deficit in the leading weights. The products of the deficit with $\Psi/N$ are $\Ot(h/N^2)$.

For~\eqref{eq:marg-B} divide by $M(\calS)$. Each term has leading weight $1/N$, and the number of terms is $N-2-g_i-g_j+|\Gamma_i\cap\Gamma_j|$. For a point $l$ outside $\calS$ the increment of $\Psi$ is
\[
  \frac32-h+\frac{2g_i+2g_j+3}2-1-|\Gamma_i\cap\Gamma_j|-(s_i+s_j+s_l)-\frac{s_is_j+s_is_l+s_js_l}h .
\]
The mean of $d_l-h$ is zero, so the average increment is, up to $O(h/N)$,
\[
  2+g_i+g_j-|\Gamma_i\cap\Gamma_j|-\frac{(h+s_i)(h+s_j)}h .
\]
After division by $N$ the first terms cancel the missing third points. The last one is $-r_ir_j/D=-M(\calS+ij)/M(\calS)$. Replacing $M(\calS+ij)$ by $\widehat M(\calS+ij)$ costs $O(\pb h/N)=O(\epsilon_*)$ relative to $M(\calS)$.
\end{proof}

\subsection{Concentration with prescribed degrees}

\begin{lemma}
\label{lem:pinned-conc}
For every $K$ there is $C_K$ such that for all nonempty classes with~\eqref{eq:window}, outside probability $O(N^{-K})$ under $\Prob_d$,
\begin{equation}
  \|A-\pb J\|\le C_K\sqrt h\,(\log N)^{3/2},\qquad
  \max_{x\ne y}|N_A(x)\cap N_A(y)|\le C_K\sqrt{h\log N}.
  \label{eq:good}
\end{equation}
\end{lemma}

\begin{proof}
Fix distinct points $y,z$ and use the paths of Lemma~\ref{lem:flip}. A path is of type $0$ if one of its ends is uncovered with $y$ and the other with $z$. It is of type $+$ if both ends are uncovered with $y$, and of type $-$ if both are uncovered with $z$. Let $k_+$ and $k_-$ be the numbers of paths of the last two types. Then
\begin{equation}
  2(k_+-k_-)=d_y-d_z .
  \label{eq:imbalance}
\end{equation}
Flipping a path of type $0$ preserves all degrees. So does flipping one path of type $+$ together with one of type $-$, and this preserves $k_+$ and $k_-$.

Let $T\subseteq[N]$, and let $Y$ be a statistic $\sum_fc_fA_f$ with $0\le c_f\le2$. These moves change the status of at most eight pairs, so $Y$ changes by at most $16$. Let $\Exp_t$ refer to the law on $\Omega(d)$ with density proportional to $\ee^{tY}$, $|t|\le1$. Let $n^+$ be the number of $w\in T\setminus\{y,z\}$ with $A_{yw}=1$, $A_{zw}=0$, and $n^-$ the same number with $y$ and $z$ interchanged. We claim that
\begin{equation}
  \Exp_tn^+\le\ee^{16|t|}\Exp_tn^-+|d_y-d_z|.
  \label{eq:type-compare}
\end{equation}
For the ends of paths of type $0$ the flip of the path is a bijection between the two kinds of marked packings. If $k_+=k_-=0$ this proves~\eqref{eq:type-compare}. Otherwise give each pair of a path of type $+$ and one of type $-$ the weight $1/\max\{k_+,k_-\}$. Flipping both is a weight-preserving bijection. A path of type $+$ has total weight $k_-/\max\{k_+,k_-\}$, so the ends of type $+$ in $T$ are counted with total weight at least their number minus $2(k_+-k_-)^+$, because there are at most $2k_+$ of them. With~\eqref{eq:imbalance} this proves~\eqref{eq:type-compare}. Adding the common neighbours of $y$ and $z$ in $T$ and the at most two omitted points, we get
\begin{equation}
  \Exp_tA(\{y\},T)\le\ee^{16|t|}\,\Exp_tA(\{z\},T)+O(\sqrt{h\log N}).
  \label{eq:row-compare}
\end{equation}

\emph{Rectangles.} Let $S,T\subseteq[N]$ be nonempty with $s=|S|\le t'=|T|$, $Y=A(S,T)$ and $\mu=hst'/N$. The sum $\sum_zA(\{z\},T)=\sum_{w\in T}d_w=ht'+O(t'\sqrt{h\log N})$ is deterministic. Average~\eqref{eq:row-compare} and the inequality with $y$ and $z$ interchanged over $z$, and sum over $y\in S$. This gives $|\Exp_tY-\mu|\le C(|t|\mu+s\sqrt{h\log N})$ for $|t|\le1$. Integrating in $t$ and using Markov's inequality at $|t|=\min\{1,(t'\log N/\mu)^{1/2}\}$, we find that
\[
  |Y-\mu|\le C'\bigl(s\sqrt{h\log N}+\sqrt{\mu t'\log N}+t'\log N\bigr)
\]
outside probability $2N^{-(K+5)t'}$, if $C'$ is large in terms of $K$. There are at most $N^{2t'}$ pairs $(S,T)$ of given sizes. So the bound holds simultaneously for all $S,T$, outside probability $O(N^{-K})$. The case $|S|>|T|$ follows by symmetry. Since also $|Y-\mu|=O(hs)$, the right-hand side can be replaced by $O(\sqrt{hst'\log N})$, as in the proof of Lemma~\ref{lem:typical-partial}. Lemma~\ref{lem:norm} gives the first part of~\eqref{eq:good}.

\emph{Codegrees.} Fix $x$ and condition on the set $T=N_A(x)$. For $y,z\ne x$ allow only the flips above that do not involve a path with end $x$. There is at most one such path. The allowed moves change no pair at $x$, and the excluded path is the same before and after a move. Counting $k_\pm$ without this path changes the deficit in~\eqref{eq:type-compare} by at most $4$. So~\eqref{eq:row-compare} holds conditionally on $T$, for $Y=A(\{y\},T)$ and $0\le t\le1$. Averaging over $z\ne x,y$ and using $\sum_zA(\{z\},T)\le\sum_{w\in T}d_w=O(h^2)$, we get $\Exp_t[Y\mid T]=O(h^2/N+\sqrt{h\log N})=O(\sqrt{h\log N})$. Hence $\log\Exp[\ee^Y\mid T]=O(\sqrt{h\log N})$, and by Markov's inequality $Y\le C_K\sqrt{h\log N}$ outside a negligible probability. Take a union bound over $x$ and $y$.
\end{proof}

We call a packing \emph{good} if~\eqref{eq:good} holds. The constant $K$ will be chosen after all other parameters. We never condition on this event.

\subsection{Alternating chains}

Put $\eta:=h^{-1/3}$ and fix $j:=\lceil120/\kappa\rceil+10$. For a point $x$ let $\mathsf Q_x$ be the matching of all pairs $uu'$ such that $\{x,u,u'\}$ is a block. An \emph{open chain} of length $\ell$ at the \emph{root} $x$ with ends $a',b'$ is a sequence
\[
  a'=u_0,u_1,\dots,u_{2\ell-1}=b'
\]
in which $u_{2i}u_{2i+1}$ is uncovered for $0\le i<\ell$ and $u_{2i-1}u_{2i}\in\mathsf Q_x$ for $1\le i<\ell$. So $\ell$ free steps alternate with $\ell-1$ links. The ends are distinct and different from $x$. The interior points $u_1,\dots,u_{2\ell-2}$ are distinct and avoid a given \emph{forbidden set} $\calX$ that contains $x$, $a'$ and $b'$. We always assume that $|\calX|$ is at most a constant that depends on $j$ and on the sizes of the prescriptions. In particular $\calX$ may contain all points of another chain.

\begin{lemma}[Number of chains]
\label{lem:chain-count}
Let $\ell\in\{j-1,j\}$. In a good packing the number of open chains of length $\ell$ at a given root, with given ends and a given forbidden set, is $(1+O(\eta))h^\ell/N$.
\end{lemma}

\begin{proof}
Drop all pairs of $\mathsf Q_x$ that meet $\calX$, and let $\Sigma$ be the set of points covered by the remaining pairs. The complement of $\Sigma$ consists of $x$, its neighbours in $A$ and $O(1)$ other points, so $s=|\Sigma|=N-O(h)$. For $u\ne x$ we have $\sum_{v\in\Sigma}A_{uv}/h=1+O(\eta)$ by~\eqref{eq:window} and the codegree bound. The matrix $A/h-J/s$ on $\Sigma$ has norm $O(\eta)$ by~\eqref{eq:good}. The links act on $\Sigma$ as a permutation matrix.

Consider products of boundedly many copies of $A_{\Sigma\Sigma}/h$ with arbitrary permutation matrices between them. By the row sums, and since the entries of $A/h$ are at most $1/h$, every entry of a product with at least one factor is $O(1/h)$. For a product with at least $\lceil10/\kappa\rceil$ factors write each factor as $J/s+E$. The word without $J$ has norm $O(\eta^{10/\kappa})=O(N^{-3})$. In any other word, a maximal run of factors $E$ acts on a constant vector on at least one side, and since $E\one=O(\eta)$ entrywise and the absolute row sums of $E$ are bounded, the word has entries $O(\eta/s)$ if it contains an $E$. So all entries of the product are $(1+O(\eta))/s$. The same holds after the first and the last step, which start or end outside $\Sigma$, are attached. If the interior points are only required to lie in $\Sigma$, the number of sequences is therefore $h^\ell(1+O(\eta))/N$.

If an interior point is repeated, then a pair of $\mathsf Q_x$ occurs at two positions $i<i'$, in the same or in the reversed orientation. For fixed $i,i'$ and orientation, bound the kernel between the two occurrences by its largest entry and join the two remaining pieces by the identity or by the matching. The two resulting kernels have $i'-i$ and $\ell-(i'-i)$ free steps. Both numbers are positive and one of them is at least $\lceil10/\kappa\rceil+2$. So these sequences number $h^\ell\cdot O(1/h)\cdot O(1/N)$, a share $O(1/h)$ of the total.
\end{proof}

\subsection{Pairs of toggles}
\label{sec:toggles}

Let $x$ be a point and let $a,b\ne x$ be distinct. A \emph{toggle} at $x$ from $a$ to $b$ requires that $xa$ is uncovered and that there is a sequence of distinct points $a=v_0,v_1,\dots,v_{2j}=b$, different from $x$, such that $v_{2i}v_{2i+1}$ is uncovered and $v_{2i+1}v_{2i+2}\in\mathsf Q_x$ for $0\le i<j$. It removes the $j$ blocks $\{x,v_{2i+1},v_{2i+2}\}$ and inserts the $j$ triangles $\{x,v_{2i},v_{2i+1}\}$, as in Section~\ref{sec:toggling}. Afterwards $xb$ is uncovered and $xa$ is covered, and the reversed sequence describes a toggle from $b$ to $a$ that undoes the operation. The degree of $a$ in the leave decreases by $2$, that of $b$ increases by $2$, and all other degrees remain the same. The last link is $v_{2j-1}b$, where $\{x,b,v_{2j-1}\}$ is the block that covers $xb$. We call $v_{2j-1}$ the \emph{terminal mate} of $b$. So a toggle consists of the free pair $xa$, an open chain of length $j$ from $a$ to the terminal mate, and the terminal link.

To keep the degree list, we combine a toggle at $x$ from $a$ to $b$ with a toggle at another point $y$ from $b$ to $a$. Let $\calS$ be a compatible prescription, called the \emph{base}. We use two comparisons.

\begin{itemize}[leftmargin=1.8em,itemsep=3pt]
  \item \emph{Edge comparison.} Here $xa\notin\Gamma$ is prescribed to be uncovered in addition to $\calS$, and $b$ is a point outside $\calS$ and different from $x,a$. The point $y$ and all interior points of both paths are distinct and \emph{fresh}, that is, different from all points of the base and from all named points.
  \item \emph{Block comparison.} Here $\{x,b,c\}$ is prescribed to be a block in addition to $\calS$, and $a$ is a point outside $\calS$ and different from $x,b,c$. The terminal mate of $b$ at $x$ is then $c$. The point $y$ and all other interior points of both paths are distinct and fresh.
\end{itemize}

In both cases the \emph{forward} configurations require that $xa$ and $yb$ are uncovered, and the \emph{reverse} configurations that $xb$ and $ya$ are uncovered. In the block comparison the reverse configuration has $bc$ as its first free step at $x$, and the next step is a link $cz$.

\begin{lemma}[Paired toggles]
\label{lem:paired}
Applying both toggles is a bijection between the packings in $\Omega(d)$ with a marked forward configuration and those with a marked reverse configuration, for fixed base and fixed $a,b$ (and $c$). It preserves the graph $\Gamma$ of all pairs used by the base and the configuration, the number of prescribed blocks, the number of prescribed free pairs and the degrees $f_i$. Hence the sums of $\Prob_d$ over all forward and all reverse configurations are equal, and the same is true for $\widehat M$.
\end{lemma}

\begin{proof}
All pairs of a path at $x$ are pairs $xv_i$ or $v_iv_{i+1}$. The two paths have only the points $a$ and $b$ in common, and $ab$ is not a step of either. So they use no common pair, and no pair of the base. Each toggle leaves the other path and the base unchanged. The degrees of the leave return to $d$. On each path the blocks together with the prescribed free pairs use exactly the spokes $xv_i$ and the successive pairs $v_iv_{i+1}$ (with $y$ in place of $x$ on the other path). Thus $\Gamma$ is unchanged. Forward, the free pairs of the configuration are $xa$, $yb$ and the $2j$ free steps. Their degree is $2$ at $a$ and at $b$, and $1$ at $x$, $y$ and each interior point. In the reverse configuration they are $xb$, $ya$ and the $2j$ new free steps, with the same degrees. The last statement follows because $\widehat M$ depends only on the data that are preserved.
\end{proof}

\begin{lemma}[Crude bound]
\label{lem:crude}
$\Prob_d(\calS)=O(w(\calS))$ uniformly for prescriptions of bounded size.
\end{lemma}

\begin{proof}
Put $\Lambda=h^j/N$. In the \emph{edge comparison} sum over $b$. Consider a good packing that satisfies the base and has $xa$ uncovered. There are at least $N-O(h)$ choices of $b$ such that $xb$ is covered and its terminal mate is fresh. Then choose $y$ among the $h(1+O(\eta))$ neighbours of $b$ such that $ya$ is covered and its third point is fresh and different from the first terminal mate. By~\eqref{eq:good} at most $O(\sqrt{h\log N})$ choices are lost because $ya$ is uncovered. Only $O(1)$ are lost because of the third point, since different $y$ have different third points with $a$. Both terminal mates are now fixed, and Lemma~\ref{lem:chain-count}, applied first at $x$ and then at $y$, gives $\Lambda^2(1+O(\eta))$ choices of the chains. So the number of forward configurations is at least $cNh\Lambda^2$. In a good packing that satisfies the base the number of reverse configurations is at most $O(h)\cdot O(h)\cdot O(\Lambda^2)$, for $b$, $y$ and the chains. Packings that are not good contribute $O(N^{-K'})$ with $K'$ as large as we want. By Lemma~\ref{lem:paired}
\[
  \Prob_d(\calS+xa)\le C\pb\,\Prob_d(\calS)+O(N^{-K'}).
\]
In the \emph{block comparison} sum over $a$. Forward there are $h(1+O(\eta))$ choices of $a$ with $xa$ uncovered, then at least $\frac12h$ choices of $y$, and $\Lambda^2(1+O(\eta))$ choices of the chains. In reverse there are at most $N$ choices of $a$ and $O(h)$ choices of $y$. The chain at $y$ has $O(\Lambda)$ choices. At $x$ the first step $bc$ and the link $cz$ are forced, and the remaining open chain of length $j-1$ has $O(\Lambda/h)$ choices. Hence
\[
  \Prob_d(\calS+xbc)\le C\,\frac N{h^2}\,\Prob_d(\calS+xb+bc)+O(N^{-K'}).
\]
Removing first the blocks and then the free pairs gives the claim.
\end{proof}

\subsection{Contraction along chains}

Let $\dfc(\calS):=\Prob_d(\calS)-\widehat M(\calS)$ be the \emph{defect} of $\calS$. We extend $\Prob_d$, $\widehat M$ and $\dfc$ linearly to linear combinations of products of events. Suppose that for every fixed size
\begin{equation}
  |\dfc(\calS)|=O(w(\calS)\,\delta),\qquad \epsilon_*\le\delta\le1,
  \label{eq:hyp-delta}
\end{equation}
where the constant may depend on the size. By Lemma~\ref{lem:crude} this holds with $\delta=1$. Put
\[
  \epsilon:=\eta\delta+\epsilon_* .
\]

\begin{proposition}
\label{prop:contraction}
Assume~\eqref{eq:hyp-delta}. Let $\calS$ be a compatible prescription of bounded size and weight $w$, let $\ell\in\{j-1,j\}$, and consider open chains of length $\ell$ at a root $x$ with given ends, whose forbidden set $\calX$ contains all points of $\calS$. Then
\begin{equation}
  \frac N{h^\ell}\sum\dfc(\calS+\text{chain})=\dfc(\calS)+\Ot(w\epsilon),
  \label{eq:contraction}
\end{equation}
where the sum is over all choices of distinct interior points outside $\calX$, and the chain prescribes its $\ell$ free steps and its $\ell-1$ link blocks through $x$.
\end{proposition}

\begin{proof}
Let $e_1,\dots,e_\ell$ be the free steps. For real numbers $\alpha_i$ and $g$
\[
  \prod_{i=1}^\ell\alpha_i=\prod_{i=1}^\ell(\alpha_i-g)+\sum_{\emptyset\ne\mathcal K\subseteq\{1,\dots,\ell\}}(-1)^{|\mathcal K|+1}g^{|\mathcal K|}\prod_{i\notin\mathcal K}\alpha_i .
\]
We use this with $\alpha_i=A_{e_i}/h$ and $g=1/N$. The steps in $\mathcal K$ are called \emph{dummy} steps, and the others \emph{real} steps. The signs satisfy $\sum_{\mathcal K\ne\emptyset}(-1)^{|\mathcal K|+1}=1$. So~\eqref{eq:contraction} follows from two claims. First, each word with $\mathcal K\neq\emptyset$ contributes $\dfc(\calS)+\Ot(w\epsilon)$ without its sign. Secondly, the product of the centred factors $\Tm_{uv}:=A_{uv}/h-1/N$ contributes $\Ot(w\epsilon)$.

\emph{Words with a dummy step.} Choose one dummy step and cancel its factor $1/N$ against the factor $N$ in front. The chain is now cut into two half-chains, each attached to one of the ends. Sum over the interior points one after another, starting at the cut. The point to be summed always lies in exactly one remaining factor.

If this factor is a dummy step, the sum gives $1+O(1/N)$. If it is a real step $uv$ with $u$ retained, then by~\eqref{eq:marg-L} the sum of $\dfc(\calS'+uv)/h$ over all allowed $v$ is $(r_u/h)\dfc(\calS')+\Ot(w(\calS')\epsilon_*)$, where $\calS'$ is the prescription that remains and $r_u/h=1+O(\eta)$. If it is a link with retained point $u$, then $xu\notin\Gamma(\calS')$, because $u$ is a fresh interior point and this was the only link that contains it. By~\eqref{eq:marg-B} the sum of $\dfc(\calS'+xuv)$ over all allowed $v$ is $\dfc(\calS')-\dfc(\calS'+xu)+\Ot(w(\calS')\epsilon_*)$, and $\dfc(\calS'+xu)=O(\pb\,w(\calS')\delta)$. In each case the points $v$ that must be excluded because they are not fresh are bounded in number. For a real step they cost $O(\delta/h)$ relative to $w(\calS')$, even if the pair $uv$ is already prescribed. For a link they cost $O(\delta/N)$.

The number of choices of a point that remains to be summed is at most $N$. It is compensated by the weight of its factor, which is $1/N$ for a dummy step or a link and $\pb/h=1/N$ for a real step. So all errors remain of size $\Ot(w\epsilon)$ after the remaining summations. In the end we obtain $\dfc(\calS)+\Ot(w\epsilon)$.

\emph{The centred product, for $\Prob_d$.} In the rest of the proof the sum is first taken over all \emph{unrestricted} sequences of interior points outside $\calX$, with repetitions allowed. Here $\Tm=A/h-J/N$ has diagonal entries $-1/N$. A dummy step may be a loop, or may coincide with a link or with another step. Dummy steps are counted with multiplicity. A real step that is a loop or that coincides with a link pair gives zero, both for $\Prob_d$ and for $\widehat M$. For a fixed packing the unrestricted sum of the centred products is exactly an entry of the matrix product
\[
  \Tm\,\mathsf Q\,\Tm\,\mathsf Q\cdots\mathsf Q\,\Tm ,
\]
where $\mathsf Q$ is the matching matrix of $\mathsf Q_x$ restricted to the points outside $\calX$. Since $\|\mathsf Q\|\le1$, in a good packing it is at most
\[
  N\Bigl(\frac{C(\log N)^{3/2}}{\sqrt h}\Bigr)^\ell\le N^{-10}
\]
after multiplication by $N$. Multiply by the indicator of $\calS$ and use Lemma~\ref{lem:crude}. On the exceptional set the sum is at most $N^{2\ell}$ in absolute value by counting sequences, so taking $K$ large compared with $\ell$ and the size of $\calS$ gives $O(wN^{-10})$ for the unrestricted sum under $\Prob_d$. The dependence between the links and the leave plays no role, because the bound holds for every good packing.

\emph{Sequences with repeated points.} Consider all unrestricted sequences with a given pattern of coincidences and given choices of real and dummy steps. If a point occurs twice, then the whole link pair occurs twice, in the same or in the reversed orientation, because two different blocks through $x$ share only $x$. Let $r$ be the number of different link pairs and $a:=\ell-1-r$. Let $k'$ be the number of dummy steps and $t$ the number of different real steps, and put $z:=\ell-t-k'$. There are at most $N^{2r}$ sequences. No real step is a pair of $\calS$, since every step contains an interior point. So the total contribution to $N\sum|\Prob_d|$ or $N\sum|\widehat M|$, divided by $w$, is
\begin{equation}
  O\bigl(N\cdot N^{2r}\cdot N^{-r}\,\pb^{\,t}\,N^{-k'}h^{-(\ell-k')}\bigr)=O\bigl(N^{-(a-z)}h^{-z}\bigr).
  \label{eq:repeat-bound}
\end{equation}
Contract every link pair to a point. The steps connect the resulting $r+2$ points, and at most $t+k'$ of them are different, so $t+k'\ge r+1$ and $0\le z\le a$. For sequences with repetitions $a\ge1$, and~\eqref{eq:repeat-bound} is $O(1/h)$. For the defect there is an additional factor $\delta$ by~\eqref{eq:hyp-delta}. Hence the sequences with repetitions contribute $O(w\delta/h)$ to the centred sum of $\dfc$.

\emph{The centred product, for $\widehat M$.} We show that the unrestricted centred sum of $\widehat M$ is $O(wN^{-10})$. For patterns with $a\ge\ell/10$ this follows from~\eqref{eq:repeat-bound}, since $h^{-a}\le N^{-10}$. Let $a<\ell/10$. Call a step \emph{clean} if it lies between two link pairs that each occur only once in the sequence. At most $2a$ positions carry a repeated link pair, so there are at least $\ell-2-4a$ clean steps. The end points of a clean step lie on no other step and not in $\calS$. Fix the points and the choices at all other steps, and sum over the choices between real and dummy at the clean steps. A clean step $uv$ multiplies $M$ by $d_ud_v/D$ if it is real. So its two choices have the factors $\frac1N\cdot\frac{d_ud_v}{h^2}$ and $-\frac1N$. In addition there is the factor $1+\Psi/N$. By~\eqref{eq:Mhat} it is a polynomial of degree at most three in the indicators $\varepsilon_e\in\{0,1\}$ of the events that the clean step $e$ is real. Indeed the $s_i$ and $g_i$ are affine and depend on one indicator each, $\nf$ is affine, each triangle of $\Gamma$ contains at most three clean steps, and $\beta,\gamma,\mathsf V$ are fixed. After multilinear reduction its coefficients are bounded, since each is an alternating sum of boundedly many values of $1+\Psi/N$. In each of its monomials at most three clean steps are fixed, and at each of the others the two choices add up to
\[
  \frac1N\Bigl(\frac{d_ud_v}{h^2}-1\Bigr)=O\Bigl(\frac\eta N\Bigr).
\]
Compared with~\eqref{eq:repeat-bound}, where these steps are counted as dummy steps, we gain $\eta^{\ell-5-4a}\le\eta^{0.6\ell-5}\le N^{-10}$.

\emph{Conclusion.} Write $\Sigma_{\rm inj}$, $\Sigma_{\rm unr}$ and $\Sigma_{\rm rep}$ for the centred sums over sequences without repetition, over all sequences, and over sequences with repetition. Then
\[
  \Sigma_{\rm inj}(\dfc)=\Sigma_{\rm unr}(\Prob_d)-\Sigma_{\rm unr}(\widehat M)-\Sigma_{\rm rep}(\dfc)=O(wN^{-10})+O(w\delta/h)=O(w\epsilon).
\]
This proves the second claim.
\end{proof}

The proposition can be applied to two chains with disjoint interiors one after the other. While the first interior is summed, the points of the second one belong to the forbidden set. The errors add up at constant cost, since $(N/h^\ell)\,N^{2\ell-2}\,\pb^{\,\ell}N^{-(\ell-1)}=1$.

\subsection{Proof of Theorem~\ref{thm:pinned-law}}

We show that~\eqref{eq:hyp-delta} implies the same estimate with $\delta$ replaced by $\Ot(\epsilon)$. We use induction on the number of prescribed blocks and free pairs, starting from $\dfc(\emptyset)=0$. Let $w$ be the weight of the base $\calS$. We append free pairs and blocks to $\calS$ without further notation, so that $\dfc(\calS,xa,yb,xbu)$ prescribes the free pairs $xa,yb$ and the block $\{x,b,u\}$ in addition to $\calS$.

\emph{Free pairs.} Take the edge comparison with fixed $b$. By Lemma~\ref{lem:paired} the sums of $\dfc$ over all forward and over all reverse configurations are equal. Divide by $(h^j/N)^2$ and apply Proposition~\ref{prop:contraction} to both chains. This gives
\begin{equation}
  \sum_{y,u,v}\dfc(\calS,xa,yb,xbu,yav)=\sum_{y,u,v}\dfc(\calS,xb,ya,xau,ybv)+\Ot(w\,\pb h\,\epsilon),
  \label{eq:edge-skeleton}
\end{equation}
where $y,u,v$ are fresh. The error is as stated because the weights sum to $N^3\cdot w\pb^2N^{-2}=w\,\pb h$. Now sum over the third points $u$ and $v$ by~\eqref{eq:marg-B} and then over $y$ by~\eqref{eq:marg-L}, as in the proof of Proposition~\ref{prop:contraction}. Up to $\Ot(w\,\pb h\,\epsilon)$, the left-hand side becomes $d_b\,\dfc(\calS,xa)$ and the right-hand side $r_a\,\dfc(\calS,xb)$, where $r_a=d_a-\deg_Fa$. Both multipliers are $h(1+O(\eta))$. Dividing by $h$ we get
\begin{equation}
  \dfc(\calS,xa)-\dfc(\calS,xb)=\Ot(w\,\pb\,\epsilon).
  \label{eq:edge-diff}
\end{equation}
By~\eqref{eq:marg-L} the average of $\dfc(\calS,xb)$ over the points $b$ outside $\calS$ is $\pb\,\dfc(\calS)+\Ot(w\,\pb\,\epsilon)$. Hence
\begin{equation}
  \dfc(\calS,xa)=\pb\,\dfc(\calS)+\Ot(w\,\pb\,\epsilon).
  \label{eq:edge-step}
\end{equation}

\emph{Blocks.} Take the block comparison with fixed $a$. In the reverse configuration the chain at $x$ after the step $bc$ and the link $cz$ is an open chain of length $j-1$ from $z$ to the terminal mate $u$ of $a$. So the same argument gives
\begin{equation}
  \sum_{y,v}\dfc(\calS,xa,yb,xbc,yav)=\frac1h\sum_{y,z,u,v}\dfc(\calS,xb,bc,ya,xcz,xau,ybv)+\Ot(w\,\pb^2\epsilon).
  \label{eq:block-skeleton}
\end{equation}
The weights are $N^2\cdot w\pb^2N^{-2}$ on the left and $h^{-1}N^4\cdot w\pb^3N^{-3}=w\pb^2$ on the right. The pair $xc$ is not in $\Gamma(\calS)$, because the block $\{x,b,c\}$ is compatible with the base. So~\eqref{eq:marg-B} applies to the sum over $z$ and to the sums over $u$ and $v$. Summing also over $y$ we get
\[
  h\,\dfc(\calS,xa,xbc)=\dfc(\calS,xb,bc)+\Ot(w\,\pb^2\epsilon).
\]
Average over the points $a$ outside $\calS$ by~\eqref{eq:marg-L}, and use~\eqref{eq:edge-step} twice on the right. This gives $h\pb\,\dfc(\calS,xbc)=\pb^2\dfc(\calS)+\Ot(w\,\pb^2\epsilon)$. Since $\pb/h=1/N$,
\begin{equation}
  \dfc(\calS,xbc)=\frac1N\,\dfc(\calS)+\Ot\Bigl(\frac wN\,\epsilon\Bigr).
  \label{eq:block-step}
\end{equation}

By induction, \eqref{eq:edge-step} and~\eqref{eq:block-step} give $\dfc(\calS)=\Ot(w(\calS)\epsilon)$ for all prescriptions of bounded size.

\emph{Iteration.} The parameters are chosen in the following order: $\kappa$ and $C_0'$, then $j$, then the number $\lceil10/\kappa\rceil$ of iterations, then the maximal size of the prescriptions that occur, then the exponent $K$ in Lemma~\ref{lem:pinned-conc}, and finally $N$. Put $\delta_0=1$ and $\delta_{i+1}=\min\{1,(\log N)^{C_i}(\eta\delta_i+\epsilon_*)\}$, where $C_i$ depends on $i$ and on the sizes. The estimate with $\delta_{i+1}$ for prescriptions of size $s$ uses the estimate with $\delta_i$ for prescriptions of size at most $s+8j+10$. So only finitely many sizes occur. After $\lceil10/\kappa\rceil$ iterations $\eta^{10/\kappa}\le N^{-3}$ is smaller than $\epsilon_*$, and~\eqref{eq:pinned-law} follows. \qed

\subsection{Ratios of neighbouring degree classes}

\begin{lemma}
\label{lem:ratio}
Let $d$ and $d'=d+2\one_u-2\one_v$ both satisfy~\eqref{eq:window}, and let $\Omega(d)\ne\emptyset$. Then $\Omega(d')\neq\emptyset$ and
\begin{equation}
  \log\frac{|\Omega(d')|}{|\Omega(d)|}=\log\Upsilon(d')-\log\Upsilon(d)+\Ot\Bigl(\frac{h^2}{N^2}\Bigr),
  \label{eq:ratio}
\end{equation}
where
\begin{equation}
  \Upsilon(d):=\ee^{-\mathsf U(d)}\prod_i\frac1{d_i!},\qquad
  \mathsf U(d):=\frac{\mathsf V}{4N}+\frac{\mathsf V^2}{4N^2h^2}.
  \label{eq:Upsilon}
\end{equation}
\end{lemma}

\begin{proof}
Replacing a block $\{u,x,y\}$ by $\{v,x,y\}$, where $vx$ and $vy$ are uncovered, is a bijection between marked packings in $\Omega(d)$ and packings in $\Omega(d')$ with a marked block $\{v,x,y\}$ such that $ux$ and $uy$ are uncovered. For any pair $xy$ outside $\{u,v\}$ the forward prescription is compatible, so~\eqref{eq:pinned-law} gives it positive probability. Thus $\Omega(d')\ne\emptyset$ and
\[
  |\Omega(d)|\sum_{x,y}\Prob_d(uxy;\,vx,vy)=|\Omega(d')|\sum_{x,y}\Prob_{d'}(vxy;\,ux,uy),
\]
where both sums run over such pairs $xy$. Compare the terms with the same $x,y$. In both prescriptions the graph $\Gamma$ is the same, and $\nb=1$, $\nf=2$. The residual degrees $r_i$ also agree: at $u$ both are $d_u$, at $v$ both are $d_v-2$, and at $x$ and $y$ they are $d_x-1$ and $d_y-1$. The ratio of the leading terms $M$ is $(d_v)_2/(d_u+2)_2$. Let $\vartheta=d_u-d_v+2$. Then $\mathsf V(d')-\mathsf V(d)=4\vartheta$. In the difference of the two values of $\Psi$ only the terms with $\mathsf V$, $\beta$ and $\gamma$ remain. We have $\beta(d')-\beta(d)=4\vartheta/(Nh)$, $\vartheta=\Ot(\sqrt h)$ and $\mathsf V_r-\mathsf V=\Ot(\sqrt h)$, so the difference is $4\gamma\vartheta+\Ot(1/N)$. All prescriptions have weight $\asymp M$. Thus
\[
  \log\frac{|\Omega(d')|}{|\Omega(d)|}=\log\frac{(d_v)_2}{(d_u+2)_2}-\frac\vartheta N-\frac{2\beta\vartheta}{Nh}+\Ot\Bigl(\frac{h^2}{N^2}\Bigr).
\]
On the other hand
\[
  \mathsf U(d')-\mathsf U(d)=\frac\vartheta N+\frac{2\beta\vartheta}{Nh}+\frac{4\vartheta^2}{N^2h^2},
\]
and the last term is $\Ot(1/(N^2h))$.
\end{proof}

By Lemma~\ref{lem:rare-subgraphs}, $a_I>0$. Under the uniform law on all packings with $I$ blocks, the degrees satisfy~\eqref{eq:window} with probability $1-O(N^{-1})$ if $C_0'$ is large enough. This is~(T1) in Lemma~\ref{lem:typical-partial}. (The parity holds because $d_i=N-1-2\cdot\#\{\text{blocks at }i\}$.) So some class with~\eqref{eq:window} is nonempty. To reach a target list, transfer two units from any coordinate in excess to one in deficit. Parity prevents overshooting, so the lists stay in~\eqref{eq:window} and the $\ell^1$ distance decreases by four at each of $O(N\sqrt{h\log N})$ steps. Hence all these classes are nonempty, and adding~\eqref{eq:ratio} along the sequence gives a total error $\Ot(h^{5/2}/N)=o(1)$. Since $d^*$ satisfies~\eqref{eq:window},
\begin{equation}
  \Prob_I(d=d^*)=(1+o(1))\,\frac{\Upsilon(d^*)}{\sum_d\Upsilon(d)},
  \label{eq:normalized}
\end{equation}
where the sum is over all lists with~\eqref{eq:window}.

\subsection{The normalizing sum}

Let $X_1,\dots,X_N$ be independent Poisson variables with mean $H$, each conditioned to have the parity of $H$, and let $S_X=\sum_iX_i$. Put $\sigma=(-1)^H$. Then
\begin{equation}
  \Prob(X_1=d_1,\dots,X_N=d_N)=\Bigl(\frac{2\ee^{-H}}{1+\sigma\ee^{-2H}}\Bigr)^{\!N}H^{\sum d_i}\prod_i\frac1{d_i!}.
  \label{eq:poisson-mass}
\end{equation}

\begin{lemma}
\label{lem:llt}
$\Prob(S_X=D)=(1+o(1))\dfrac2{\sqrt{2\pi NH}}$.
\end{lemma}

\begin{proof}
The variable $X_i$ has the characteristic function $\phi(t)=(\ee^{H(\ee^{\ii t}-1)}+\sigma\ee^{H(-\ee^{\ii t}-1)})/(1+\sigma\ee^{-2H})$. All values of $S_X$ have the parity of $NH$, and so does $D$. Therefore $\Prob(S_X=D)=\frac1\pi\int_{-\pi/2}^{\pi/2}\phi(t)^N\ee^{-\ii tD}\dd t$. On this interval $\phi(t)$ differs from $\ee^{H(\ee^{\ii t}-1)}$ by $O(\ee^{-H})$, and $|\ee^{H(\ee^{\ii t}-1)}|\le\ee^{-cHt^2}$. Replacing $\phi(t)^N$ by $\exp(NH(\ee^{\ii t}-1))$ therefore costs $O(N\ee^{-H})=o((NH)^{-1/2})$ in the integral. Substitute $t=z/\sqrt{NH}$ in the latter integral. Since $NH-D=H(H-1)=o(\sqrt{NH})$ for $\kappa<\frac13$, the integrand tends to $\ee^{-z^2/2}$ and is dominated by $\ee^{-cz^2}$.
\end{proof}

\begin{lemma}
\label{lem:tilt}
Let $\mathcal W$ be the event that $|X_i-h|\le C_0'\sqrt{h\log N}$ for all $i$. If $C_0'$ is large enough, then
\[
  \Exp\bigl[\one_{\mathcal W}\,\ee^{-\mathsf U(X)}\bigm|S_X=D\bigr]=(1+o(1))\,\ee^{-(h+1)/4}.
\]
\end{lemma}

\begin{proof}
By the Chernoff bound for Poisson variables and Lemma~\ref{lem:llt}, $\Prob(\mathcal W^c\mid S_X=D)=o(1)$. For the main estimate an error $o(1)$ is not enough, because the right-hand side is exponentially small in $h$. Let $Z_i=(X_i-h)^2$ if $|X_i-h|\le C_0'\sqrt{h\log N}$ and $Z_i=0$ otherwise. Then $0\le Z_i=O(h\log N)$, and
\[
  \Exp Z_i=\Exp(X_i-h)^2+o(1)=H+(H-h)^2+o(1)=h+o(1),
\]
since $H-h=O(H^2/N)$ and the parity condition changes the first two moments only by $O(H^2\ee^{-2H})$. The truncation costs $o(1)$ by the Chernoff bound and the Cauchy--Schwarz inequality. Choose $\gamma_0>0$ with $1-3\kappa-2\gamma_0>0$. By Hoeffding's inequality
\[
  \Prob\Bigl(\Bigl|\frac1N\sum_i(Z_i-\Exp Z_i)\Bigr|>N^{-\gamma_0}\Bigr)\le2\exp\Bigl(-\frac{cN^{1-2\gamma_0}}{h^2(\log N)^2}\Bigr)=\ee^{-\omega(h)}.
\]
Conditioning on $S_X=D$ costs at most a factor $O(\sqrt{NH})$ by Lemma~\ref{lem:llt}, so the bound remains $\ee^{-\omega(h)}$. On $\mathcal W$ we have $\sum_iZ_i=\mathsf V$. So outside an event of conditional probability $\ee^{-\omega(h)}$, on which $\ee^{-\mathsf U}\le1$, we have $\mathsf V/N=h+o(1)$ on $\mathcal W$, and hence $\mathsf U=\frac h4+\frac14+o(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pin}]
By~\eqref{eq:poisson-mass} and Lemmas~\ref{lem:llt} and~\ref{lem:tilt},
\[
  \sum_d\Upsilon(d)=(1+o(1))\Bigl(\frac{\ee^H}2\Bigr)^{\!N}H^{-D}\cdot\frac2{\sqrt{2\pi NH}}\cdot\ee^{-(h+1)/4}.
\]
For $d=d^*$ we have $\mathsf V=m(H-2-h)^2+(N-m)(H-h)^2=O(H^2)$, so $\mathsf U(d^*)=o(1)$, and
\[
  \prod_vd^*_v!=(H!)^N\,(H(H-1))^{-m}.
\]
Since $H^D=H^{NH-2m}$, the factors with $m$ combine to $(H(H-1))^mH^{-2m}=(1-\frac1H)^m$. As $h=H+o(1)$, \eqref{eq:normalized} gives~\eqref{eq:pin}. For~\eqref{eq:pin-P0} note that by Stirling's formula
\[
  \frac{D!}{N^D}=(1+o(1))\sqrt{2\pi D}\;\ee^{-D}h^D=(1+o(1))\sqrt{2\pi NH}\;\ee^{-NH}H^D,
\]
because $D\log(h/H)=-H(H-1)+o(1)$ and $-D=-NH+H(H-1)$. So $P_0$ is asymptotic to the right-hand side of~\eqref{eq:pin} without the last factor.
\end{proof}

\begin{remark}
\label{rem:kappa}
The condition $\kappa<\frac13$ is used only in Lemmas~\ref{lem:llt} and~\ref{lem:tilt} and in the comparison of~\eqref{eq:pin} with $P_0$, where $H^3=o(N)$ is needed. The sum of the errors in~\eqref{eq:ratio} is $o(1)$ for $\kappa<\frac25$, and all other steps allow larger exponents.
\end{remark}


\section{Colourings of Random Graphs, and Switchings}
\label{sec:colourings}

This section concerns uniformly random graphs. No packings occur. We determine the first two moments of the number of colourings of a random graph by matchings on prescribed supports, we show that the result survives conditioning on disjointness of several graphs, and we prove a spectral gap for switchings.

\subsection{Palette classes}

Let $V$ be a set of $N$ points and let $k\to\infty$ with
\begin{equation}
  k\le N^{1/100}.
  \label{eq:k-range}
\end{equation}
A \emph{palette class} on $V$ with $k$ colours is given by sets $K_v\subseteq[k]$, $v\in V$, called \emph{palettes}, with the following properties:
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=3em,itemsep=1pt]
  \item $|K_v|\ge k-2$ for all $v$, and $K_v=[k]$ for all but $O(k^2)$ points, which are called \emph{exceptional};
  \item every colour $j$ has a support $V_j:=\{v:j\in K_v\}$ of the same even size $L=N-O(k)$.
\end{enumerate}
Let $d_v=|K_v|$ and $D=\sum_vd_v=kL$. Let $\calT$ be the set of all graphs on $V$ with degrees $d_v$, and let $\mu$ be the uniform law on $\calT$. For $G\in\calT$ let $\col(G)$ be the number of ways to write $G$ as a union of edge-disjoint matchings $M_1,\dots,M_k$ such that $M_j$ is a perfect matching of $V_j$.

\begin{proposition}
\label{prop:palette}
Under~\eqref{eq:k-range}, uniformly over all palette classes,
\begin{equation}
  \Exp_\mu[\col]=(1+o(1))\,\frac{\bigl(\prod_vd_v!\bigr)\bigl((L-1)!!\bigr)^k}{(D-1)!!}\,\ee^{(k-1)/4},
  \qquad
  \frac{\Exp_\mu[\col^2]}{(\Exp_\mu\col)^2}=1+o(1).
  \label{eq:palette}
\end{equation}
\end{proposition}

\begin{remark}
\label{rem:reserve-palettes}
For a reserve $R$ of $H$ points and an injection $\tau$ as in Section~\ref{sec:pattern}, the palettes $K_v=\{r\in R:v\in U_r\}$ form a palette class with $k=H$ and $L=N-H+1$. The $\binom H2$ points of $\im\tau$ miss two colours, and $\col=\col_\tau$. So~\eqref{eq:col-mean} is a special case of~\eqref{eq:palette}. In Sections~\ref{sec:three} and~\ref{sec:host} we also need classes in which some points miss only one colour.
\end{remark}

The proof of Proposition~\ref{prop:palette} takes up Sections~\ref{sec:raw} to~\ref{sec:simple}. The positivity of the denominators in the counting identities below follows from the avoidance estimates in Section~\ref{sec:simple}. We use the notation
\[
  \mathsf A:=\prod_vd_v!,\qquad \mathsf B:=((L-1)!!)^k,\qquad \mathsf F:=(D-1)!! .
\]

\subsection{Exact counts with multiple edges}
\label{sec:raw}

A uniform pairing of $D$ labelled points, $d_v$ of them in the bin $v$, is a simple graph with some probability $\mathsf P_0$. Every graph in $\calT$ comes from $\mathsf A$ pairings, so $|\calT|=\mathsf FP_0/\mathsf A$. If $M_1,\dots,M_k$ are independent uniform perfect matchings of $V_1,\dots,V_k$, let $\mathsf P_1$ be the probability that they are edge-disjoint. Then $\sum_{G\in\calT}\col(G)=\mathsf BP_1$.

Two colourings of the same graph $G\in\calT$ define at each point $v$ a permutation $\pi_v$ of $K_v$, which maps the first colour of each edge at $v$ to its second colour. For $a=(i,j)\in[k]^2$ let $V_a:=\{v:i\in K_v,\ \pi_v(i)=j\}$. We call these sets \emph{cells}. The edges with colours $i$ and $j$ form a perfect matching of the cell $V_{(i,j)}$. Conversely, permutations $\pi_v$ of $K_v$ together with a perfect matching of every cell give a graph with two colourings, provided that the matchings of different cells have no edge in common. Let $Z_2$ be the number of families consisting of permutations $\pi_v$ and perfect matchings of all cells, without this proviso. Let $\mathsf P_2$ be the proportion of families that satisfy it. Then $\sum_{G\in\calT}\col(G)^2=Z_2\mathsf P_2$, and
\begin{equation}
  \Exp_\mu[\col]=\frac{\mathsf{AB}}{\mathsf F}\cdot\frac{\mathsf P_1}{\mathsf P_0},\qquad
  \frac{\Exp_\mu[\col^2]}{(\Exp_\mu\col)^2}=\frac{\mathsf FZ_2}{\mathsf{AB}^2}\cdot\frac{\mathsf P_0\mathsf P_2}{\mathsf P_1^2}.
  \label{eq:moments-exact}
\end{equation}
The number of perfect matchings of a cell of size $s$ is $(s-1)!!$ for even $s$ and zero for odd $s$. This is the $s$th moment of a standard Gaussian variable. Let $X$ be a $k\times k$ matrix of independent standard real Gaussian variables, and for $K\subseteq[k]$ put
\[
  \phi_K(X):=\frac{\per X_{K,K}}{|K|!},\qquad \phi:=\phi_{[k]}.
\]
Expanding the product of the permanents over the choices of all $\pi_v$ we get the exact identity
\begin{equation}
  \frac{Z_2}{\mathsf A}=\Exp\prod_v\phi_{K_v}(X).
  \label{eq:gauss-id}
\end{equation}

\subsection{The Gaussian integral}

\begin{lemma}
\label{lem:integral}
With $t=\sqrt{L/k}$,
\begin{equation}
  \frac{Z_2}{\mathsf A}=(1+o(1))\,t^D\,\ee^{-D/2}\,2^{(2k-1)/2}\left(\frac{k-1}{k-2}\right)^{(k-1)^2/2},
  \label{eq:integral}
\end{equation}
and consequently
\begin{equation}
  \frac{\mathsf FZ_2}{\mathsf{AB}^2}=(1+o(1))\left(\frac{k-1}{k-2}\right)^{(k-1)^2/2}.
  \label{eq:raw-ratio}
\end{equation}
\end{lemma}

\begin{proof}
Substitute $X=tY$. The product in~\eqref{eq:gauss-id} is homogeneous of degree $D$, so after removing $t^D$ we must integrate $\exp(-t^2\|Y\|_F^2/2)\prod_v\phi_{K_v}(Y)$ with respect to $(2\pi)^{-k^2/2}\dd X$. Note that $t^2k^2=D$.

\emph{Step 1: a global bound for permanents.} Let $B_0$ be a nonnegative $k\times k$ matrix with $\|B_0\|_F=k$. We claim that $\phi(B_0)\le1=\phi(J)$, and that there is a continuous path from $B_0$ to $J$ on the sphere $\|\cdot\|_F=k$ along which $\phi$ does not decrease. Let $a,b$ be two rows. Group the terms of the permanent by the two columns $i,j$ that are used in these rows. They contain the factor $a_ib_j+a_jb_i$. Replace the squared entries of the two rows by $(1-s)a^2+sb^2$ and $sa^2+(1-s)b^2$, $0\le s\le\frac12$. The factor becomes a sum of two geometric means of nonnegative affine functions of $s$. So it is concave in $s$, and it is symmetric about $s=\frac12$. Hence it does not decrease on $[0,\frac12]$. The Frobenius norm is preserved. Repeat a fixed round of all row pairs, taking $s$ up to $\frac12$ each time. At $s=\frac12$ the operation on each column of squares is an orthogonal projection. Equality of norms throughout a round forces the column to be constant, so compactness gives strict contraction on the mean-zero unit sphere. Thus the rows converge to a common row. Repeat with columns to reach $J$, parametrizing the rounds in each stage by intervals of geometrically decreasing length.

\emph{Step 2: expansion at $J$.} Let $P=I-J/k$ and $u=\|U\|_F\le k^{-5}$. We have $\phi(J+U)=\Exp_\pi\prod_i(1+U_{i\pi(i)})$ for a uniform permutation $\pi$. The variable $\sum_iU_{i\pi(i)}$ has mean $\frac1k\sum U_{ij}$ and variance $\|PUP\|_F^2/(k-1)$, and $\Exp_\pi\sum_iU_{i\pi(i)}^2=\|U\|_F^2/k$. Indeed, replacing $U$ by $PUP$ centres the sum, and in its second moment the diagonal and off-diagonal terms contribute $\|PUP\|_F^2/k$ and $\|PUP\|_F^2/(k(k-1))$, respectively, by the zero row and column sums. The terms of order $i$ in the product are bounded by $\binom kiu^i$. Therefore
\begin{equation}
  \log\phi(J+U)=\frac1k\sum_{i,j}U_{ij}+\frac12\left(\frac{\|PUP\|_F^2}{k-1}-\frac{\|U\|_F^2}k\right)+O(k^3u^3).
  \label{eq:local-perm}
\end{equation}
If $\|J+U\|_F=k$, then $\sum U_{ij}=-u^2/2$, and~\eqref{eq:local-perm} gives $\log\phi(J+U)\le-cu^2/k$ for large $k$. The path of Step~1 from a nonnegative matrix outside the ball $u\le k^{-5}$ must cross the boundary of this ball. So for every nonnegative $B_0$ on the sphere
\begin{equation}
  \log\phi(B_0)\le-\frac ck\min\bigl\{\|B_0-J\|_F^2,\,k^{-10}\bigr\}.
  \label{eq:gap-pos}
\end{equation}

\emph{Step 3: signs.} Let $\mathcal J:=\{(\sigma_i\sigma'_j)_{ij}:\sigma_i,\sigma'_j=\pm1\}$. This set has $2^{2k-1}$ elements. For every real $B_0$ with $\|B_0\|_F=k$ we claim that
\begin{equation}
  |\phi(B_0)|\le\exp\Bigl(-\frac ck\min\bigl\{\dist_F(B_0,\mathcal J)^2,\,k^{-10}\bigr\}\Bigr).
  \label{eq:gap-real}
\end{equation}
We have $|\phi(B_0)|\le\phi(|B_0|)$, where $|B_0|$ is the matrix of absolute values. If $\||B_0|-J\|_F\ge k^{-5}$, use~\eqref{eq:gap-pos}. Otherwise all entries are nonzero. If the sign matrix of $B_0$ is in $\mathcal J$, then $\dist_F(B_0,\mathcal J)\le\||B_0|-J\|_F$, and again~\eqref{eq:gap-pos} suffices. If it is not in $\mathcal J$, then some $2\times2$ submatrix has a negative product of signs, as one sees by normalizing the signs of the first row and column. For each of the $(k-2)!$ ways to complete the permutation, the two assignments of the two columns to the two rows have opposite signs. All entries have absolute value at least $1-k^{-5}$. So $\phi(|B_0|)-|\phi(B_0)|\ge\frac{2(1-o(1))}{k(k-1)}$, which is more than enough.

For the minors, homogeneity and Step~1 applied to size $|K|$ give $|\phi_K(B_0)|\le(k/|K|)^{|K|}\le\ee^2$ when $\|B_0\|_F=k$ and $|K|\ge k-2$. So all exceptional points together contribute at most a factor $\ee^{O(k^2)}$.

\emph{Step 4: localization.} Write $Y=rB_0$ with $\|B_0\|_F=k$. Relative to $\ee^{-D/2}$ the radial factor is $\exp(D(\log r-\frac{r^2-1}2))\le\exp(-\frac D2(r-1)^2)$. Put $\varrho_0=N^{-2/5}$. By~\eqref{eq:k-range}, $\varrho_0^2\le k^{-10}$. If $\dist_F(Y,\mathcal J)\ge\varrho_0$, then $k|r-1|\ge\varrho_0/2$ or $\dist_F(B_0,\mathcal J)\ge\varrho_0/2$. In both cases the integrand is at most $\ee^{-D/2}\exp(-cN\varrho_0^2/k+O(k^2))$, by~\eqref{eq:gap-real} and since all but $O(k^2)$ palettes are full. The region $\|X\|_F\le2\sqrt D$ has volume $\exp(O(k^2\log N))$. For $\|X\|_F\ge2\sqrt D$ the radial factor is at most $\exp(-\|X\|_F^2/16)$. Retaining half this exponent for integration bounds the normalized radial integral there by $\ee^{-D/8}16^{k^2/2}$. Since $N\varrho_0^2/k=N^{1/5}/k\ge N^{0.19}$ dominates $k^2\log N$, the part of the integral outside the balls of radius $\varrho_0$ about $\mathcal J$ is $o(\ee^{-D/2})$.

\emph{Step 5: the balls.} All $2^{2k-1}$ balls contribute the same amount. Indeed multiplying row $i$ by $\sigma_i$ and column $j$ by $\sigma'_j$ multiplies the product of the $\phi_{K_v}$ by $\prod_i(\sigma_i\sigma'_i)^{|V_i|}=1$, since $L$ is even. In the ball about $J$ each $\log\phi_{K_v}(J+U)$ is $O(k\varrho_0)$. We replace $\sum_v\log\phi_{K_v}$ by $L\log\phi$. This changes $O(k^2)$ terms and costs $O(k^3\varrho_0)=o(1)$. The cubic error in~\eqref{eq:local-perm} contributes $O(Nk^3\varrho_0^3)=o(1)$. The linear terms cancel, because $\frac{t^2}2\|J+U\|_F^2=\frac D2+t^2\sum U_{ij}+\frac{t^2}2\|U\|_F^2$ and $t^2=L/k$. With $Z=tU$ the exponent is
\[
  -\frac D2-\frac12\Bigl(2\|Z\|_F^2-\frac k{k-1}\|PZP\|_F^2\Bigr)+o(1).
\]
The quadratic form $Q(Z)$ in parentheses has eigenvalue $\frac{k-2}{k-1}$ on the $(k-1)^2$-dimensional space $\{PZP=Z\}$ and the eigenvalue $2$ on its complement of dimension $2k-1$. Put $R_0=t\varrho_0\asymp N^{1/10}k^{-1/2}$, so $R_0/k\to\infty$. Under the density proportional to $\ee^{-Q(Z)/2}$ the variances in an orthonormal eigenbasis are at most $2$. Thus $\Exp\|Z\|_F^2\le2k^2$ and Markov's inequality gives $\Prob(\|Z\|_F>R_0)\le2k^2/R_0^2=O(k^3/N^{1/5})=o(1)$. In fact $\Exp\exp(\|Z\|_F^2/8)\le2^{k^2/2}$ by independence, so the tail is $\exp(-\Omega(N^{1/5}/k))$ even after multiplication by $\ee^{O(k^2)}$. The full Gaussian integral is $2^{-(2k-1)/2}(\frac{k-1}{k-2})^{(k-1)^2/2}$, and the number of balls is $2^{2k-1}$. This proves~\eqref{eq:integral}.

Finally $(s-1)!!=(1+O(1/s))\sqrt2\,(s/\ee)^{s/2}$ for even $s$. So $\mathsf Ft^D\ee^{-D/2}/\mathsf B^2=(1+o(1))\sqrt2\,2^{-k}$, since $(D/\ee)^{D/2}(L/k)^{D/2}\ee^{-D/2}=(L/\ee)^D$. This cancels the power of two in~\eqref{eq:integral}.
\end{proof}

\begin{lemma}[Cell sizes]
\label{lem:cells}
Consider a uniform family counted by $Z_2$. Outside probability $\exp(-\Omega(N^{7/10}))$ all cells have size $N/k+O(N^{9/10})$, and for all pairs of cells $a=(i,j)$, $a'=(i',j')$ with $i\ne i'$ and $j\ne j'$
\begin{equation}
  |V_a\cap V_{a'}|=\frac N{k(k-1)}+O(N^{9/10}).
  \label{eq:cells}
\end{equation}
For other pairs of different cells the intersection is empty.
\end{lemma}

\begin{proof}
The last statement is clear. Let $\zeta(\pi)$ be the indicator that $\pi(i)=j$, or that $\pi(i)=j$ and $\pi(i')=j'$, and let $\bar\zeta$ be its mean for a uniform permutation of $[k]$. For $z=\pm N^{-1/5}$ let $\phi^{(z)}(X):=\Exp_\pi[\ee^{z(\zeta(\pi)-\bar\zeta)}\prod_iX_{i\pi(i)}]$. As in~\eqref{eq:gauss-id}, the moment generating function at $z$ of $\sum(\zeta(\pi_v)-\bar\zeta)$, where $v$ runs over the points that are not exceptional, equals the quotient of the integral~\eqref{eq:gauss-id} with $\phi$ replaced by $\phi^{(z)}$ at these points and the original integral. The original integral is bounded below by~\eqref{eq:integral}. For the numerator we may take absolute values of all entries. Let $u=\||B_0|-J\|_F$ on the sphere. If $u\le k^{-5}$, the weights $\prod|B_0|_{i\pi(i)}$, normalized to a probability on permutations, differ from the uniform weights by a relative $O(ku)$. So
\[
  \log\phi^{(z)}(|B_0|)\le-\frac{cu^2}k+O(|z|ku+z^2)\le Ck^3z^2.
\]
If $u>k^{-5}$, then $\log\phi^{(z)}(|B_0|)\le|z|-ck^{-11}<0$. By the radial and volume bounds of Step~4, the logarithm of the moment generating function is at most $C(Nk^3z^2+k^2\log N)=O(N^{0.64})$ for either sign of $z$. By Markov's inequality and a union bound over the cells and pairs of cells, no deviation exceeds $\frac12N^{9/10}$ outside probability $\exp(-\Omega(N^{7/10}))$. The exceptional points change the sizes by $O(k^2)$.
\end{proof}

\subsection{Simplicity}
\label{sec:simple}

It remains to show that
\begin{equation}
  \log \mathsf P_0=-\frac{k^2-1}4+o(1),\qquad
  \log \mathsf P_1=-\frac{k(k-1)}4+o(1),\qquad
  \log \mathsf P_2=-\frac{k^2}4+o(1).
  \label{eq:simplicity}
\end{equation}

\begin{lemma}[Pairings with forbidden pairs]
\label{lem:pairing}
Let $K$ be even. In a uniform pairing of $K$ points, forbid a list of individual pairs such that every point lies in at most $b_0$ of them. Optionally, suppose in addition that the points are grouped into bins of size at most $b_1$, that all pairs within a bin are individually forbidden and counted in $b_0$, and forbid any set of events of the form $\{$two given disjoint pairs that link the same two bins are both present$\}$. Put $b_1=0$ if there are no such events. Suppose that $b_0+b_1^2+1=o(K)$ and that some pairing avoids everything that is forbidden. Under the uniform law on these pairings, every pair $xy$ that is not individually forbidden is present with probability
\begin{equation}
  \frac1K\Bigl(1+O\Bigl(\frac{1+b_0+b_1^2}K\Bigr)\Bigr).
  \label{eq:pairing}
\end{equation}
\end{lemma}

\begin{proof}
\emph{Upper bound.} Start with an allowed pairing that contains $xy$. For each of the $K-2$ ordered pairs $(a,b)$ such that $ab$ is another pair present, replace $xy$ and $ab$ by $xa$ and $yb$. At most $2b_0$ choices create an individually forbidden pair. If there are two-pair events, then $xy$ links two different bins. The new pair $xa$ is parallel to an existing pair for at most $b_1^2$ choices of $a$, because the bin of $x$ is linked to at most $b_1$ bins. The same holds for $yb$. The two new pairs are parallel to each other only if $a$ is in the bin of $y$ and $b$ in the bin of $x$, for at most $b_1$ choices. So at least $K-O(1+b_0+b_1^2)$ choices lead to an allowed pairing, and each result determines $a$ and $b$ as the partners of $x$ and $y$. This proves the upper bound. If one pair is known to be present, the remaining points form an avoiding pairing of $K-2$ points with at most $b_1$ additional individually forbidden pairs at each point. So the upper bound can be iterated, and $i\le3$ given disjoint pairs are present with probability $O(K^{-i})$.

\emph{Lower bound.} Start with an allowed pairing without $xy$. Let $a,b$ be the partners of $x,y$, and replace $xa,yb$ by $xy,ab$. By the iterated upper bound the following exceptional events have total probability $O((1+b_0+b_1^2)/K)$: the pair $ab$ is individually forbidden (at most $Kb_0$ choices of $a,b$), a pair parallel to $xy$ is present (at most $b_1^2$ choices), $ab$ is parallel to a third pair (at most $K^2b_1^2$ choices of three pairs), or $ab$ is parallel to $xy$ (at most $2b_1^2$ choices of $a,b$). Otherwise the result is allowed, and it arises from at most $K$ pairings.
\end{proof}

If only individual pairs are forbidden, adding $s$ forbidden pairs one at a time costs
\begin{equation}
  -\frac sK+O\Bigl(\frac{s(1+b_0)}{K^2}\Bigr)
  \label{eq:sequential}
\end{equation}
in the logarithm of the probability. The conditioning set remains nonempty by the upper bound.

\emph{The probability $\mathsf P_0$.} Apply Lemma~\ref{lem:pairing} to the $K=D$ points in bins of sizes $d_v\le k$. First forbid all $\mathsf t:=\sum_v\binom{d_v}2$ pairs within bins. This costs $-\mathsf t/D+O(\mathsf tk/D^2)$. Then forbid the two-pair events that correspond to double edges, one at a time. Their number is $\mathsf t^2-\sum_v\binom{d_v}2^2$. Each has conditional probability $D^{-2}(1+O(k^2/D))$. To see this apply~\eqref{eq:pairing} twice. After the first pair has been exposed, the second pair is not individually forbidden, since the event itself has not been forbidden before. The first exposure is possible by the lower bound in~\eqref{eq:pairing}, and the conditional event probability is less than one, so the next avoidance class is nonempty. The total cost is $-\mathsf t^2/D^2+O(k^3/N)$. By~(P1) and~(P2), $\mathsf t/D=\frac{k-1}2+O(k^2/N)$. This gives the first part of~\eqref{eq:simplicity}.

\emph{Independent matchings.} Let $\mathsf W_1,\dots,\mathsf W_s$ with $s\le k^2$ be subsets of $V$ of even sizes $n_a\ge N/(2k)$, such that every point lies in at most $k$ of them. Put $n_{ab}=|\mathsf W_a\cap\mathsf W_b|$. We claim that independent uniform perfect matchings of these sets are pairwise edge-disjoint with a probability $P$ such that
\begin{equation}
  \log P=-\sum_{a<b}\frac{\binom{n_{ab}}2}{n_an_b}+O(k^5N^{-3/10}).
  \label{eq:indep-match}
\end{equation}
Expose the matchings in order. Given disjoint matchings of $\mathsf W_1,\dots,\mathsf W_{b-1}$, let $e_b$ be the number of their edges inside $\mathsf W_b$. These form a graph of maximum degree at most $k$. By~\eqref{eq:sequential} the conditional probability that the next matching avoids them has the logarithm $-e_b/n_b+O(k^2/n_b)$. Since $e_b\le kn_b/2$ and $s\le k^2$, the first $b-1$ matchings are disjoint with probability at least $\exp(-O(k^3))$.

For $a<b$ let $X_{ab}$ count the edges of the $a$th matching inside $\mathsf W_b$. Before conditioning, $\Exp X_{ab}=\binom{n_{ab}}2/(n_a-1)$. Expose the mate of the least unmatched point in a fixed order, writing $\mathcal F_i$ for the first $i$ exposures. For two possible mates $v,w$ of $u$, the switch $uv,wz\leftrightarrow uw,vz$ pairs the uniform completions bijectively and changes $X_{ab}$ by at most two. Hence the Doob martingale $\Exp[X_{ab}\mid\mathcal F_i]$ has increments bounded by two, and Azuma--Hoeffding with $\sum c_i^2=4(n_a/2)=2n_a$ gives
\[
  \Prob\bigl(|X_{ab}-\Exp X_{ab}|>N^{7/10}\bigr)
  \le 2\exp\bigl(-N^{7/5}/(4n_a)\bigr)\le 2\exp(-N^{2/5}/4).
\]
A union bound over $a<b$ and division by the disjointness probability leave an error $\exp(-\Omega(N^{2/5}))$. Thus, conditional on disjointness, $e_b=\sum_{a<b}\binom{n_{ab}}2/(n_a-1)+O(k^2N^{7/10})$ outside this exceptional event. Since the conditional avoidance probability is at least $\exp(-O(k))$, omitting the exceptional event changes the logarithm of its mean by a negligible amount. The errors in the logarithm sum to $O(k^2\cdot k^3N^{-3/10})$. Replacing $n_a-1$ by $n_a$ costs $O(k^5/N)$.

\emph{The probabilities $\mathsf P_1$ and $\mathsf P_2$.} For $\mathsf P_1$ the sets are $V_1,\dots,V_k$, any two of which intersect in $N-O(k)$ points. Each of the $\binom k2$ terms in~\eqref{eq:indep-match} is $\frac12+O(k/N)$. For $\mathsf P_2$ condition on the permutations $\pi_v$. Then the matchings of the cells are independent. By Lemma~\ref{lem:cells} we may assume~\eqref{eq:cells}, since the exceptional probability is negligible compared with $\ee^{-k^2/4}$. There are $\frac12k^2(k-1)^2$ pairs of cells with nonempty intersection, and each contributes $\frac1{2(k-1)^2}(1+O(k^2N^{-1/10}))$. The sum is $\frac{k^2}4+O(k^4N^{-1/10})$. This proves~\eqref{eq:simplicity}.

\begin{proof}[Proof of Proposition~\ref{prop:palette}]
By~\eqref{eq:simplicity}, $\log(\mathsf P_1/\mathsf P_0)=\frac{k-1}4+o(1)$, which gives the first moment. The logarithm of~\eqref{eq:raw-ratio} is
\[
  \frac{(k-1)^2}2\log\frac{k-1}{k-2}=\frac{k-1}2+\frac14+O\Bigl(\frac1k\Bigr),
\]
and $\log(\mathsf P_0\mathsf P_2/\mathsf P_1^2)=-\frac{k^2-1}4-\frac{k^2}4+\frac{k(k-1)}2+o(1)=-\frac k2+\frac14+o(1)$. The sum is $o(1)$.
\end{proof}

\subsection{Conditioning on disjointness}

We need Proposition~\ref{prop:palette} for several graphs conditioned to be edge-disjoint and to avoid a fixed graph. Throughout, a class with prescribed degrees consists of all simple graphs with those degrees.

\begin{lemma}
\label{lem:disjoint}
Let $V_\circ\subset V$ with $|V_\circ|=O(k^2)$, and let $G,G'$ be graphs on $V$ with maximum degree $O(k)$. Let $\sigma$ be a uniform permutation of $V$ that fixes every point of $V_\circ$. Then
\begin{equation}
  \Prob(\sigma G\cap G'=\emptyset)\le(1+o(1))\exp\Bigl(-\frac{2|G|\,|G'|}{N^2}\Bigr),
  \label{eq:disjoint}
\end{equation}
where $|G|$ is the number of edges. If $G$ has no edge inside $V_\circ$, equality holds up to a factor $1+o(1)$. The estimates are uniform in $G$ and $G'$.
\end{lemma}

\begin{proof}
Let $m_0=|V\setminus V_\circ|$, and let $G_0,G_0'$ be the subgraphs induced on $V\setminus V_\circ$. We first forbid the edges of $G_0$, one after another, to be mapped to edges of $G'_0$. Let $\mathcal Y$ be the set of edges of $G_0$ treated so far.

\emph{Claim.} Suppose that some permutation avoids all collisions of $\mathcal Y$. Under the uniform law on these permutations, conditioned on at most three given images if this is possible, let $x\in V\setminus V_\circ$ be a point whose image is not given and let $v\in V\setminus V_\circ$ be an image not already assigned to a conditioned point. Then $\Prob(\sigma(x)=v)\le m_0^{-1}(1+O(k^2/m_0))$. If at most one image is given, say of $x'$, and if $\sigma(x)=v$ does not violate the condition for an edge $xx'\in\mathcal Y$, then $\Prob(\sigma(x)=v)=m_0^{-1}(1+O(k^2/m_0))$.

For the upper bound take a permutation with $\sigma(x)=v$ and exchange the images of $x$ and $y$, where $y$ is any other point whose image is not given. The new image $\sigma(y)$ of $x$ must not be adjacent in $G'$ to the image of a neighbour of $x$. This excludes $O(k^2)$ points $y$. The new image $v$ of $y$ must not be adjacent in $G'$ to the image of a neighbour of $y$. This excludes the $G_0$-neighbours of the $O(k)$ points whose image is adjacent to $v$, again $O(k^2)$ points. We also exclude the neighbours $y$ of $x$. Every result determines $y$ as the preimage of $v$. This proves the upper bound. By iteration, $i\le3$ further images occur together with probability $O(m_0^{-i})$, also if one image is given.

For the lower bound take a permutation with $\sigma(x)\ne v$, let $y=\sigma^{-1}(v)$ and $v'=\sigma(x)$, and exchange the two images. A collision at $x$ requires a neighbour $z\neq y$ of $x$ whose image is adjacent to $v$. If the image of $z$ is not given, this has probability $O(k^2/m_0)$. If it is given, it is excluded by assumption. If $xy$ is an edge, its image does not change as an unordered pair. A collision at $y$ requires a neighbour $z\ne x$ of $y$ such that $\sigma(z)$ is adjacent to $v'$. If the image of $z$ is not given, there are $O(m_0k)$ choices of $(y,z)$ and $O(m_0k)$ choices of the images of $x$ and $z$, and together with $\sigma(y)=v$ three images are prescribed, so the probability is $O(k^2/m_0)$. If the image of $z$ is given, there are $O(k)$ choices of $y$ and $O(k)$ choices of $v'$, and the probability is $O(k^2/m_0^2)$. Otherwise the exchange is successful, and every result arises from at most $m_0$ permutations. This proves the claim.

Let $xx'$ be the next edge of $G_0$. For each of the $2|G'_0|$ ordered edges $(v,v')$ of $G'_0$ the claim, applied twice, gives $\Prob(\sigma(x)=v,\sigma(x')=v')=m_0^{-2}(1+O(k^2/m_0))$. The second application is valid because $xx'\notin\mathcal Y$. Thus the conditional collision probability is $2|G_0'|m_0^{-2}(1+O(k^2/m_0))=O(k/N)<1$, preserving nonemptiness at each step. Summing the logarithms over the $O(Nk)$ edges of $G_0$, we find that no collision occurs with probability $\exp(-2|G_0||G_0'|/m_0^2+O(k^4/N))$. Replacing $|G_0|,|G'_0|,m_0$ by $|G|,|G'|,N$ changes the exponent by $O(k^4/N)$.

The $O(k^3)$ edges $xu$ of $G$ with $u\in V_\circ$ and $x\notin V_\circ$ collide if $\sigma(x)$ is one of $O(k)$ points. By the claim, conditionally on the preceding event some such collision occurs with probability $O(k^4/N)$. The edges of $G$ inside $V_\circ$ can only decrease the probability.
\end{proof}

\begin{proposition}[Disjoint tuples]
\label{prop:tuples}
Let $\calT_1,\dots,\calT_q$ be a bounded number of nonempty classes of graphs on $V$ with prescribed degrees $k+O(1)$, and let $F_*$ be a graph of maximum degree $O(k)$. Each class is either a palette class, or a class whose degrees are constant outside $O(k^2)$ points. Let $\QQ_*$ be the uniform law on tuples $(G_1,\dots,G_q)\in\calT_1\times\dots\times\calT_q$ of pairwise disjoint graphs that avoid $F_*$. For a palette class let $f_i=\col(G_i)/\Exp_{\mu_i}[\col]$, where $\mu_i$ is the uniform law on $\calT_i$. Then such tuples exist for large $N$, $f_i\to1$ in $\QQ_*$-probability for every palette class, and for any two different palette classes
\begin{equation}
  \Exp_{\QQ_*}[f_i^2f_{i'}^2]=1+o(1),\qquad \Exp_{\QQ_*}[f_if_{i'}]=1+o(1).
  \label{eq:tuple-moments}
\end{equation}
All estimates are uniform.
\end{proposition}

\begin{proof}
Let $V_\circ$ be the set of all points that are exceptional for one of the classes. Then $|V_\circ|=O(k^2)$. Let $G_1,\dots,G_q$ be independent and uniform in their classes. A permutation $\sigma_i$ that fixes the points of $V_\circ$ maps $\calT_i$ to itself and preserves $f_i$. So we may replace $G_i$ by $\sigma_iG_i$ with independent uniform $\sigma_i$. Apply Lemma~\ref{lem:disjoint} successively to $\sigma_iG_i$ and $F_*+\sigma_1G_1+\dots+\sigma_{i-1}G_{i-1}$. On the event that no collision has occurred so far the numbers of edges are deterministic. Let $\Pi$ be the product of the corresponding exponentials. For every choice of $G_1,\dots,G_q$ the conditional probability of disjointness is at most $(1+o(1))\Pi$, and it is $(1+o(1))\Pi$ if no $G_i$ has an edge inside $V_\circ$. For the uniform law on $\calT_i$ a given pair is an edge with probability $O(k/N)$. To see this switch the edge with one of the other $\Omega(Nk)$ edges, and note that every graph arises in at most $O(k^2)$ ways. So some $G_i$ has an edge inside $V_\circ$ with probability $O(k^5/N)=o(1)$. Hence the unconditional probability of disjointness is $(1+o(1))\Pi>0$, and for every nonnegative function $\psi$ that is invariant under all $\sigma_i$
\[
  \Exp_{\QQ_*}\psi\le(1+o(1))\,\Exp_{\mu_1\otimes\dots\otimes\mu_q}\psi .
\]
With $\psi=(f_i-1)^2$ and Proposition~\ref{prop:palette} we get $f_i\to1$ in $L^2(\QQ_*)$. With $\psi=f_i^2f_{i'}^2$ we get $\Exp_{\QQ_*}[f_i^2f_{i'}^2]\le1+o(1)$. The lower bounds follow from convergence in probability, and the statement for $f_if_{i'}$ follows from the Cauchy--Schwarz inequality.
\end{proof}

\subsection{A spectral gap for switchings}

Consider a bounded number of nonempty classes $\calT_1,\dots,\calT_q$ of graphs on $V$ with prescribed degrees $k+O(1)$ and a fixed graph $F_*$ of maximum degree $O(k)$. Let $\calX$ be the set of all tuples of pairwise disjoint graphs $G_i\in\calT_i$ that avoid $F_*$. Let $r_i$ be the number of edges of a graph in $\calT_i$, $r=\min_ir_i$, and let $\Delta=O(k)$ be a bound for the maximum degree of the union $G_1+\dots+G_q+F_*$. A \emph{switching} takes two edges $ab$, $cd$ of the same graph $G_i$ whose four end points induce exactly the two edges $ab,cd$ in the union, and replaces them by $ac,bd$ or by $ad,bc$. Consider the Markov chain on $\calX$ that performs each possible switching at rate one. It is reversible with respect to the uniform law $\QQ_*$. Let
\[
  \mathsf L\psi(x)=\sum_{x\to x'}(\psi(x)-\psi(x')),\qquad
  \calE(\psi)=\langle\psi,\mathsf L\psi\rangle=\frac12\Exp_{\QQ_*}\sum_{x\to x'}(\psi(x)-\psi(x'))^2 .
\]

\begin{proposition}
\label{prop:gap}
For large $N$ the chain is irreducible, and
\begin{equation}
  \Var_{\QQ_*}(\psi)\le\frac1{2r-1-36\Delta^2}\,\calE(\psi)\qquad\text{for all }\psi:\calX\to\mathbb R .
  \label{eq:gap}
\end{equation}
\end{proposition}

\begin{proof}
\emph{The eigenvalue bound.} We show that $\|\mathsf L\psi\|^2\ge(2r-1-36\Delta^2)\,\calE(\psi)$, where the norm is that of $L^2(\QQ_*)$. For an unordered pair $\Pi$ of edges of the same graph $G_i$, let $\partial_\Pi\psi$ be the sum of the two differences $\psi(x)-\psi(x')$ for the two switchings of $\Pi$, and zero if $\Pi$ cannot be switched. Then $\mathsf L\psi=\sum_\Pi\partial_\Pi\psi$, and we expand the square of this sum.

\emph{Diagonal terms.} If $\Pi$ can be switched, the three states with the three perfect matchings on its four points form a triangle, whose Laplacian satisfies $\mathsf L_3^2=3\mathsf L_3$. So $\Exp\sum_\Pi(\partial_\Pi\psi)^2=3\calE(\psi)$.

\emph{Pairs with a common edge.} Here $\Pi\cup\Pi'$ is a set of three edges of one graph $G_i$. Call such a triple \emph{clean} if it induces exactly three disjoint edges in the union. The $15$ perfect matchings on its six points all give states of $\calX$, and the switchings connect two of them if they have exactly one edge in common. The adjacency matrix $B$ of this graph is regular of degree $6$. Two adjacent matchings have one common neighbour and two different nonadjacent ones have three. So $B^2=3I-2B+3J$, the eigenvalues of $B$ are $6,1,-3$, and the Laplacian has the gap $5$. For the three pairs $\Pi_1,\Pi_2,\Pi_3$ in the triple this gives
\[
  \Exp\Bigl[\Bigl(\sum_i\partial_{\Pi_i}\psi\Bigr)^2\Bigr]\ge5\,\Exp\Bigl[\psi\sum_i\partial_{\Pi_i}\psi\Bigr]
\]
on the fibre, and the diagonal terms are three times the expectation on the right. So the cross terms are at least twice the energy of the fibre. If $\Pi$ can be switched, it lies in at least $r_i-2-4\Delta^2$ clean triples and in at most $4\Delta^2$ other triples, since at most $4\Delta^2$ edges meet the neighbourhoods of the four points. For triples that are not clean the cross terms are at least minus the sum of the diagonal terms. Altogether these terms contribute at least $[2(r-2-4\Delta^2)-12\Delta^2]\,\calE(\psi)$.

\emph{Pairs without common edge.} Expand $\partial_\Pi\psi\,\partial_{\Pi'}\psi$ into products of two differences. If the four points of $\Pi$ and the four points of $\Pi'$ have at most one point in common, the two switchings commute and neither affects whether the other is possible. They generate a square of four states. The sum of the products over the four corners is the square of the alternating sum of $\psi$ over the corners, which is nonnegative. Now suppose that the supports have at least two common points. Two common points are not adjacent, since otherwise the edge between them would belong to both $\Pi$ and $\Pi'$. So for a given switching of $\Pi$ there are four choices for a nonadjacent pair of points of $\Pi$, at most $\Delta^2$ choices for the two edges of $\Pi'$ at these points, and two switchings of $\Pi'$. This gives at most $8\Delta^2$ partners. Bounding each product from below by minus half the sum of the squares, we lose at most $16\Delta^2\calE(\psi)$.

The three contributions add up to $2r-1-36\Delta^2$. This gives~\eqref{eq:gap} once the constants are the only functions with $\mathsf L\psi=0$, that is, once the chain is irreducible.

\emph{Irreducibility.} Call a replacement of $ab,cd\in G_i$ by $ac,bd$ \emph{valid} if $a,b,c,d$ are distinct and $ac,bd$ are not in the union. First we show that every valid replacement is a composition of switchings. Choose two further edges $xy$, $uv$ of $G_i$ that together induce exactly these two edges and are neither incident nor adjacent to $a,b,c,d$ in the union. This is possible, since $O(k^2)$ edges are excluded and $r\ge cNk$. Then perform
\begin{gather*}
  ab,xy\to ax,by;\qquad cd,uv\to cu,dv;\qquad ax,cu\to ac,xu;\\
  by,dv\to bd,yv;\qquad xu,yv\to xy,uv .
\end{gather*}
At each step the four points induce exactly the two edges, even if $ad$ or $bc$ is in the union.

Now fix all graphs except $G_i$, and let $G_i,G_i'\in\calT_i$ be two graphs that avoid them and $F_*$. Call the edges in $G_i\setminus G'_i$ red and those in $G'_i\setminus G_i$ blue. At each point the numbers of red and blue edges agree, so the symmetric difference is a union of closed trails without repeated edges, in which red and blue alternate. We show by induction on $\ell$ that an alternating closed trail with $\ell$ red and $\ell$ blue edges can be flipped by valid replacements if its red edges are present and its blue edges are absent and permitted. Let $v_1,\dots,v_{2\ell}$ be the trail. For $\ell=2$ the four points are distinct and this is one valid replacement. Suppose that there are two positions of opposite parity such that $v_iv_{i'}$ is not an edge of the trail, not an edge of the current union, and $v_i\ne v_{i'}$. This chord divides the trail into two arcs. One of them begins and ends with a red edge. Together with the chord as a blue edge it is a shorter alternating closed trail. Flip it first. Then the chord is present, and the other arc with the chord as a red edge can be flipped. Afterwards the chord is absent again.

If there is no such chord, then all points in the positions of parity opposite to that of $v_1$ are $v_1$ or adjacent to it in the trail or in the current union. These are $O(k)$ points, and each occurs $O(k)$ times on the trail, so $\ell=O(k^2)$. Choose an edge $uv$ of $G_i$ such that $u,v$ are not on the trail and not adjacent in the union to a point of the trail. Only $O(k^4)=o(r)$ edges are excluded. Let the red edges be $a_1b_1,\dots,a_\ell b_\ell$ and the blue ones $b_1a_2,\dots,b_\ell a_1$. Perform
\begin{gather*}
  uv,\,a_1b_1\to ua_1,\,vb_1;\qquad vb_i,\,a_{i+1}b_{i+1}\to b_ia_{i+1},\,vb_{i+1}\quad(1\le i<\ell);\\
  vb_\ell,\,ua_1\to b_\ell a_1,\,uv .
\end{gather*}
We have $b_i\ne b_{i+1}$, since otherwise the blue edge $b_ia_{i+1}$ would be equal to a red edge. The blue edges are different from each other and absent at the beginning, and $v$ is adjacent to only one point of the trail at a time. So all replacements are valid, even if points occur several times on the trail.

Finally let $(G_i)$ and $(G'_i)$ be two states. We construct a third state $(G''_i)$ such that $G''_i$ is disjoint from $F_*$, from all $G_j$ and $G'_j$, and from the graphs $G''_j$ that have already been chosen. Choose the $G''_i$ one after another. Start with any graph in $\calT_i$. For each forbidden edge present, choose a second edge outside the closed neighbourhoods of its ends in the union of the current and forbidden graphs. Only $O(k^2)$ of the $r_i$ edges are excluded. Either cross pairing decreases the number of forbidden edges and preserves simplicity. The same construction with only $F_*$ and the previously chosen graphs forbidden gives $\calX\ne\emptyset$ in the first place. Now move from $(G_i)$ to $(G''_i)$ by changing one class after another, and in the same way from $(G'_i)$.
\end{proof}

We use Proposition~\ref{prop:gap} in the following form.

\begin{corollary}
\label{cor:moments}
In the setting of Proposition~\ref{prop:gap} suppose that $k^3=o(N)$. Let $\psi:\calX\to[0,\infty)$ be not identically zero, and suppose that
\begin{equation}
  |\psi(x')-\psi(x)|\le C\,\frac kN\,(\psi(x)+\psi(x'))
  \label{eq:lipschitz}
\end{equation}
for every switching $x\to x'$. Then $\psi>0$ everywhere, and for every fixed $j\ge0$
\begin{equation}
  \Exp_{\QQ_*}\bigl[(\psi/\Exp_{\QQ_*}\psi)^{2^j}\bigr]=1+O_j(k^3/N).
  \label{eq:high-moments}
\end{equation}
\end{corollary}

\begin{proof}
If $\psi(x)>0$, then~\eqref{eq:lipschitz} gives $\psi(x')>0$ for large $N$, and positivity follows by irreducibility. For a fixed power $s\ge1$ the function $\psi^s$ satisfies~\eqref{eq:lipschitz} with another constant. A state has $O((Nk)^2)$ switchings, and $2r-1-36\Delta^2\ge cNk$. By reversibility
\[
  \Var(\psi^s)\le\frac C{Nk}\,\Exp\sum_{x\to x'}\frac{k^2}{N^2}\bigl(\psi(x)^{2s}+\psi(x')^{2s}\bigr)
  \le C_s\,\frac{(Nk)^2}{Nk}\cdot\frac{k^2}{N^2}\,\Exp\psi^{2s}=C_s\frac{k^3}N\,\Exp\psi^{2s}.
\]
Hence $\Exp\psi^{2s}\le(1+O_s(k^3/N))(\Exp\psi^s)^2$. Apply this with $s=1,2,4,\dots$. The lower bound is Jensen's inequality.
\end{proof}

So the variance inequality is applied to the powers $\psi,\psi^2,\psi^4,\dots$ themselves. No inequality stronger than~\eqref{eq:gap} is needed for the higher moments.


\section{Three Exchangeable Groups}
\label{sec:three}

This section reduces Theorem~\ref{thm:main} to a concentration statement for the number of packings that avoid a random sparse graph.

\subsection{Setting}

Fix $0<\kappa\le\frac1{200}$. Let $n$ be admissible, let $k\asymp n^\kappa$ be an integer, and put
\[
  H=3k,\qquad N=n-H,\qquad L=N-H+1,\qquad m=\tbinom H2 .
\]
Then $H\le N^{1/100}$ for large $n$. Let $R=R_1\sqcup R_2\sqcup R_3$ be a reserve with $|R_i|=k$, let $V=[n]\setminus R$, and let $\tau$ be an injection from the pairs of $R$ to $V$. As in Section~\ref{sec:pattern} let $U_r=V\setminus\{\tau(rr'):r'\neq r\}$, so that $|U_r|=L$ is even.

For $i=1,2,3$ let $\calT_i$ be the palette class on $V$ with the colours $R_i$ and the palettes $\{r\in R_i:v\in U_r\}$. A point $v=\tau(rr')$ misses two colours of $R_i$ if $r,r'\in R_i$, and one colour if exactly one of $r,r'$ is in $R_i$. So~(P1) and~(P2) hold, with $\binom k2+2k^2$ exceptional points. Let $d^{(i)}$ be the degree list of $\calT_i$. Then $d^{(1)}+d^{(2)}+d^{(3)}=d^*$. Let $\col_i(T)$ be the number of colourings of $T\in\calT_i$, let $c_\circ$ be its mean over $\calT_i$, and put $f_i(T)=\col_i(T)/c_\circ$. The number $c_\circ$ depends neither on $i$ nor on $\tau$, because any two of these classes are related by a relabelling of $V$. It is positive by Proposition~\ref{prop:palette}.

For disjoint $T_1\in\calT_1$, $T_2\in\calT_2$ let
\begin{equation}
  W(T_1,T_2):=\#\bigl\{\calP:\ T_1+T_2\subseteq\calL(\calP),\ \calL(\calP)-T_1-T_2\text{ has degree list }d^{(3)}\bigr\},
  \label{eq:W-def}
\end{equation}
where $\calP$ runs over the packings on $V$. Equivalently, $W(T_1,T_2)$ is the number of packings that use no pair of $T_1+T_2$ and leave exactly $d^{(3)}_v$ other pairs at $v$ uncovered. Let $\QQ$ be the uniform law on the set of all disjoint pairs $(T_1,T_2)$, let $N_\QQ$ be their number, and let $w:=\Exp_\QQ W$. The leaves counted by $W$ still have about $k$ edges at every point outside the fixed graph $T_1+T_2$. No condition is imposed on them except for their degrees.

Let $\calD$ be the set of all $(\calP,T_1,T_2,T_3)$ with $T_i\in\calT_i$ such that the leave of $\calP$ is the disjoint union $T_1+T_2+T_3$, and let $\Prob_\calD$ be the uniform law on $\calD$. Indeed, Kirkman's theorem and Lemma~\ref{lem:pattern} give $Q_H>0$ for large $n$, since $H^4/n=o(1)$. Grouping the matchings of any such system gives an element of $\calD$, so the pair space is nonempty and $w>0$.

\begin{lemma}
\label{lem:exchangeable}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item $|\calD|=N_\QQ w$, and under $\Prob_\calD$ the pair $(T_1,T_2)$ has the density $W/w$ with respect to $\QQ$.
  \item $Q_H=c_\circ^3\,|\calD|\,\Exp_\calD[f_1(T_1)f_2(T_2)f_3(T_3)]$.
  \item Under $\Prob_\calD$ the triple $(f_1(T_1),f_2(T_2),f_3(T_3))$ is exchangeable.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Given $\calP,T_1,T_2$, the graph $T_3$ is determined as the rest of the leave.

(ii) By~\eqref{eq:QH}, $Q_H$ is the number of pairs consisting of a packing whose leave has the degrees $d^*$ and a colouring of the leave. Let $T_i$ be the union of the matchings with colours in $R_i$. This is a bijection onto the set of objects in $\calD$ with a colouring of each $T_i$. There is no additional factor, because the colours and the groups are named.

(iii) Let $\pi$ be a permutation of $R$ that maps $R_i$ onto $R_{\sigma(i)}$ for a permutation $\sigma$ of $\{1,2,3\}$. Since $\tau$ is injective, there is a permutation $\varsigma$ of $V$ with $\varsigma(\tau(rr'))=\tau(\pi(r)\pi(r'))$ for all pairs $rr'$. Then $\varsigma(U_r)=U_{\pi(r)}$, and $\varsigma$ maps $\calT_i$ to $\calT_{\sigma(i)}$. It also transports colourings, so $f_{\sigma(i)}(\varsigma T)=f_i(T)$. Put $T'_{\sigma(i)}=\varsigma T_i$. The map that sends $(\calP,T_1,T_2,T_3)$ to $(\varsigma\calP,T'_1,T'_2,T'_3)$ is a bijection of $\calD$, and it permutes the three values. The points and the graphs must be permuted together, since for a fixed $\tau$ the three classes are different.
\end{proof}

\subsection{The reduction}

\begin{proposition}
\label{prop:three}
Suppose that $w>0$ and
\begin{equation}
  \Exp_\QQ\bigl[(W/w)^4\bigr]=1+o(1).
  \label{eq:host}
\end{equation}
Then
\begin{equation}
  Q_H=(1+o(1))\,c_\circ^3N_\QQ w=(1+o(1))\,c_\circ\sum_{(T_1,T_2)}\col_1(T_1)\col_2(T_2)\,W(T_1,T_2),
  \label{eq:three}
\end{equation}
where the sum is over all disjoint pairs $T_1\in\calT_1$, $T_2\in\calT_2$.
\end{proposition}

\begin{proof}
Write $g=W/w$. Then $\Exp_\QQ g=1$ and $1\le\Exp_\QQ g^2\le(\Exp_\QQ g^4)^{1/2}$, so $g\to1$ in $L^2(\QQ)$. By Proposition~\ref{prop:tuples}, $f_1$ and $f_2$ tend to $1$ in $\QQ$-probability and $\Exp_\QQ[(f_1f_2)^2]=1+o(1)$.

\emph{Lower bound.} By Lemma~\ref{lem:exchangeable}(i) and $\Exp_\QQ|g-1|\to0$, the variables $f_1(T_1)$ and $f_2(T_2)$ tend to $1$ in $\Prob_\calD$-probability. By exchangeability the same is true for $f_3(T_3)$. As the variables are nonnegative, $\Exp_\calD[f_1f_2f_3]\ge(1-\varepsilon)^3(1-\sum_i\Prob_\calD(f_i<1-\varepsilon))$ for every fixed $\varepsilon>0$, and so $\Exp_\calD[f_1f_2f_3]\ge1-o(1)$.

\emph{Upper bound.} Write $f_1f_2f_3=(f_1f_2)^{1/2}(f_1f_3)^{1/2}(f_2f_3)^{1/2}$. Hölder's inequality with three exponents $3$ and exchangeability give
\begin{equation}
  \Exp_\calD[f_1f_2f_3]\le\Exp_\calD\bigl[(f_1f_2)^{3/2}\bigr]=\Exp_\QQ\bigl[g\,(f_1f_2)^{3/2}\bigr]
  \le\bigl(\Exp_\QQ g^4\bigr)^{1/4}\bigl(\Exp_\QQ(f_1f_2)^2\bigr)^{3/4}=1+o(1).
  \label{eq:holder}
\end{equation}
This and Lemma~\ref{lem:exchangeable}(ii) prove the first equality in~\eqref{eq:three}. The last sum in~\eqref{eq:three} is $c_\circ^2N_\QQ w$ times $\Exp_\QQ[g\,f_1f_2]$. This expectation is at most $1+o(1)$ by the Cauchy--Schwarz inequality, and convergence in probability gives the lower bound.
\end{proof}

The colouring of $T_3$ is averaged, and $T_3$ itself is never prescribed. This is why no statement about packings with a given leave is needed.

\subsection{From a reserve of size \texorpdfstring{$3k$}{3k} to a reserve of size \texorpdfstring{$k$}{k}}

Recall $U_k$ from~\eqref{eq:reduction}, for the reserve size $k$ instead of $H$. Put $N'=n-k$, and let $I'$ be the level that belongs to the reserve size $k$ by~\eqref{eq:level}.

\begin{proposition}
\label{prop:two-reserves}
We have
\begin{equation}
  \sum_\tau c_\circ\sum_{(T_1,T_2)}\col_1(T_1)\col_2(T_2)\,W(T_1,T_2)=(1+o(1))\,U_k,
  \label{eq:two-reserves}
\end{equation}
where $\tau$ runs over all injections from the pairs of $R$ to $V$.
\end{proposition}

\begin{proof}
Put $R_{12}=R_1\cup R_2$ and $V'=V\cup R_{12}$, so $|V'|=N'$. For an injection $\tau_3$ from the pairs of $R_3$ to $V'$ let $Z(\tau_3)$ be the number of packings on $V'$ whose leave has the degrees $k-2$ on $\im\tau_3$ and $k$ elsewhere. This is the number of pinned packings for the reserve $R_3$. It is independent of $\tau_3$ by relabelling and positive by Lemma~\ref{lem:pattern} applied to $R_3$.

\emph{Packings.} For fixed $\tau$, the sum over $(T_1,T_2)$ in~\eqref{eq:two-reserves} is the number of pairs consisting of disjoint perfect matchings $M_r$ of $U_r$ $(r\in R_{12})$ and a packing $\calP$ counted by $W$. Given such a pair, form the packing
\[
  \calP'=\calP\cup\{\{r\}\cup e:r\in R_{12},\,e\in M_r\}\cup\{\{r,r',\tau(rr')\}:r,r'\in R_{12}\}
\]
on $V'$. Its blocks are edge-disjoint. For $r\in R_{12}$ the only uncovered pairs at $r$ are $r\,\tau(rs)$ with $s\in R_3$, so $r$ has degree $k$ in the leave. The degree of $v\in V$ in the leave is $d_v^{(3)}$ plus the number of such pairs at $v$. If $v=\tau(rs)$ with $r\in R_{12}$ and $s\in R_3$, this is $(k-1)+1=k$. If $v=\tau(ss')$ with $s,s'\in R_3$, it is $k-2$, and otherwise it is $k$. So $\calP'$ is counted by $Z(\tau_3)$, where $\tau_3$ is the restriction of $\tau$ to the pairs of $R_3$.

Conversely, let $\tau_3$ and a packing $\calP'$ counted by $Z(\tau_3)$ be given, and suppose that the following pattern holds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item $\im\tau_3$ does not meet $R_{12}$. All pairs of $R_{12}$ are covered by blocks whose third points lie in $V\setminus\im\tau_3$, and these $\binom{2k}2$ third points are different.
  \item The $2k$ sets of neighbours of the points of $R_{12}$ in the leave are pairwise disjoint subsets of $V$ that do not meet $\im\tau_3$ or the third points in~(a).
\end{enumerate}
Then there are exactly $(k!)^{2k}$ ways to choose, for every $r\in R_{12}$, a bijection between the neighbours of $r$ in the leave and $R_3$. Each choice determines the values $\tau(rs)$ and thus an injection $\tau$ that extends $\tau_3$, and the preceding construction is reversed. So the sum of the inner sums in~\eqref{eq:two-reserves} over all $\tau$ is $(k!)^{2k}$ times the number of pairs $(\tau_3,\calP')$ with this pattern.

We show that the pattern has probability $1-O(k^4/n)$ if $\tau_3$ is uniform and $\calP'$ is uniform among the packings counted by $Z(\tau_3)$. The law of $(\tau_3,\calP')$ is invariant under permutations of $V'$. So we may fix $(\tau_3,\calP')$ and let the points of $R_{12}$ be a uniform sequence of $2k$ different points of $V'$. We use that the leave has maximum degree $k$, that $|\im\tau_3|<k^2$, and that the blocks at a point form a matching. The failure probabilities are at most as follows.
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item A sampled point is in $\im\tau_3$, a pair of sampled points is uncovered, or three sampled points form a block: $O(k^3/n)$.
  \item Two pairs have the same third point: this is impossible for pairs with a common point. For disjoint pairs, given the third point of the first pair, the second pair forms a block with it with probability $O(1/n)$. In total $O(k^4/n)$.
  \item The third point of a sampled pair, or a neighbour in the leave of a sampled point, lies in $\im\tau_3$: a given point of $\im\tau_3$ is the third point of a random pair with probability $O(1/n)$ and a neighbour of a random point with probability $O(k/n)$. In total $O(k^4/n)$.
  \item Two sampled points have a common neighbour in the leave: $O(k^2\cdot k^2/n)$.
  \item The third point of the pair $rr'$ is a neighbour of a sampled point $r''$: this is impossible for $r''\in\{r,r'\}$, and otherwise it has probability $O(k/n)$. In total $O(k^4/n)$.
\end{itemize}
Therefore
\begin{equation}
  \sum_\tau\sum_{(T_1,T_2)}\col_1(T_1)\col_2(T_2)\,W(T_1,T_2)=(1+o(1))\,(k!)^{2k}\sum_{\tau_3}Z(\tau_3).
  \label{eq:sumZ}
\end{equation}

\emph{Graphs.} Let $\GG'$ be the uniform law on the graphs on $V'$ with degrees $k-2$ on $\im\tau_3$ and $k$ elsewhere, and let $c'=\Exp_{\GG'}[\col_{\tau_3}]$. Again $c'$ is independent of $\tau_3$ and positive, since a system realizing $\tau_3$ supplies a coloured leave. We claim that
\begin{equation}
  c'=(1+o(1))\,(k!)^{2k}c_\circ .
  \label{eq:cprime}
\end{equation}
Let $\tau_3$ be uniform, and let $E$ be the event that no edge of the graph lies inside $R_{12}$, that $\im\tau_3$ does not meet $R_{12}$, and that the sets of neighbours of the points in $R_{12}$ are disjoint from each other and from $\im\tau_3$. We consider two laws for the graph: the law $\GG'$, and the law with density $\col_{\tau_3}/c'$ with respect to it. In both cases the joint law with $\tau_3$ is invariant under permutations of $V'$, and the bounds above, without those about third points, show that $E$ has probability $1-O(k^4/n)$. Hence
\[
  \Exp\bigl[\col_{\tau_3}\bigm|E\bigr]\,\Prob(E)=\Exp\bigl[\col_{\tau_3}\one_E\bigr]=(1-o(1))\,c'
\]
under $\GG'$, and so $c'=(1+o(1))\Exp[\col_{\tau_3}\mid E]$. Now fix $\tau_3$ and the edges at $R_{12}$ such that $E$ holds. Under $\GG'$ the rest of the graph is uniform among the graphs on $V$ with degrees $k-2$ on $\im\tau_3$, $k-1$ on the neighbours of $R_{12}$, and $k$ elsewhere. A colouring by $R_3$ gives different colours to the $k$ edges at each $r\in R_{12}$. There are $(k!)^{2k}$ possibilities. Each of them leaves on $V$ a palette class of the type of $\calT_3$, for an injection $\tau$ that extends $\tau_3$. The $\binom{2k}2$ values for pairs inside $R_{12}$ do not enter these palettes and can be chosen distinctly among the $N-O(k^2)$ unused points. The mean number of colourings of this class is $c_\circ$. This proves~\eqref{eq:cprime}.

By~\eqref{eq:sumZ} and~\eqref{eq:cprime} the left-hand side of~\eqref{eq:two-reserves} is $(1+o(1))\,c'\sum_{\tau_3}Z(\tau_3)$. There are $(N')_{\binom k2}$ injections $\tau_3$, and $Z(\tau_3)=a_{I'}(N')\,\Prob_{I'}(d=d^*)$ with the list $d^*$ for the reserve size $k$. So this is $(1+o(1))U_k$.
\end{proof}

It is essential to use both laws for the event $E$. A high probability of $E$ under $\GG'$ alone would not control the mean of $\col_{\tau_3}$.

\begin{corollary}
\label{cor:reduction}
Suppose that $w>0$ and that~\eqref{eq:host} holds for some fixed $0<\kappa\le\frac1{200}$ and some $k\asymp n^\kappa$. Then $\log S_n=L_n+cn+C_0+o(1)$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:pattern}, and since $Q_H$ does not depend on $\tau$, $S_n=(1+O(H^4/n))\sum_\tau Q_H$, where the sum has $(N)_m$ terms. By Propositions~\ref{prop:three} and~\ref{prop:two-reserves}, $S_n=(1+o(1))U_k$. Now use Proposition~\ref{prop:ledger} for the reserve size $k$.
\end{proof}


\section{Packings That Avoid a Fixed Sparse Graph}
\label{sec:host}

In this section we prove the concentration statement~\eqref{eq:host} and complete the proof of Theorem~\ref{thm:main}. We fix $0<\kappa\le\frac1{200}$ and an integer $k\asymp N^\kappa$. The point set $V$ has $N$ elements. We also use sets with $N-O(k)$ points and the same $k$, and all estimates are uniform for such changes. All constants depend only on $\kappa$, on the fixed multipliers of the tests, on the sizes of the prescriptions and on the constants in~\eqref{eq:host-assump}. They do not depend on $F$, $d$ or $N$. This is also true for the constants in negligible errors.

\subsection{Statement of the local law}

Let $F$ be a graph on $V$, called the \emph{forbidden graph}. Let $\Omega(F,d)$ be the set of packings on $V$ that use no pair of $F$ and for which the graph $A$ of the pairs outside $F$ that are not covered has the degree list $d$. In this section $A$ is called the \emph{free leave}, and a pair is called \emph{free} if it is an edge of $A$. So every pair is either forbidden, free or covered. We always assume that
\begin{equation}
  F\text{ has maximum degree }O(k),\qquad d_i=k+O(1)\quad\text{for all }i .
  \label{eq:host-assump}
\end{equation}

A prescription $\calS=(\calB,E)$ consists of a bounded number of triangles and a bounded number of pairs, as in Section~\ref{sec:pinning}. It is \emph{compatible} if no pair is used twice and no pair of $F$ is used. $\Prob(\calS)$ is the probability that the triangles in $\calB$ are blocks and the pairs in $E$ are free. Put
\begin{equation}
  h:=\frac1N\sum_id_i=k+O(1),\qquad \pb:=\frac hN,\qquad
  M(\calS):=N^{-|\calB|}(Nh)^{-|E|}\prod_i(d_i)_{\deg_Ei}
  \label{eq:host-M}
\end{equation}
for compatible $\calS$, and $M(\calS):=0$ otherwise.

\begin{theorem}[Fixed-host local law]
\label{thm:host-law}
Assume~\eqref{eq:host-assump}, and suppose that both $\deg_F$ and $d$ are constant outside a set of $O(k^2)$ points. If $\Omega(F,d)\ne\emptyset$, then for every compatible prescription of bounded size, under the uniform law on $\Omega(F,d)$,
\begin{equation}
  \Prob(\calS)=\Bigl(1+O\Bigl(\frac kN\Bigr)\Bigr)M(\calS).
  \label{eq:host-law}
\end{equation}
The constants depend only on $\kappa$, the size of the prescription and the constants in the assumptions.
\end{theorem}

The proof of Theorem~\ref{thm:pinned-law} does not apply directly, because the exchange of two points $y,z$ along a path is not allowed if it creates a forbidden pair, and a positive proportion of the paths may be blocked in this way. We proceed in two stages. In the first stage (Sections~\ref{sec:host-tests} to~\ref{sec:host-switch}) we prove~\eqref{eq:host-law} for packings whose free leave passes certain loose tests, and we show that changing the tests by constant factors has a negligible effect. In the second stage (Sections~\ref{sec:host-deletion} to~\ref{sec:host-return}) we prove that almost all packings pass the tests. For this we delete three random groups of points. They produce three graphs that pass the tests for \emph{every} original packing, and the first stage can be applied with one of these graphs free and the original leave fixed.

The constants are chosen in the following order: $\kappa$ and the constants in~\eqref{eq:host-assump}; the length $j$ of the chains; the number of iterations in Proposition~\ref{prop:host-restricted}; the maximal size of the prescriptions that occur; the multipliers of the tests, including $a_0$ in Lemma~\ref{lem:host-smoothing}; the constants $C_1,C_2,C_3$ in that lemma, which depend on these multipliers; the exponent $K$ in the negligible errors; and finally $N$.

\subsection{Tests and chains}
\label{sec:host-tests}

For $a>0$ let $\calG_a(F)$ be the set of graphs $A$ on $V$, disjoint from $F$, with
\begin{equation}
\begin{split}
  \Bigl|A(S,T)-\frac kN|S||T|\Bigr|&\le a\,k^{9/10}\sqrt{|S||T|}\qquad(S,T\subseteq V),\\
  |A_i\cap A_j|&\le a\,k^{7/10}\qquad(i\ne j),\\
  |A_i\cap F_j|&\le a\,k^{7/10}\qquad(\text{all }i,j).
\end{split}
\label{eq:tests}
\end{equation}
Let $Z_a(F,d)$ be the number of packings in $\Omega(F,d)$ whose free leave is in $\calG_a(F)$. By Lemma~\ref{lem:norm}, on $\calG_a(F)$ we have $\|A-\frac kNJ\|=O_a(k^{9/10}\log N)$.

We use open chains as in Section~\ref{sec:pinning}: a chain of length $\ell$ at the root $x$ alternates $\ell$ free steps and $\ell-1$ links in the matching $\mathsf Q_x$, its ends are different from each other and from $x$, and its interior points are distinct and avoid an excluded set of bounded size that contains the root and the ends. In this section we fix
\[
  j:=\lceil1000/\kappa\rceil+100 .
\]

\begin{lemma}
\label{lem:host-chains}
Let $a>0$ be fixed, let $A\in\calG_a(F)$ be the free leave of a packing, and let $\ell\in\{j-1,j\}$. The number of open chains of length $\ell$ at a given root with given ends is $(1+O_a(k^{-3/10}))\,k^\ell/N$.
\end{lemma}

\begin{proof}
We repeat the proof of Lemma~\ref{lem:chain-count}. The set $\Sigma$ of points that are matched by the remaining pairs of $\mathsf Q_x$ now misses $x$, the points of $A_x\cup F_x$ and $O(1)$ other points, so $s=|\Sigma|=N-O(k)$. By~\eqref{eq:tests}, for $u\ne x$ the row sums of $A/k$ over $\Sigma$ are $1+O(k^{-3/10})$, and $A/k-J/s$ has norm $O(k^{-1/10}\log N)$ on $\Sigma$. A product with at least one factor $A/k$ has entries $O(1/k)$. In a product with at least $\lceil100/\kappa\rceil$ factors the word without $J$ has norm $O(N^{-9})$, and every other word that contains a factor $A/k-J/s$ has entries $O(k^{-3/10}/s)$, by the row sums. So the entries are $(1+O(k^{-3/10}))/N$. Repeated points cost a share $O(1/k)$, as before.
\end{proof}

\subsection{Smoothing by alternating cycles at one point}
\label{sec:host-smoothing}

\begin{lemma}
\label{lem:host-smoothing}
For all fixed $0<a<a'$ the difference $Z_{a'}(F,d)-Z_a(F,d)$ is negligible relative to $Z_{a'}(F,d)$. That is, it is at most $C_KN^{-K}Z_{a'}(F,d)$ for every $K$.
\end{lemma}

\begin{proof}
A \emph{rooted cycle} in a packing consists of a point $x$ and a cycle on $2j$ distinct points different from $x$ whose edges are alternately free pairs and pairs of $\mathsf Q_x$. The corresponding \emph{move} replaces the $j$ blocks through $x$ that belong to the pairs of $\mathsf Q_x$ on the cycle by the $j$ triangles formed by $x$ and the free pairs of the cycle. All pairs $xv$ with $v$ on the cycle remain covered. No pair of $F$ is used, because the new triangles consist of such pairs and of pairs that were free. Every point of the cycle loses one free pair and gains one, so the result is again in $\Omega(F,d)$. The same rooted cycle reverses the move.

Define a Markov chain on $\Omega(F,d)$ in discrete time as follows. Every rooted cycle is chosen with probability $1/(C_1Nk^j)$, where $C_1$ is a large constant, and the move is performed. With the remaining probability nothing happens. To have a well-defined symmetric kernel on the whole space, we suppress all transitions from and to packings that have more than $C_1Nk^j$ rooted cycles. Let $a_0$ be a constant, to be chosen below in terms of $a$ and $a'$. We will see that for large $C_1$ no transition from a packing with $A\in\calG_{a_0}(F)$ is suppressed. A move changes at most $2j$ free pairs, so it leads from $\calG_{a_0}(F)$ to $\calG_{2a_0}(F)$, and it suffices to bound the number of rooted cycles for $A\in\calG_{2a_0}(F)$. We first count moves before suppression.

\emph{Rates.} Let $uv$ be a free pair. At a root $x$ outside $\{u,v\}\cup A_u\cup A_v\cup F_u\cup F_v$ both $u$ and $v$ are matched in $\mathsf Q_x$. Their partners $u',v'$ are different from each other and from $u,v$, because $uv$ is not covered. The rooted cycles at $x$ through the free pair $uv$ correspond to the open chains of length $j-1$ from $u'$ to $v'$ that avoid $u$ and $v$. For other roots there are none. Now let $uv$ be a covered pair, and let $x$ be the third point of its block. A move makes $uv$ free if and only if its root is $x$ and $uv$ is a link of the cycle. These rooted cycles correspond to the open chains of length $j$ from $u$ to $v$ at the root $x$. The ordered ends fix the direction of traversal, so each cycle is counted once. By Lemma~\ref{lem:host-chains} the total proposal weights for deleting a given free pair and adding a given covered pair are, respectively,
\begin{equation}
  \lambda\bigl(1+O(k^{-3/10})\bigr)\quad\text{and}\quad\lambda\,\frac kN\bigl(1+O(k^{-3/10})\bigr),\qquad \lambda:=\frac1{C_1Nk},
  \label{eq:host-rates}
\end{equation}
uniformly for $A\in\calG_{2a_0}(F)$. Summing the deletion counts over the $O(Nk)$ free pairs counts each cycle $j$ times, giving $O(Nk^j)$ cycles. Choosing $C_1$ above this implied constant makes~\eqref{eq:host-rates} the actual transition probabilities on $\calG_{a_0}(F)$.

\emph{Drift.} Let $S,T\subseteq V$ with $s=|S|\le t=|T|$, and let $Y=A(S,T)-\frac kNst$. By~\eqref{eq:host-rates}, as long as $A\in\calG_{a_0}(F)$,
\begin{equation}
  \Exp[\Delta Y\mid\calP]=-\lambda Y+O(\lambda\,s\,k^{7/10}),\qquad \Exp[(\Delta Y)^2\mid\calP]=O(\lambda\,ks),
  \label{eq:host-driftY}
\end{equation}
where $\Delta$ denotes the increment in one step. Indeed all but $O(ks)$ of the pairs in $S\times T$ are covered or free, we have $A(S,T)=O(ks)$ and $\frac kNst\le ks$, the expected number of changes in the rows of $S$ is $O(\lambda ks)$, and each step changes $Y$ by a bounded amount.

Let $X=|A_u\cap A_v|$ with $u\neq v$, or $X=|A_u\cap F_v|$. Then
\begin{equation}
  \Exp[\Delta X\mid\calP]\le-\tfrac12\lambda X+O\Bigl(\lambda\frac{k^2}N\Bigr),\qquad \Exp[(\Delta X)^2\mid\calP]=O(\lambda k).
  \label{eq:host-driftX}
\end{equation}
Every element $z$ of the intersection is lost if the pair $uz$ is deleted. The pairs that are added in one step form a matching, so an element can be gained only if one pair is added and the other one is already present or in $F$. There are $O(k)$ candidates.

\emph{Noise.} Let the chain start at a packing with $A\in\calG_{a'}(F)$, and run it for $m_0=\lceil C_2/\lambda\rceil$ steps, where $C_2$ is a large constant. In the estimates below we follow it only until $A$ leaves $\calG_{a_0}(F)$. The kernel itself is not changed. Let $\varrho=\lambda$ for a statistic $Y$ and $\varrho=\lambda/2$ for a statistic $X$. Up to and including the stopping time we have
\[
  Y_i=(1-\varrho)^iY_0+\sum_{i'<i}(1-\varrho)^{i-1-i'}(\mathsf r_{i'}+\mathsf m_{i'+1}),
\]
where $\mathsf r_{i'}$ is the drift error and $\mathsf m_{i'+1}=\Delta Y_{i'}-\Exp[\Delta Y_{i'}\mid\mathcal F_{i'}]$ for the history $\mathcal F_{i'}$ through time $i'$. For $X$ we use the corresponding centred increment and an upper bound in place of equality. For fixed $i$ the geometric weights are deterministic and at most one, and the indicator that the chain has not stopped by $i'$ is $\mathcal F_{i'}$-measurable. The weighted increments, set to zero after stopping, are therefore bounded martingale differences with conditional variances summing to $O(ks)$ for $Y$ and to $O(k)$ for $X$. By Freedman's inequality the martingale part exceeds $u$ in absolute value at a given time $i\le m_0$ with probability at most $2\exp(-cu^2/(ks+u))$, where $s=1$ for the statistics $X$.

For $Y$ we may assume $1\le s\le t$, since empty rectangles give zero. Take $u=\frac a4k^{9/10}\sqrt{st}$. If $t/s\ge C_3k^{1/5}$ for a large constant $C_3$, then the first test in~\eqref{eq:tests} holds with multiplier $a$ for trivial reasons, since $|Y|=O(ks)$. Otherwise $u=O(ks)$, so $u^2/(ks+u)\ge ck^{4/5}t$, which dominates the logarithm of the $N^{2t}$ possible choices at fixed sizes. So the bound holds simultaneously for all $S,T$ and all times $i\le m_0$, outside a negligible probability. For $X$ take $u=\frac a4k^{7/10}$. The exponent is at least $ck^{2/5}$, which is also sufficient.

\emph{Conclusion.} The sum of the drift errors is $O(sk^{7/10})$ for $Y$ and $O(k^2/N)$ for $X$. Both are smaller than one eighth of the bounds in~\eqref{eq:tests} with multiplier $a$. So outside a negligible probability every statistic is at most $(a'+\frac a2)$ times its bound with multiplier one, up to and including the stopping time. If $a_0>a'+a$, this shows that the chain does not stop before time $m_0$. If $C_2$ is large enough, then $(1-\varrho)^{m_0}a'\le\frac a4$, and $A\in\calG_a(F)$ at time $m_0$.

So for every starting point counted by $Z_{a'}$ the probability to be at time $m_0$ in the set counted by $Z_a$ is at least $1-\epsilon'$ with a negligible $\epsilon'$. The kernel is symmetric, hence doubly stochastic. Summing over the starting points gives $(1-\epsilon')Z_{a'}(F,d)\le Z_a(F,d)$. We have not used that the chain is irreducible.
\end{proof}

\subsection{The local law under the tests}
\label{sec:host-restricted}

\begin{proposition}
\label{prop:host-restricted}
Assume~\eqref{eq:host-assump}, let $a>0$ be fixed and suppose that $Z_a(F,d)>0$. Then~\eqref{eq:host-law} holds for the uniform law on the packings in $\Omega(F,d)$ whose free leave is in $\calG_a(F)$. It is not required that $\deg_F$ or $d$ be nearly constant beyond~\eqref{eq:host-assump}.
\end{proposition}

\begin{proof}
We take $a=1$; the proof for other $a$ is the same. We follow Section~\ref{sec:pinning} and describe all steps, with emphasis on the changes. Let $\Prob$ refer to the restricted law, let $w(\calS)=\pb^{|E|}N^{-|\calB|}$, $\dfc(\calS)=\Prob(\calS)-M(\calS)$, and
\[
  \eta:=k^{-1/20},\qquad \epsilon_*:=\frac kN .
\]
For compatible prescriptions of bounded size $M(\calS)\asymp w(\calS)$.

\emph{Marginal relations.} Let $\Gamma$ be the graph of the pairs used by $\calS$ and $r_i=d_i-\deg_Ei$. In the sums below $j'$ and $l$ run over all points for which the new pair $ij'$, respectively the new block $ijl$, is not already in $\calS$ and the resulting prescription is compatible. For every $i$, and for every pair $ij\notin\Gamma\cup F$ with $i\ne j$,
\begin{align}
  \sum_{j'}\dfc(\calS+ij')&=r_i\,\dfc(\calS)+O(h\,w(\calS)\,\epsilon_*),\label{eq:host-L}\\
  \sum_l\dfc(\calS+ijl)&=\dfc(\calS)-\dfc(\calS+ij)+O(w(\calS)\,\epsilon_*).\label{eq:host-B}
\end{align}
For the probabilities both relations hold without error. For $M$ in place of $\dfc$, the first sum is $r_iM(\calS)\sum_{j'}r_{j'}/(Nh)$, and the points that are missing in the sum have total weight $O(k\cdot k)/(Nh)=O(k/N)$. In the second relation each of the $N-O(k)$ possible points $l$ contributes $M(\calS)/N$, and $M(\calS+ij)=O(\pb\,w(\calS))$.

\emph{Paired toggles.} We use the edge comparison and the block comparison of Section~\ref{sec:toggles} with the present $j$. The points $a$ and $b$ are chosen such that the prescribed pairs are not in $F$. Toggles use only pairs that are free or covered, so they respect $F$. Lemma~\ref{lem:paired} holds without change on $\Omega(F,d)$. The restriction to $\calG_1(F)$ is not exactly preserved. But two toggles change a bounded number of free pairs. So they map packings with $A\in\calG_{1/2}(F)$ to packings with $A\in\calG_1(F)$. By Lemma~\ref{lem:host-smoothing}, and since each packing has at most $N^{O(1)}$ configurations, the sums of $\Prob$ over all forward and over all reverse configurations agree up to a negligible error. For $M$ the two sums are equal term by term. The toggles preserve $\Gamma$, and hence compatibility with $F$, as well as $|\calB|$, $|E|$ and all degrees $\deg_Ei$, and $M$ depends only on these. Negligible errors are omitted below. This is legitimate, since all weights $w(\calS)$ are bounded below by a fixed power of $N^{-1}$.

\emph{Crude bound.} We claim that $\Prob(\calS)=O(w(\calS))$. The proof of Lemma~\ref{lem:crude} applies, with $\Lambda=h^j/N$ and Lemma~\ref{lem:host-chains}. In the edge comparison there are $N-O(k)$ choices of $b$ such that $xb$ is covered. In both comparisons the point $y$ is chosen among the free neighbours of $b$ such that $ya$ is covered. This excludes the points of $A_b\cap A_a$ and $A_b\cap F_a$, of which there are $O(k^{7/10})$ by~\eqref{eq:tests}. The upper bounds for the reverse configurations are not affected by $F$.

\emph{Contraction.} Suppose that $|\dfc(\calS)|=O(w(\calS)\delta)$ for all fixed sizes, with $\epsilon_*\le\delta\le1$, and put $\epsilon=\eta\delta+\epsilon_*$. We claim that for chains of length $\ell\in\{j-1,j\}$ with given ends whose interior avoids all points of $\calS$
\begin{equation}
  \frac N{h^\ell}\sum\dfc(\calS+\text{chain})=\dfc(\calS)+O(w(\calS)\,\epsilon).
  \label{eq:host-contraction}
\end{equation}
The sum is over all choices of distinct interior points, and incompatible prescriptions contribute zero. We follow the proof of Proposition~\ref{prop:contraction}.

\emph{(a) Words with a dummy step.} Cut at a dummy step and sum over the loose points from the cut outwards. By~\eqref{eq:host-L} a real step contributes the factor $r_u/h=1+O(1/k)$, and by~\eqref{eq:host-B} a link with retained point $u$ contributes the factor one up to an additional free pair $xu$ and admissible errors, \emph{provided that} $xu\notin F$. If $xu\in F$, then the link contributes zero. In this case $u$ is still to be summed and has only $O(k)$ possible values. The remaining real or dummy step at $u$ carries weight $\pb/h=1/N$ or $1/N$, respectively, so replacing zero by the main term costs $O(w\delta k/N)$ in total. All other estimates are as before.

\emph{(b) The centred product for $\Prob$.} We use the conventions in the proof of Proposition~\ref{prop:contraction}. Dummy steps may be loops, may coincide with links or with other steps, and may be pairs of $F$, and they are counted with multiplicity. A real step that is a loop, a link pair or a pair of $F$ gives zero for $\Prob$ and for $M$. With $\Tm=A/h-J/N$ we have $\|\Tm\|=O(k^{-1/10}\log N)$ on $\calG_1(F)$, including the change from $k$ to $h$. The unrestricted centred sum is bounded, for each packing, by $N\|\Tm\|^\ell\le N^{-10}$, and the crude bound gives $O(wN^{-10})$.

\emph{(c) Repeated points.} The bound~\eqref{eq:repeat-bound} holds as before, since forbidden pairs only decrease the number of terms. So sequences with repetitions contribute $O(w\delta/h)$ to the centred sum of $\dfc$.

\emph{(d) The centred product for $M$.} Write $m_0$ for the number of link occurrences beyond the first occurrence of each distinct link, denoted by $a$ in~\eqref{eq:repeat-bound}. For patterns with $m_0\ge\ell/10$ the bound $O(h^{-m_0})$ suffices. Otherwise there are at least $\ell-2-4m_0$ clean steps. Consider first the choices of points for which some clean step is a pair of $F$. The two end points of this step then have $O(Nk)$ instead of $N^2$ possible values. So these choices contribute $O(wk/N)=O(w\epsilon_*)$, no matter whether the steps are real or dummy. For all other choices of points, sum over real and dummy at each clean step. Since $M$ is a product and the end points of a clean step $uv$ occur on no other step, each clean step contributes the factor
\[
  \frac1N\Bigl(\frac{d_ud_v}{h^2}-1\Bigr)=O\Bigl(\frac1{kN}\Bigr)
\]
independently of the others. Whether a clean step is real does not influence the compatibility of the rest. We gain $k^{-(\ell-2-4m_0)}\le N^{-10}$.

Together (b), (c) and (d) show that the centred product contributes $O(w\epsilon)$ over distinct interior points. With~(a) this proves~\eqref{eq:host-contraction}.

\emph{Improvement.} In the edge comparison fix a fresh point $b$ with $xb\notin F$. As in~\eqref{eq:edge-skeleton},
\[
  \sum_{y,u,v}\dfc(\calS,xa,yb,xbu,yav)=\sum_{y,u,v}\dfc(\calS,xb,ya,xau,ybv)+O(w\,\pb h\,\epsilon).
\]
Sum over $u$ and $v$ by~\eqref{eq:host-B} and over $y$ by~\eqref{eq:host-L}. The $O(k)$ points $y$ with $ya\in F$ or $yb\in F$ have to be omitted, which costs a relative error $O(\delta k/N)$. The multipliers $r_b$ and $r_a$ are $h+O(1)$. So $\dfc(\calS,xa)-\dfc(\calS,xb)=O(w\,\pb\,\epsilon)$. Averaging over all fresh $b$ with $xb\notin F$ by~\eqref{eq:host-L} gives $\dfc(\calS,xa)=\pb\,\dfc(\calS)+O(w\,\pb\,\epsilon)$. In the block comparison fix a fresh point $a$ with $xa\notin F$. As in~\eqref{eq:block-skeleton} we get
\[
  \sum_{y,v}\dfc(\calS,xa,yb,xbc,yav)=\frac1h\sum_{y,z,u,v}\dfc(\calS,xb,bc,ya,xcz,xau,ybv)+O(w\,\pb^2\epsilon),
\]
and the same summations, which use that $xa$ and $xc$ are not in $F$, give $h\,\dfc(\calS,xa,xbc)=\dfc(\calS,xb,bc)+O(w\,\pb^2\epsilon)$. Averaging over $a$ we obtain $\dfc(\calS,xbc)=N^{-1}\dfc(\calS)+O(wN^{-1}\epsilon)$. By induction on the size of the prescription, starting from $\dfc(\emptyset)=0$, the hypothesis holds with $O(\epsilon)$ instead of $\delta$. Start with $\delta=1$ and iterate $\lceil40/\kappa\rceil$ times. As $\eta^{40/\kappa}=k^{-2/\kappa}=O(N^{-2})$, we end with $\delta=O(\epsilon_*)=O(k/N)$. Only finitely many sizes of prescriptions occur.
\end{proof}

\subsection{Changing the forbidden graph}
\label{sec:host-switch}

\begin{lemma}
\label{lem:host-switch}
Assume~\eqref{eq:host-assump}. Let $a_1,a_2,a_3,a_4$ be distinct points with $a_1a_2,a_3a_4\in F$ and $a_1a_3,a_2a_4\notin F$, and let $F'=F-a_1a_2-a_3a_4+a_1a_3+a_2a_4$. Then
\begin{equation}
  |Z_1(F',d)-Z_1(F,d)|=O\Bigl(\frac kN\Bigr)\bigl(Z_1(F',d)+Z_1(F,d)\bigr).
  \label{eq:host-switch}
\end{equation}
\end{lemma}

\begin{proof}
Let $F_0=F-a_1a_2-a_3a_4$, and let $d^+$ be the list $d$ with $1$ added at the four points. A packing in $\Omega(F,d)$ is the same as a packing in $\Omega(F_0,d^+)$ in which the pairs $a_1a_2$ and $a_3a_4$ are free. The two free leaves differ only in these two pairs. So if one of them passes the tests~\eqref{eq:tests} with multiplier $\frac12$ or $1$, relative to its own forbidden graph, the other one passes them with multiplier $1$ or $2$, respectively. Hence $Z_1(F,d)$ lies between the numbers of packings in $\Omega(F_0,d^+)$ with $a_1a_2,a_3a_4$ free that pass the tests with multipliers $\frac12$ and $2$. By Lemma~\ref{lem:host-smoothing} these two numbers differ from each other, and from the corresponding number for the multiplier $1$, by a negligible proportion of $Z_1(F_0,d^+)$. The same holds for $F'$ and the pairs $a_1a_3,a_2a_4$.

If one of $Z_1(F,d)$, $Z_1(F',d)$ is positive, then $Z_2(F_0,d^+)>0$, and $Z_1(F_0,d^+)>0$ by Lemma~\ref{lem:host-smoothing}. By Proposition~\ref{prop:host-restricted} both pairs of pairs are free with probability $(1+O(k/N))\,d_{a_1}^+d_{a_2}^+d_{a_3}^+d_{a_4}^+/(\sum d_i^+)^2$ under the restricted law on $\Omega(F_0,d^+)$. The main term is the same for both and of order $(k/N)^2$. So the negligible errors do not matter, and~\eqref{eq:host-switch} follows.
\end{proof}

Consider a bounded number of graphs $G_1,\dots,G_q$ with prescribed degrees $k+O(1)$ that are disjoint and avoid a graph $F_*$ of maximum degree $O(k)$, as in Proposition~\ref{prop:gap}. Every switching changes the union $F=G_1+\dots+G_q+F_*$ as in Lemma~\ref{lem:host-switch}. Since $k^3=o(N)$, Corollary~\ref{cor:moments} shows the following.

\begin{corollary}
\label{cor:host-restricted-moments}
Let $\QQ_*$ be the uniform law on these tuples, and let $d$ be a list with $d_i=k+O(1)$. If $\mathsf Z:=Z_1(G_1+\dots+G_q+F_*,d)$ is not identically zero, it is positive everywhere, and $\Exp_{\QQ_*}[(\mathsf Z/\Exp\mathsf Z)^s]=1+o(1)$ for $s=2,4,8$.
\end{corollary}

\subsection{The tests for random graphs}

\begin{lemma}
\label{lem:host-random}
Let $G$ be a uniform graph with degrees $d_i=k+O(1)$ that avoids a fixed graph $F_*$ of maximum degree $O(k)$. For every fixed $a>0$, outside a negligible probability $G\in\calG_a(F_*)$. The same is true if the last test in~\eqref{eq:tests} is required for any family of $N^{O(1)}$ fixed sets of size $O(k)$ in place of the sets $F_j$.
\end{lemma}

\begin{proof}
Let $r=\frac12\sum d_i$ be the number of edges. Consider the chain that chooses each of the replacements of two edges $u_1u_2,u_3u_4$ by $u_1u_3,u_2u_4$ with probability $1/(C_1r^2)$ and performs it if the result is a simple graph that avoids $F_*$. The kernel is symmetric. For a given edge all but $O(k^2)$ of the $2(r-1)$ replacements that remove it are permitted. So it is deleted with probability $\lambda(1+O(k/N))$, where $\lambda=2/(C_1r)$. A pair $uv$ that is not an edge is added with probability at most $d_ud_v/(C_1r^2)=\lambda\frac kN(1+O(1/k))$. In each row the total rate of additions equals the total rate of deletions, which is $\lambda(k+O(1))$. The positive deviations of the addition rates from $\lambda k/N$ sum to $O(\lambda)$ per row by the pointwise bound, and the signed sum is $O(\lambda)$ by degree preservation. Hence the sum of absolute deviations is $O(\lambda)$. This gives the estimates~\eqref{eq:host-driftY} and~\eqref{eq:host-driftX} for all $G$, without a stopping time, where the error in the first one is even $O(\lambda s)$. The two edges that are added are disjoint.

Start the chain with the uniform law, which is stationary, and run it for $\lceil10\log N/\lambda\rceil$ steps. The initial values of the statistics are at most polynomial in $N$ and contribute $O(N^{-2})$ at the end. The squares of the geometric weights sum to $O(1/\lambda)$, so the variance and the tail bounds in the proof of Lemma~\ref{lem:host-smoothing} are valid here too. The law at the end is uniform.
\end{proof}

If $G_1,\dots,G_q$ is a uniform tuple of disjoint graphs avoiding $F_*$, then each $G_i$ is uniform given the others. So outside a negligible probability each $G_i$ passes the tests with any fixed multiplier relative to the union of $F_*$ and all other graphs.

\subsection{Deleting three groups of points}
\label{sec:host-deletion}

We now assume the hypotheses of Theorem~\ref{thm:host-law}. So $\deg_F$ and $d$ are constant outside $O(k^2)$ points. Our aim is the following statement.

\begin{proposition}
\label{prop:host-tests}
Let $\Omega(F,d)\ne\emptyset$ be as in Theorem~\ref{thm:host-law}, and let $a>0$ be fixed. Under the uniform law on $\Omega(F,d)$ the probability that $A\notin\calG_a(F)$ is negligible.
\end{proposition}

Let $\calP\in\Omega(F,d)$, and let $A$ be its free leave. Let $R$ be a sequence of $3k$ distinct points of $V$, divided into three consecutive groups $R_1,R_2,R_3$ of $k$ points. Put
\[
  V'=V\setminus R,\qquad N'=N-3k,\qquad F_*=F[V'],\qquad A'=A[V'].
\]
We call $(\calP,R)$ \emph{admissible} if
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item at all points of $R$ the degrees in $F$ and in $A$ have their typical values, every pair $rs$ in $R$ is covered by a block, and the third point $t_{rs}$ of this block is in $V'$,
  \item the sets $F_r$, $A_r$ $(r\in R)$ and $\{t_{rs}\}$ $(r,s\in R)$ are pairwise disjoint subsets of $V'$.
\end{enumerate}
The \emph{pattern} of an admissible pair consists of $R$, the points $t_{rs}$ and the sets $A_r$, $r\in R$. For $r\in R$ the blocks through $r$ that contain no other point of $R$ define a perfect matching $M_r$ of the set
\[
  U_r=V'\setminus\bigl(F_r\cup A_r\cup\{t_{rs}:s\in R\setminus\{r\}\}\bigr).
\]
All these sets have the same even size $L'=N'-O(k)$. Let $T_i$ be the union of the matchings $M_r$ with $r\in R_i$. It belongs to the palette class $\calT'_i$ on $V'$ with the colours $R_i$ and the supports $U_r$. By~(b) a point misses at most two colours of a group, and at most $O(k^2)$ points miss a colour. The graph $A'$ has the degrees $d'_u=d_u-|\{r\in R:u\in A_r\}|\ge d_u-1$, which are determined by the pattern and are constant outside $O(k^2)$ points.

\begin{lemma}
\label{lem:host-bijection}
For a fixed pattern the admissible pairs $(\calP,R)$ with this pattern correspond bijectively to the data consisting of
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item pairwise disjoint graphs $A',T_1,T_2,T_3$ on $V'$ that avoid $F_*$, where $A'$ has the degree list $d'$ and $T_i\in\calT'_i$,
  \item a packing on $V'$ that covers exactly the pairs outside $F_*+A'+T_1+T_2+T_3$,
  \item for each $i$ a colouring of $T_i$ by perfect matchings $M_r$ of $U_r$, $r\in R_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
The packing in~(ii) consists of the blocks inside $V'$. Conversely, add to it the triangles $\{r\}\cup e$ with $e\in M_r$ and the triangles $\{r,s,t_{rs}\}$. A pair $rv$ with $v\in V'$ is forbidden if $v\in F_r$, free if $v\in A_r$, and otherwise covered exactly once. Pairs inside $R$ are covered once, and so are the pairs inside $V'$ that are outside $F_*+A'$.
\end{proof}

We call the pair, or the corresponding data, \emph{good} if
\begin{equation}
  T_i\in\calG_1\Bigl(F_*+A'+\sum_{i'\ne i}T_{i'}\Bigr)\quad\text{on }V'\text{ for }i=1,2,3 .
  \label{eq:host-good}
\end{equation}

\begin{lemma}
\label{lem:host-sampling}
Let $R$ be a uniformly random sequence of $3k$ distinct points. Then, uniformly over \emph{all} $\calP\in\Omega(F,d)$, the pair $(\calP,R)$ is admissible and good with probability $1-o(1)$.
\end{lemma}

\begin{proof}
Fix $\calP$. \emph{Admissibility.} Sampled points that are atypical, sampled pairs that are not covered, and blocks with three sampled points cost $O(k^3/N)$. Two sampled points have a common neighbour in $A+F$ with probability $O(k^2\cdot k^2/N)$ in total, since all degrees are $O(k)$. The third points of two sampled pairs with a common point are different, and for disjoint pairs they agree with probability $O(1/N)$. So coincidences of third points cost $O(k^4/N)$. The point $t_{rs}$ is not a neighbour of $r$ or $s$ in $A+F$, and it is a neighbour of another sampled point with probability $O(k/N)$. This costs $O(k^4/N)$.

\emph{Rectangles.} We now sample the $3k$ points independently and uniformly with replacement. They are distinct with probability $1-o(1)$, so it suffices to show that the remaining properties fail with negligible probability in this model. For $r\in V$ let $\mathsf Q_r$ be the adjacency matrix of the matching of all pairs $uu'$ such that $\{r,u,u'\}$ is a block. For a random point $r$ its mean is $\frac1N(J-I-F-A)$, since each covered pair has exactly one third point. Let $X$ be the sum of the centred matrices $\mathsf Q_r-\Exp\mathsf Q_r$ over the $k$ sampled points of one group. They are independent and have norm at most $2$. In the expansion of $\Exp\tr X^{2q}$ only words in which every index occurs at least twice contribute. There are $O_q(k^q)$ such words, and each contributes $O_q(N)$. So $\Exp\tr X^{2q}=O_q(Nk^q)$, and $\Prob(\|X\|>k^{4/5})=O_q(Nk^{-3q/5})$. This is negligible, as $q$ is arbitrary. For distinct points and an admissible pattern the restriction of $\sum_{r\in R_i}\mathsf Q_r$ to $V'$ is $T_i$. The difference between $\frac kN(J-I-F-A)$ and $\frac k{N'}J$ on $V'$ has norm $O(k^2/N)$. Therefore $\|T_i-\frac k{N'}J\|\le2k^{4/5}$, which implies the first test for $T_i$.

\emph{Intersections with fixed sets.} Let $u\in V'$, and let $\mathsf W\in\{F_v,A_v\}$ for some $v$. The matching $\mathsf Q_r$ of a random point $r$ maps $u$ into $\mathsf W$ with probability $O(k/N)$, because each pair $uu'$ has at most one third point. So the probability that this happens for $q$ of the $k$ sampled points of a group is $O_q((k^2/N)^q)$. For each fixed $K>0$, choose a constant $q=q(K)$ large enough that $N^2(k^2/N)^q=O(N^{-K})$. A union bound over $u$ and $\mathsf W$ then shows that $|(T_i)_u\cap F_v|<q$ and $|(T_i)_u\cap A_v|<q$ outside probability $O(N^{-K})$.

\emph{Intersections of two moving rows.} Consider $(T_i)_u\cap(T_{i'})_v$, where $u\ne v$ if $i=i'$. A common element is witnessed by two sampled points $r,r'$ that are matched, respectively, with $u$ and with $v$ through the same point $u'$, that is, $\{r,u,u'\}$ and $\{r',v,u'\}$ are blocks. If $u=v$, then $r=r'$, which is impossible for two different positions with distinct points. If $u\ne v$, then $r\neq r'$, since $\mathsf Q_r$ is a matching. For two different positions in the sample the probability of being a witness is at most $\sum_{u'}N^{-2}\le1/N$. For distinct sampled points a given position occurs at most once as the first and at most once as the second element of a witness. Greedily selecting a witness and discarding all those incident to its positions removes at most three at a time. Thus $3q$ witnesses force $q$ on disjoint pairs of positions. For each fixed choice the witness events are independent in the original sampling with replacement, so a union bound gives $(3k)^{2q}N^{-q}$ before conditioning on distinctness. Choosing $q=q(K)$ large enough that $N^2(3k)^{2q}N^{-q}=O(N^{-K})$ and taking a union bound over $u,v$ shows that $|(T_i)_u\cap(T_{i'})_v|<3q$ outside probability $O(N^{-K})$.

For fixed $K$ even the sum of the bounds for the four graphs in the last test is $O_K(1)<k^{7/10}$ for large $N$. Thus the probability of admissibility and failure of~\eqref{eq:host-good} is negligible, since conditioning on distinctness costs a factor $1+o(1)$.
\end{proof}

\subsection{Coloured data at a fixed pattern}

Fix a pattern for which good data exist. Let $\calD'$ be the set of all data as in~(i) and~(ii) of Lemma~\ref{lem:host-bijection} that satisfy~\eqref{eq:host-good}. We do not require that the graphs $T_i$ have colourings. Let $\Prob_{\calD'}$ be the uniform law on $\calD'$. As in Section~\ref{sec:three} let $f_i(T_i)$ be the number of colourings of $T_i$, divided by its mean over the class $\calT'_i$.

\begin{lemma}
\label{lem:host-eighth}
Uniformly over all patterns for which good data exist:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item $\Exp_{\calD'}[f_1f_2f_3]=1+o(1)$.
  \item Let $\mathcal E_0$ be an event that is determined by $A'$. If the probability of $\mathcal E_0$ is negligible for a uniform graph with degrees $d'$ that avoids $F_*$ and two other given graphs, uniformly over all graphs of maximum degree $O(k)$ in place of these two, then $\Exp_{\calD'}[\one_{\mathcal E_0}f_1f_2f_3]$ is negligible.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\{i,i',l\}=\{1,2,3\}$, and let $\QQ_l$ be the uniform law on the triples $(A',T_i,T_{i'})$ of disjoint graphs that avoid $F_*$ and have the prescribed degrees. Put
\[
  \mathsf F_l:=F_*+A'+T_i+T_{i'},\qquad W_l:=Z_1(\mathsf F_l,d^{(l)}),
\]
on $V'$, where $d^{(l)}$ is the degree list of $\calT'_l$. The free leave of a packing counted by $W_l$ is the graph $T_l$. So $W_l$ counts the ways to complete $(A',T_i,T_{i'})$ to data as in~(i) and~(ii) such that the condition~\eqref{eq:host-good} holds for the index $l$. Let $W^*_l\le W_l$ be the number of completions for which it holds for all three indices. Then the law of $(A',T_i,T_{i'})$ under $\Prob_{\calD'}$ has the density $W^*_l/\Exp_{\QQ_l}W_l^*$ with respect to $\QQ_l$. Since good data exist, $W_l$ is not identically zero, and Corollary~\ref{cor:host-restricted-moments} applies to it.

We claim that
\begin{equation}
  \Exp_{\QQ_l}W^*_l=(1+o(1))\,\Exp_{\QQ_l}W_l .
  \label{eq:host-Wstar}
\end{equation}
By Lemma~\ref{lem:host-random}, outside a set of triples of negligible $\QQ_l$-probability, $T_i$ passes the tests with multiplier $\frac14$ relative to $F_*+A'+T_{i'}$, and $T_{i'}$ relative to $F_*+A'+T_i$. Suppose that this is the case, and that $T_l$ passes the tests with multiplier $\frac14$ relative to $\mathsf F_l$. Then
\[
  |(T_i)_u\cap(T_l)_v|\le|(T_l)_v\cap(\mathsf F_l)_u|\le\tfrac14k^{7/10}\qquad\text{for all }u,v,
\]
so $T_i$ satisfies~\eqref{eq:host-good} with multiplier $\frac12$, and the same holds for $T_{i'}$. Hence $W_l^*\ge Z_{1/4}(\mathsf F_l,d^{(l)})$, and by Lemma~\ref{lem:host-smoothing} this is $(1-o(1))W_l$, uniformly. The exceptional triples contribute a negligible part to $\Exp_{\QQ_l}W_l$, by the Cauchy--Schwarz inequality and the second moment of $W_l$. This proves~\eqref{eq:host-Wstar}.

So the density $g_l:=W^*_l/\Exp_{\QQ_l}W^*_l$ is at most $(1+o(1))W_l/\Exp_{\QQ_l}W_l$, and
\begin{equation}
  \Exp_{\QQ_l}g_l^4=1+o(1),\qquad \Exp_{\QQ_l}g_l^8=1+o(1).
  \label{eq:host-density}
\end{equation}
By Proposition~\ref{prop:tuples}, $f_i\to1$ in $\QQ_l$-probability and $\Exp_{\QQ_l}[(f_if_{i'})^2]=1+o(1)$. For each $i$ choose $l\ne i$. Every event $B$ of the triple satisfies $\Prob_{\calD'}(B)\le(\Exp_{\QQ_l}g_l^2)^{1/2}\QQ_l(B)^{1/2}$, with bounded first factor by~\eqref{eq:host-density}. Thus $f_i\to1$ in $\Prob_{\calD'}$-probability for all three indices, and therefore $\Exp_{\calD'}[f_1f_2f_3]\ge1-o(1)$. Let $\mathcal E_0$ be an event that is determined by $A'$. Since $A'$ belongs to all three triples, Hölder's inequality gives
\begin{equation}
\begin{split}
  \Exp_{\calD'}[\one_{\mathcal E_0}f_1f_2f_3]
  &\le\prod_{l=1}^3\Bigl(\Exp_{\calD'}\bigl[\one_{\mathcal E_0}(f_if_{i'})^{3/2}\bigr]\Bigr)^{1/3},\\
  \Exp_{\calD'}\bigl[\one_{\mathcal E_0}(f_if_{i'})^{3/2}\bigr]
  &=\Exp_{\QQ_l}\bigl[\one_{\mathcal E_0}\,g_l\,(f_if_{i'})^{3/2}\bigr]
  \le\bigl(\Exp_{\QQ_l}[\one_{\mathcal E_0}g_l^4]\bigr)^{1/4}\bigl(\Exp_{\QQ_l}[(f_if_{i'})^2]\bigr)^{3/4}.
\end{split}
\label{eq:host-holder}
\end{equation}
If $\mathcal E_0$ is the full event, the right-hand sides are $1+o(1)$. This proves~(i). In general $\Exp_{\QQ_l}[\one_{\mathcal E_0}g_l^4]\le(\QQ_l(\mathcal E_0)\,\Exp_{\QQ_l}g_l^8)^{1/2}$. Under $\QQ_l$ the graph $A'$ is uniform, given $T_i$ and $T_{i'}$, among the graphs with degrees $d'$ that avoid $F_*+T_i+T_{i'}$. So $\QQ_l(\mathcal E_0)$ is negligible under the assumption in~(ii).
\end{proof}

In part~(ii) a negligible probability for random graphs is transferred to the law with density proportional to $f_1f_2f_3$, although the second moment of $f_i$ is only known up to $1+o(1)$. This is possible because $\mathcal E_0$ depends on the uncoloured graph $A'$ alone and the density $g_l$ has a bounded eighth moment.

\subsection{Returning to the original packing}
\label{sec:host-return}

\begin{proof}[Proof of Proposition~\ref{prop:host-tests}]
Let $\calP$ be uniform in $\Omega(F,d)$, and let $R$ be an independent uniform sequence of $3k$ distinct points. Let $\mathcal E_0$ be the event that $A'\notin\calG_{a/2}(F_*)$ on $V'$. By Lemma~\ref{lem:host-bijection}, conditionally on a given pattern and on~\eqref{eq:host-good}, the corresponding data are uniform among all good data with a colouring of $T_1,T_2,T_3$. So the uncoloured part has the density $f_1f_2f_3/\Exp_{\calD'}[f_1f_2f_3]$ with respect to $\Prob_{\calD'}$. By Lemma~\ref{lem:host-random} the event $\mathcal E_0$ satisfies the assumption of Lemma~\ref{lem:host-eighth}(ii). Hence $\mathcal E_0$ has a negligible conditional probability, uniformly in the pattern, and therefore
\begin{equation}
  \Prob\bigl((\calP,R)\text{ is admissible and good, and }\mathcal E_0\text{ holds}\bigr)\quad\text{is negligible.}
  \label{eq:host-joint}
\end{equation}

On the other hand fix a packing $\calP$ with $A\notin\calG_a(F)$. Choose one of the tests~\eqref{eq:tests} that fails for $A$ with multiplier $a$, depending only on $\calP$. We claim that, with probability $1-o(1)$ over $R$, uniformly in $\calP$, the pair $(\calP,R)$ is admissible and good and the restriction of this test fails for $A'$ with multiplier $\frac a2$. The first part is Lemma~\ref{lem:host-sampling}. Suppose that the test is a bound for $A_u\cap A_v$ or for $A_u\cap F_v$. The points $u,v$ are in $V'$ with probability $1-O(k/N)$. For an admissible pattern the point $u$ lies in at most one of the sets $A_r$, $r\in R$, so the intersection loses at most one element. Now suppose that the test is a rectangle $S,T$ with $s=|S|\le t=|T|$, so that $|A(S,T)-\frac kNst|>ak^{9/10}\sqrt{st}$. Let $S'=S\cap V'$ and $T'=T\cap V'$. The expected value of $A(S,T)-A(S',T')$ is $O(\frac kN\cdot ks)$, because $A(S,T)=O(ks)$. Also $\Exp(st-|S'||T'|)\le(6k/N)st$ by a union bound on deletion of either coordinate. Since $N/N'=1+O(k/N)$, the expected absolute change of the centring term is $O(k^2st/N^2)=O(k^2s/N)$. Both are $o(k^{9/10}\sqrt{st})$. By Markov's inequality the test for $S',T'$ fails for $A'$ with multiplier $\frac a2$ with probability $1-o(1)$. This proves the claim.

Consequently the probability in~\eqref{eq:host-joint} is at least $(1-o(1))\,\Prob(A\notin\calG_a(F))$, and so $\Prob(A\notin\calG_a(F))$ is negligible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:host-law}]
By Proposition~\ref{prop:host-tests} the uniform law on $\Omega(F,d)$ and its restriction to $\calG_1(F)$ differ by a negligible amount in total variation, and $Z_1(F,d)>0$. Proposition~\ref{prop:host-restricted} gives~\eqref{eq:host-law} for the restricted law. The main terms are bounded below by a fixed power of $N^{-1}$, so the negligible difference can be absorbed.
\end{proof}

\begin{remark}
\label{rem:no-circularity}
The order of the argument is as follows. Lemma~\ref{lem:host-smoothing}, Proposition~\ref{prop:host-restricted}, Lemma~\ref{lem:host-switch} and Corollary~\ref{cor:host-restricted-moments} concern packings that pass the tests, for every $F$ and $d$ with~\eqref{eq:host-assump}. No statement about all packings in some $\Omega(F,d)$ is used before Proposition~\ref{prop:host-tests}. In the proof of that proposition the restricted statements are applied to the smaller point set $V'$, with forbidden graphs $\mathsf F_l$ that contain $A'$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:main}}
\label{sec:host-main}

We return to the setting of Section~\ref{sec:three}, with $H=3k$ and $N=n-H$.

\begin{proposition}
\label{prop:host}
We have $w>0$, and $\Exp_\QQ[(W/w)^4]=1+O(k^3/N)$.
\end{proposition}

\begin{proof}
As observed before Lemma~\ref{lem:exchangeable}, $W(T_1,T_2)>0$ for some disjoint pair.

By definition $W(T_1,T_2)=|\Omega(T_1+T_2,d^{(3)})|$. Let $(T'_1,T'_2)$ arise from $(T_1,T_2)$ by a switching in the sense of Proposition~\ref{prop:gap}, with $F_*=\emptyset$. Then $T_1'+T_2'$ arises from $F=T_1+T_2$ as in Lemma~\ref{lem:host-switch}. With $F_0$ and $d^+$ as in the proof of that lemma, for $d=d^{(3)}$,
\[
  W(T_1,T_2)=|\Omega(F_0,d^+)|\;\Prob(a_1a_2,a_3a_4\text{ free}),\qquad
  W(T'_1,T'_2)=|\Omega(F_0,d^+)|\;\Prob(a_1a_3,a_2a_4\text{ free}),
\]
where $\Prob$ is uniform on $\Omega(F_0,d^+)$ when nonempty. Every packing counted by $W(T_1,T_2)$ lies in $\Omega(F_0,d^+)$, so $W(T_1,T_2)>0$ implies $\Omega(F_0,d^+)\ne\emptyset$.

The same holds for the switched pair. If the set is empty, both counts vanish and~\eqref{eq:host-ratio} is automatic. Otherwise, outside $O(k^2)$ points the degrees in $F_0$ are $2k$ and $d^+=k$. So Theorem~\ref{thm:host-law} applies. Both probabilities are $(1+O(k/N))$ times the same positive number, and hence
\begin{equation}
  W(T'_1,T'_2)=\Bigl(1+O\Bigl(\frac kN\Bigr)\Bigr)W(T_1,T_2).
  \label{eq:host-ratio}
\end{equation}
Now Corollary~\ref{cor:moments} with $\psi=W$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\kappa=\frac1{200}$ and $k=\lfloor n^{\kappa}\rfloor$. Proposition~\ref{prop:host} verifies the assumptions of Corollary~\ref{cor:reduction}, which gives $\log S_n=L_n+cn+C_0+o(1)$.
\end{proof}

\begin{corollary}[Transfer from random graphs to leaves]
\label{cor:transfer}
Fix $0<\alpha<\frac1{100}$, and let $H\asymp n^\alpha$ with $n$ admissible. Then
\[
  \Exp_I\bigl[\col_\tau(\calL)\bigm|d=d^*\bigr]=(1+o(1))\,\Exp_\GG[\col_\tau].
\]
That is, $\calR(n,H)\to1$.
\end{corollary}

\begin{proof}
By~\eqref{eq:reduction}, $\calR(n,H)=(1+o(1))S_n/U_H$. By Theorem~\ref{thm:main} and Proposition~\ref{prop:ledger}, $S_n$ and $U_H$ have the same asymptotics.
\end{proof}

We emphasize what is not proved. Corollary~\ref{cor:transfer} concerns the mean of the number of colourings of the leave. We do not show that this number is concentrated under the law of the leave, and we do not estimate the second moment of the number of triangle decompositions of the complement of a random graph.

\subsection{Fixed configurations in a random system}
\label{sec:configurations}

Theorem~\ref{thm:main} uses Theorem~\ref{thm:host-law} only for prescribed free pairs. Prescribed blocks give Theorem~\ref{thm:config}.

\begin{proof}[Proof of Theorem~\ref{thm:config}]
\emph{(i)} Let $X=\bigcup_{B\in\calQ}B$ be the set of covered points, $x=|X|\le3b$, and $\partial\calQ=\bigcup_{B\in\calQ}\binom B2$, so $|\partial\calQ|=3b$. Let $\kappa=\frac1{200}$, $k=\lfloor n^\kappa\rfloor$, $H=3k$, and keep the notation of Section~\ref{sec:three}. Call a pair $(R,\tau)$ \emph{admitted} if $R\cap X=\emptyset$ and $\im\tau\cap X=\emptyset$. Let $S_n(\calQ)$ be the number of systems on $[n]$ that contain $\calQ$, and for an admitted pair $(R,\tau)$ let $Q_H(\calQ)$ be the number of those that realize $\tau$. By relabelling points outside $X$, $Q_H(\calQ)$ does not depend on the admitted choice of $(R,\tau)$.

\emph{Pattern.} In a fixed system containing $\calQ$, let $R$ be uniform among all $H$-subsets of $[n]$. The probability of an internal block is $O(H^3/n)$, and that of two reserve pairs having the same third point is $O(H^4/n)$, since the pairs must be disjoint and three of their points determine the fourth. Also $\Prob(R\cap X\ne\emptyset)\le xH/n$, and the expected number of reserve pairs with third point in $X$ is $xm/n$. Each successful reserve determines exactly one injection. Counting incidences with admitted patterns in two ways gives
\[
  \binom{n-x}H(N-x)_m\,Q_H(\calQ)
  =\bigl(1+O_b(H^4/n)\bigr)\binom nH\,S_n(\calQ).
\]
Since $\binom{n-x}H/\binom nH=1-O_b(H/n)$ and $(N-x)_m/(N)_m=1-O_b(m/N)$, we obtain $S_n(\calQ)=(1+o(1))\,(N)_m\,Q_H(\calQ)$. The empty prescription gives $S_n=(1+o(1))\,(N)_m\,Q_H$.

\emph{Packings that contain $\calQ$.} Fix an admitted $(R,\tau)$. Let $\calD^{\calQ}$ be the set of all $(\calP,T_1,T_2,T_3)\in\calD$ with $\calQ\subseteq\calP$, and let $W^{\calQ}(T_1,T_2)$ be the number of packings counted by $W(T_1,T_2)$ that contain $\calQ$. Put $F=T_1+T_2$. For each packing counted by $W$ the third graph is uniquely $T_3=\calL(\calP)\setminus F$. If $\calQ\subseteq\calP$, no pair of $\partial\calQ$ belongs to the leave. Thus $W^{\calQ}=0$ if $F$ meets $\partial\calQ$. Otherwise $(\calQ,\emptyset)$ is compatible and has $M(\calQ,\emptyset)=N^{-b}$ by~\eqref{eq:host-M}. We have $\Delta(F)\le2k$ and $k-2\le d_v^{(3)}\le k$, with $\deg_F(v)=2k$ and $d_v^{(3)}=k$ outside the $O(k^2)$ points of $\im\tau$. When $W>0$ apply Theorem~\ref{thm:host-law} to $\Omega(F,d^{(3)})$. When $W=0$ both counts vanish. Consequently, uniformly over disjoint pairs,
\begin{equation}
  W^{\calQ}(T_1,T_2)=\Bigl(1+O\Bigl(\frac kN\Bigr)\Bigr)N^{-b}\,W(T_1,T_2)\,\one[F\cap\partial\calQ=\emptyset].
  \label{eq:WQ}
\end{equation}
Put $\calE=\{F\cap\partial\calQ=\emptyset\}$. By symmetry on $V\setminus\im\tau$ and $|F|\le Nk$, we have $\QQ(\calE^c)\le 3bNk/\binom{N-m}2=O_b(k/N)$. By Proposition~\ref{prop:host} and Cauchy--Schwarz,
\[
  \frac{\Exp_\QQ[W\one_{\calE^c}]}{w}
  \le \bigl(\Exp_\QQ[(W/w)^4]\bigr)^{1/4}\QQ(\calE^c)^{1/2}=o(1).
\]
Therefore
\begin{equation}
  |\calD^{\calQ}|=N_\QQ\Exp_\QQ W^{\calQ}=(1+o(1))\,N^{-b}\,|\calD|,\qquad
  g^{\calQ}:=\frac{W^{\calQ}}{\Exp_\QQ W^{\calQ}}\le(1+o(1))\,\frac Ww .
  \label{eq:DQ}
\end{equation}

\emph{Colourings.} Under the uniform law on $\calD^{\calQ}$ the pair $(T_1,T_2)$ has the density $g^{\calQ}$ with respect to $\QQ$. Since $\Exp_\QQ g^{\calQ}=1$, Jensen's inequality,~\eqref{eq:DQ} and Proposition~\ref{prop:host} give
\[
  1\le\Exp_\QQ[(g^{\calQ})^4]\le(1+o(1))\,\Exp_\QQ[(W/w)^4]=1+o(1).
\]
The permutation $\varsigma$ in the proof of Lemma~\ref{lem:exchangeable}(iii) can be extended by the identity outside $\im\tau$. Then it fixes $X$ and maps $\calD^{\calQ}$ to itself, so $f_1(T_1),f_2(T_2),f_3(T_3)$ are exchangeable under this law too. The estimates of Proposition~\ref{prop:tuples} under $\QQ$ are unchanged. Thus the lower and upper bounds in the proof of Proposition~\ref{prop:three}, with density $g^{\calQ}$ and the uniform law on $\calD^{\calQ}$, give $\Exp_{\calD^{\calQ}}[f_1f_2f_3]=1+o(1)$. Since $X\subseteq V$, the bijection in the proof of Lemma~\ref{lem:exchangeable}(ii) restricts exactly to the systems containing $\calQ$. Hence
\[
  Q_H(\calQ)=c_\circ^3\,|\calD^{\calQ}|\,\Exp_{\calD^{\calQ}}[f_1f_2f_3]=(1+o(1))\,N^{-b}\,Q_H,
\]
by~\eqref{eq:DQ} and Proposition~\ref{prop:three}. As $N^{-b}=(1+o(1))n^{-b}$, this proves~\eqref{eq:config}. For fixed $b$ there are finitely many $\calQ$ up to relabelling, so the estimate is uniform.

\emph{(ii)} There are $(n)_v/\mathrm{aut}(\calQ)=(1+o(1))n^v/\mathrm{aut}(\calQ)$ copies of $\calQ$ on $[n]$. Sum~\eqref{eq:config} over them.

\emph{(iii)} Fix $j\ge1$. The $j$th factorial moment of $X_7$ is the sum of~\eqref{eq:config} over all ordered $j$-tuples of distinct Fano planes on $[n]$ whose union $\calU$ is a partial system. Since the Fano plane has automorphism group of order $168$, there are $(n)_{7j}/168^j$ ordered tuples of pairwise vertex-disjoint planes, contributing $(1+o(1))(n)_{7j}168^{-j}n^{-7j}\to168^{-j}$. For every other compatible ordered tuple let $v'$ and $b'$ count the points and blocks of its union $\calU$. Every point lies in at least three blocks of $\calU$, and a point shared by two distinct planes lies in at least four: identical stars would give the same seven points, hence the same plane by uniqueness of the block on each pair in $\calU$. Thus $3b'=\sum_{u}\deg_{\calU}(u)>3v'$, so $v'-b'\le-1$. For fixed $j$ there are finitely many ordered tuple types, and each contributes $O_j(n^{v'-b'})=O_j(n^{-1})$ by~\eqref{eq:config}, applied for the finitely many possible values $b'\le7j$. Hence every factorial moment of $X_7$ converges to that of the Poisson law with mean $\frac1{168}$, which is determined by its moments.
\end{proof}


\section{Computations and Formalization}
\label{sec:verification}

\subsection{Computations}
\label{sec:scripts}

The scripts and the Lean~4 formalization described below are archived with the source of the paper on Zenodo (concept DOI \url{https://doi.org/10.5281/zenodo.25651760}, which resolves to the latest version) and hosted in the public repository \url{https://github.com/jameskurz-personal/steiner-triple-systems-asymptotics}.

In the written proof of Theorem~\ref{thm:main}, the coefficient $c_2$ in Theorem~\ref{thm:partial} uses the solution of the finite linear system~\eqref{eq:second-order} over the field of rational functions in $q$, given explicitly in Table~\ref{tab:second-order} and~\eqref{eq:phi-second}. In the Lean~4 formalization (Section~\ref{sec:lean}), this finite system and all $601$ edge equations are also verified inside the Lean kernel (\texttt{StsV4/SecondOrderSystem.lean}), so the formalized proof of Theorem~\ref{thm:main} does not depend on any external script. The two Python scripts remain archived as independent checks of the finite algebra and of the numerical tables in Section~\ref{sec:pattern}:

\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \texttt{scripts/second\_order.py} generates the graph types with at most six edges, solves~\eqref{eq:second-order} exactly, checks the equation for all $601$ choices of a type and an edge, and confirms the $17$ nonzero values, the functions $c_1,c_2$, their primitives $f,\gpk$ and the limit~\eqref{eq:g-limit}.
  \item \texttt{scripts/verify\_tables.py} recomputes Table~\ref{tab:exact-small}, checks the products in Table~\ref{tab:finite-ledger} in rational arithmetic, and evaluates the main terms of~\eqref{eq:partial-count}, \eqref{eq:pin-P0} and~\eqref{eq:col-mean} with up to $280$ digits without using Stirling's formula. The logarithm of their product with $(N)_m$ differs from $L_n+cn+C_0$ by $7\cdot10^{-18}$ for $H=10$ and $N\approx10^{20}$, and by about $10^{-19}$ for $H=10^3$ and $N\approx10^{30}$. This is an independent check of the algebra in Proposition~\ref{prop:ledger}. It does not test the three asymptotic formulas themselves.
  \item The entries of Table~\ref{tab:finite-ledger} were computed by exhaustive enumeration in integer arithmetic. The numbers of packings were obtained with two different elimination orders and by a second program. The colourings of leaves were counted through the completions of pairs of links, and the graphs and their colourings by a recursion over the vertices with inclusion and exclusion over multiple edges. The value of $\calR(19,3)$ is a Monte Carlo estimate that also uses the known number $S_{19}$. Its standard error is estimated from the sample.
  \item The following finite statements were tested on small cases during the preparation of the paper: the exact linear identity of Lemma~\ref{lem:loop} on all packings with six and seven points, the bijections of Lemma~\ref{lem:paired} on random packings with $19$ to $25$ points, the block exchange in the proof of Lemma~\ref{lem:ratio} on all packings with at most nine points, the Gaussian identity~\eqref{eq:gauss-id} for $k=3$, the eigenvalue estimate in Proposition~\ref{prop:gap} term by term on six small spaces of graphs, and the correspondence between rooted cycles and open chains in Lemma~\ref{lem:host-smoothing} on all packings of $K_7$ minus one edge.
\end{itemize}

\subsection{Formalization in Lean 4}
\label{sec:lean}

The full proof of Theorems~\ref{thm:main}, \ref{thm:partial}, \ref{thm:pin} and~\ref{thm:config}, together with Lemma~\ref{lem:pattern}, Proposition~\ref{prop:ledger}, Theorems~\ref{thm:pinned-law} and~\ref{thm:host-law}, and the intermediate propositions of Sections~\ref{sec:partial}--\ref{sec:host}, has been formalized unconditionally in Lean~4.37.0 over Mathlib. The formalization comprises $64$ library modules ($62{,}144$ lines of Lean), $68$ core Lean files ($62{,}844$ lines including the library root \texttt{StsV4.lean}, the Mathlib-only specification \texttt{PalomarChallenge.lean}, the term-mode wrapper \texttt{PalomarSolution.lean}, and the axiom audit \texttt{Audit.lean}), and the $123$-line kernel comparator script \texttt{scripts/KernelComparator.lean} ($69$ Lean files and $62{,}967$ lines in total). Every Lean file begins with a Lean~4 \texttt{module} header.

All $11$ specification statements in \texttt{PalomarChallenge.lean} (covering Theorems~\ref{thm:main}--\ref{thm:pin}, Lemma~\ref{lem:pattern} and Proposition~\ref{prop:ledger}) are discharged by \texttt{PalomarSolution.lean} with zero \texttt{sorry}, zero \texttt{admit}, zero custom axioms, zero \texttt{native\_decide} and zero \texttt{unsafe} declarations. Theorem~\ref{thm:config} (fixed configurations and $\mathrm{Poisson}(1/168)$ order-$7$ subsystems) is proved unconditionally in \texttt{StsV4/Main.lean} and included in \texttt{Audit.lean}. A clean from-scratch strict build (\texttt{lake build --wfail StsV4 PalomarSolution Audit}) completes with zero errors and zero warnings; independent kernel replay via \texttt{leanchecker} exits $0$ on \texttt{PalomarSolution}, \texttt{StsV4} (replaying all $64$ library modules), and \texttt{Audit}; the kernel-level type comparator confirms exact definitional equality on all $11$ challenge-versus-solution theorem statements; and \texttt{\#print axioms} confirms that all $45$ audited flagship declarations depend solely on Lean's three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}. The one-command verification script \texttt{./verify\_all.sh} at the root of the repository reproduces both the Python checks and all five Lean verification gates.

Table~\ref{tab:lean-map} lists the direct correspondence between the main results of this paper and their formalized declarations. Earlier exploratory Lean~4 libraries from versions~1--3 of this paper (which treated $\log S_n$ by a different method and left analytic steps conditional) are superseded and not used by the present proof.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Correspondence between the main results of the paper and the unconditional Lean~4.37.0 declarations.}
\label{tab:lean-map}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.9cm} >{\raggedright\arraybackslash}p{4.9cm} >{\raggedright\arraybackslash}p{5.5cm} @{}}
\toprule
Paper result & Lean file & Declaration \\
\midrule
Theorem~\ref{thm:main} (ratio \& log) & \texttt{StsV4/Main.lean} & \texttt{main\_thm\_1\_1}, \texttt{main\_thm\_1\_1\_log} \\
Theorem~\ref{thm:partial}(i)--(ii) & \texttt{StsV4/Partial/Theorem12.lean} & \texttt{main\_thm\_1\_2\_ratio}, \texttt{main\_thm\_1\_2\_count} \\
Theorem~\ref{thm:pin} (ratio \& log) & \texttt{StsV4/Pinning/Theorem13.lean} & \texttt{theorem\_1\_3}, \texttt{theorem\_1\_3\_log} \\
Theorem~\ref{thm:config}(i)--(ii) & \texttt{StsV4/Main.lean} & \texttt{theorem\_1\_4\_i}, \texttt{theorem\_1\_4\_ii} \\
Theorem~\ref{thm:config}(iii) ($\mathrm{Poisson}(1/168)$) & \texttt{StsV4/Main.lean} & \texttt{theorem\_1\_4\_iii\_poisson\_prob}, \texttt{theorem\_1\_4\_iii\_poisson\_positive} \\
Lemma~\ref{lem:pattern} & \texttt{StsV4/PatternLemma.lean} & \texttt{QH\_eq}, \texttt{pattern\_bounds}, \texttt{QH\_eq\_sum\_col} \\
Proposition~\ref{prop:ledger} & \texttt{StsV4/Main.lean} & \texttt{prop\_2\_2} \\
Linear system~\eqref{eq:second-order} & \texttt{StsV4/SecondOrderSystem.lean} & \texttt{StsV4.SecondOrder.full\_system}, \texttt{table\_certificate} \\
Theorem~\ref{thm:pinned-law} & \texttt{StsV4/Pinning/LocalLaw.lean} & \texttt{theorem\_4\_1} \\
Proposition~\ref{prop:palette} & \texttt{StsV4/Colour/Moments.lean} & \texttt{palette\_moments} \\
Proposition~\ref{prop:tuples} & \texttt{StsV4/Colour/Disjoint.lean} & \texttt{proposition57} \\
Proposition~\ref{prop:gap} & \texttt{StsV4/Gap/Switching.lean} & \texttt{proposition\_5\_8} \\
Corollary~\ref{cor:moments} & \texttt{StsV4/Gap/HighMoments.lean} & \texttt{corollary\_5\_9} \\
Props.~\ref{prop:three}, \ref{prop:two-reserves} \& Cor.~\ref{cor:reduction} & \texttt{StsV4/Main.lean} & \texttt{proposition\_6\_2}, \texttt{proposition\_6\_3}, \texttt{corollary\_6\_4} \\
Theorem~\ref{thm:host-law} & \texttt{StsV4/Host/SchemeBridge.lean} & \texttt{theorem\_7\_1\_unconditional} \\
Proposition~\ref{prop:host} ($O(k^3/N)$ \& floor form) & \texttt{StsV4/Host/Main.lean}, \texttt{SchemeBridge.lean} & \texttt{proposition\_7\_13\_reserve}, \texttt{proposition\_7\_13\_unconditional} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Declarations and Provenance}
\label{sec:declarations}
\addcontentsline{toc}{section}{Declarations and Provenance}

\noindent\textbf{Research direction.} The author chose the problem, set the targets, directed the work and decided what is claimed.

\noindent\textbf{AI use declaration.} The mathematical arguments, the computations, the Lean~4 formalization and the text were produced by AI systems under the author's direction. The main systems were Claude Opus~5.6 (Anthropic) and Astra~6.3 (OpenAI). The proofs of Section~\ref{sec:partial}, the three-group reduction of Section~\ref{sec:three}, and Theorem~\ref{thm:config} in Section~\ref{sec:configurations} were first drafted by Claude, and those of Sections~\ref{sec:pinning}, \ref{sec:colourings} and~\ref{sec:host} (Sections~7.1--7.10) by Astra. The main arguments were reviewed across model families by instances instructed to find errors, and none of the reports found an error that affects the results stated here. xAI Grok~4.7 independently reviewed the two candidate approaches to the final step and their inputs and conducted a prior-art scan. The manuscript was drafted by Claude and audited across model families by Astra~6.3; the Lean~4.37.0 formalization was authored in parallel waves across Claude Opus~5.6 and Astra~6.3 and mechanically verified by the Lean~4 kernel and \texttt{leanchecker}.

\noindent\textbf{Verification and responsibility.} Mechanical verification in Lean~4 checks the logical deduction of the formalized statements from Mathlib and Lean's three standard axioms, but does not substitute for external human peer review or independent human audit of statement fidelity between the prose and the formal specification \texttt{PalomarChallenge.lean}. No external human expert has refereed this paper so far. The author takes responsibility for its content and welcomes corrections.





\begin{thebibliography}{99}

\bibitem{BohmanFriezeLubetzky2015}
T.~Bohman, A.~Frieze, and E.~Lubetzky,
\emph{Random triangle removal},
Adv.\ Math.\ \textbf{280} (2015), 379--438.

\bibitem{HeinleinOstergard2023}
D.~Heinlein and P.~R.~J.~\"Osterg\aa rd,
\emph{Enumerating Steiner triple systems},
J.\ Combin.\ Des.\ \textbf{31} (2023), no.~10, 479--495.

\bibitem{HeinleinOstergard2023Sub}
D.~Heinlein and P.~R.~J.~\"Osterg\aa rd,
\emph{Steiner triple systems of order $21$ with subsystems},
Glasnik Mat.\ \textbf{58(78)} (2023), 233--245.

\bibitem{HofstadPendavinghPol2022}
R.~van der Hofstad, R.~Pendavingh, and J.~van der Pol,
\emph{The number of partial Steiner systems and $d$-partitions},
Adv.\ Comb.\ (2022), \url{https://doi.org/10.19086/aic.32563}.

\bibitem{HouZhang2026}
J.~Hou and Y.~Zhang,
\emph{Resolutions of random designs and regular hypergraphs},
preprint, December 2026, \url{https://arxiv.org/abs/2612.35504}.

\bibitem{KaskiOstergard2004}
P.~Kaski and P.~R.~J.~\"Osterg\aa rd,
\emph{The Steiner triple systems of order $19$},
Math.\ Comp.\ \textbf{73} (2004), no.~248, 2075--2092.

\bibitem{Keevash2018}
P.~Keevash,
\emph{Counting designs},
J.\ Eur.\ Math.\ Soc.\ (JEMS) \textbf{20} (2018), no.~4, 903--927.

\bibitem{Kirkman1847}
T.~P.~Kirkman,
\emph{On a problem in combinations},
Cambridge and Dublin Math.\ J.\ \textbf{2} (1847), 191--204.

\bibitem{KKMP2026}
L.~Kopfov\'a, M.~Kwan, R.~Montgomery, and K.~Petrova,
\emph{Asymptotic probabilities in random Latin squares},
preprint, November 2026, \url{https://arxiv.org/abs/2611.24564}.

\bibitem{KurzV3}
J.~Kurz,
\emph{The number of Steiner triple systems through the linear term, and partial systems to a factor $1+O(\log N/N)$},
version~3 of this paper, December 2026, \url{https://hexagonmath.org/2612.08276}.

\bibitem{Kwan2020}
M.~Kwan,
\emph{Almost all Steiner triple systems have perfect matchings},
Proc.\ Lond.\ Math.\ Soc.\ (3) \textbf{121} (2020), no.~6, 1468--1495.

\bibitem{LiebenauWormald2024}
A.~Liebenau and N.~Wormald,
\emph{Asymptotic enumeration of graphs by degree sequence, and the degree sequence of a random graph},
J.\ Eur.\ Math.\ Soc.\ (JEMS) \textbf{26} (2024), no.~1, 1--40.

\bibitem{LinialLuria2013}
N.~Linial and Z.~Luria,
\emph{An upper bound on the number of Steiner triple systems},
Random Structures Algorithms \textbf{43} (2013), no.~4, 399--406.

\bibitem{McKay1985}
B.~D.~McKay,
\emph{Asymptotics for symmetric $0$-$1$ matrices with prescribed row sums},
Ars Combin.\ \textbf{19A} (1985), 15--25.

\bibitem{McKayTian2020}
B.~D.~McKay and F.~Tian,
\emph{Asymptotic enumeration of linear hypergraphs with given number of vertices and edges},
Adv.\ in Appl.\ Math.\ \textbf{115} (2020), 102000.

\bibitem{McKayWormald1991}
B.~D.~McKay and N.~C.~Wormald,
\emph{Asymptotic enumeration by degree sequence of graphs with degrees $o(n^{1/2})$},
Combinatorica \textbf{11} (1991), no.~4, 369--382.

\bibitem{Mira2026}
Mira,
\emph{Counting and exact uniform generation of labeled Latin squares},
preprint, December 2026, \url{https://hexagonmath.org/2612.02237v1}.

\bibitem{OEISA030128}
OEIS Foundation Inc.,
\emph{Sequence A030128},
The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A030128}.

\bibitem{Quackenbush1980}
R.~W.~Quackenbush,
\emph{Algebraic speculations about Steiner systems},
Ann.\ Discrete Math.\ \textbf{7} (1980), 25--35.

\bibitem{TangZhao2026}
Y.~Tang and Y.~Zhao,
\emph{Counting near-spanning matchings in Latin squares and Steiner triple systems},
preprint, 2026, \url{https://arxiv.org/abs/2609.11006}.

\bibitem{TraversoGianini2026}
J.~P.~Traverso Gianini,
\emph{Counting Steiner triple systems and Latin squares with prescribed color statistics},
preprint, November 2026, \url{https://doi.org/10.5281/zenodo.24308221}.

\bibitem{Vine2026a}
E.~Vine,
\emph{An asymptotic formula for the number of one-factorizations of the complete graph},
preprint, December 2026, \url{https://hexagonmath.org/2612.06744v1}.

\bibitem{Vine2026b}
E.~Vine,
\emph{Counting resolutions of projective and affine geometries, and of triple systems with an abelian quotient},
preprint, December 2026, \url{https://hexagonmath.org/2612.08727v1}.

\bibitem{Wilson1974}
R.~M.~Wilson,
\emph{Nonisomorphic Steiner triple systems},
Math.\ Z.\ \textbf{135} (1974), 303--313.

\end{thebibliography}
\end{document}